\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumerate,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{result}[theorem]{Result}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dvol}{\,dV}
\newcommand{\poly}{\mathcal L_t}
\newcommand{\bdy}{\partial}
\newcommand{\smooth}{\mathcal C}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\begin{document}

\title{One-sided boundary extension of biholomorphisms}

\author{Amar Deep Sarkar}
\address{ADS: Department of Mathematics, Indian Institute of Technology Bhubaneswar, India}


\begin{abstract}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, let $F:X\to Y$ be a biholomorphic map with
inverse $G$, and let $\nu$ be the inward unit normal to $\bdy X$. No condition is imposed on the Levi form of $\bdy X$ or
$\bdy Y$. We prove that if $F$ or $G$ extends continuously to the closure of its domain, then $F$ and $G$ extend to mutually
inverse $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$. Without any further hypothesis on $F$, we show that the
distance from $F(x)$ to $\bdy Y$ is bounded from above and from below by constant multiples of positive powers of the
distance from $x$ to $\bdy X$. We also prove that $F$ and $G$ extend to $\smooth^\infty$ diffeomorphisms between $\ol X$ and
$\ol Y$ if, for each $y\in\bdy Y$, there are holomorphic vector fields $V$ near the cluster set of $G$ at $y$ that are uniformly
bounded and uniformly inward on this set and for which the imaginary part of $\ip V\nu$ is arbitrarily small there. The cluster set of $G$ at
a point of $\bdy Y$ is shown to be a single point if it contains a point of finite D'Angelo $1$-type or a point at which
the Levi form of $\bdy X$ has a negative eigenvalue. Consequently, $F$ and $G$ extend to $\smooth^\infty$ diffeomorphisms
between $\ol X$ and $\ol Y$ if, for one of the two domains, each connected component of the set of boundary points of infinite
type at which the Levi form is positive semidefinite has zero two-dimensional Hausdorff measure.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, and let $F:X\to Y$ be a biholomorphic map with inverse $G$. In
this article, we study when $F$ and $G$ extend to mutually inverse $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$. We do not
assume that the domains are pseudoconvex, and we impose no condition on the Levi forms of their boundaries.

For strongly pseudoconvex domains, Fefferman \cite{Fef74} proved that such an extension always exists. Bell and Ligocka \cite{BL80}
obtained the same conclusion for two domains that satisfy Condition~R, i.e., for which the Bergman projection preserves the smoothness up to
the boundary. Bell \cite{Bel81} showed that it is enough that one of the domains satisfies Condition~R if the other one is pseudoconvex,
and Bell and Catlin \cite{BC82} considered proper holomorphic maps. However, Christ \cite{Chr96} proved that Condition~R fails on the worm
domains of Diederich and Fornaess \cite{DF77}. This does not give a counterexample to the extension of biholomorphic maps, but it shows that
Condition~R is not available on all smoothly bounded pseudoconvex domains. McNeal \cite[Theorem~1.3]{McN12} proved the extension for
pseudoconvex domains under a more general condition on a family of twisted and weighted Bergman projections. If the domain is not
pseudoconvex, the Bergman projection need not preserve the smoothness up to the boundary even in $\C^2$, as was shown by Barrett
\cite{Bar84}. For results on maps between domains that are not pseudoconvex we refer the reader to \cite{Bel84} and to \cite{Ma98}, where Condition~R is assumed, and for bounded
domains in complex manifolds that have real-analytic boundaries and are biholomorphic, while their boundaries are not isomorphic as CR
manifolds, to \cite{Bar86}. In a recent preprint, Edigarian \cite{Edi26b} considers proper
holomorphic maps between domains with real-analytic boundaries, without a condition on the Levi form.

In a second line of work one assumes that the map has some regularity at the boundary and improves it. Nirenberg, Webster and Yang
\cite{NWY80} proved, locally and under conditions on the hypersurfaces and on the map, that a continuous extension of a biholomorphic map is smooth.
Krantz \cite[Theorem~1.1]{Kra15} proved that a biholomorphic map between smoothly bounded pseudoconvex domains extends to a diffeomorphism of
the closures if the map and its inverse satisfy a Lipschitz condition of some order larger than $(n-1)/n$. In a recent preprint, Li
\cite[Theorem~1.1]{Li26} shows that a proper holomorphic map between smoothly bounded pseudoconvex domains is smooth up to the boundary if it
is continuous up to the boundary. For a biholomorphic map his proof also gives the smoothness of the inverse map. Our
first main result shows that for biholomorphic maps no condition on the Levi form is needed.

\begin{theorem}\label{thm:one-sided}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, and let $F:X\to Y$ be a biholomorphic map with inverse $G$.
Suppose that $F$ extends continuously to $\ol X$ or that $G$ extends continuously to $\ol Y$. Then $F$ and $G$ extend to mutually inverse
$\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$.
\end{theorem}

\begin{remark}\label{rem:one-sided}
\begin{enumerate}[(1)]
\item Under the hypothesis of Theorem \ref{thm:one-sided}, the map $F$ is also bi-Lipschitz with respect to the Euclidean distance. This is
proved at the end of Subsection \ref{ssec:proofs}.
\item For pseudoconvex domains, Theorem \ref{thm:one-sided} is contained in the results of Li \cite[Theorem~2.1 and Remark~2.5]{Li26}. There it is enough that
the function $|F|^2$ extends continuously to $\ol X$, and \cite[Theorem~1.1]{Li26} also holds for proper maps. Our proof uses the inverse map, and
it does not apply to proper maps. In both proofs one shows, as in the work of Bell and Ligocka \cite{BL80} and Bell \cite{Bel81}, that the
products of the complex Jacobian determinant of $F$ with $P(F)$ are smooth up to the boundary for all holomorphic polynomials $P$. The proofs of this fact are
different. Li uses the weighted estimates of Kohn for the Bergman projection, which require pseudoconvexity, and an auxiliary Gaussian
variable. We do not use Bergman projections or estimates for the $\overline\partial$-equation. Instead, we study the growth of the
derivatives of these products near the boundary.
\item Let $X$ and $Y$ be pseudoconvex and let $n\ge2$. In a recent preprint, Edigarian \cite[Theorem~1.1]{Edi26a} shows that $F$ extends to a
homeomorphism from $\ol X$ onto $\ol Y$ and that the extension and its inverse are H\"older continuous. The smoothness of the extension is not
considered there. That theorem and Theorem \ref{thm:one-sided} together imply that $F$ extends to a $\smooth^\infty$ diffeomorphism between
$\ol X$ and $\ol Y$. The same conclusion is stated in \cite[Theorem~1.2]{Li26}. According to the author, the proof of \cite[Theorem~1.2]{Li26} is
still being checked. We do not use any of these preprints in our proofs.
\end{enumerate}
\end{remark}

The first step in the proof of Theorem \ref{thm:one-sided} is a comparison of the distances to the two boundaries. It needs no hypothesis on
the extension of $F$, and we state it separately. For $x\in X$ let $\delta_X(x)$ denote the Euclidean distance from $x$ to $\bdy X$, and let
$\delta_Y$ be defined in the same way.

\begin{theorem}\label{thm:distance}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, and let $F:X\to Y$ be a biholomorphic map. Then there are a
constant $\alpha\in(0,1]$ that depends only on $X$ and $Y$, and a constant $C\ge1$ that depends on $X$, $Y$ and $F$, such that
\begin{equation}\label{eq:distance}
 C^{-1}\delta_X(x)^{1/\alpha}\le\delta_Y(F(x))\le C\,\delta_X(x)^\alpha\qquad\text{for every }x\in X .
\end{equation}
\end{theorem}

\begin{remark}\label{rem:distance}
For pseudoconvex domains, estimates of this kind are usually obtained by applying the Hopf lemma to the bounded plurisubharmonic exhaustion
functions of Diederich and Fornaess \cite{DF77b}; see \cite{Ran78} and \cite[Lemma~2.1]{Edi26a}. A domain that is not pseudoconvex has no such
function. In a recent preprint, Edigarian \cite[Section~3]{Edi26b} considers proper holomorphic maps $f:D\to D'$ between bounded domains with
$\smooth^1$ boundary, without a condition on the Levi form. He extends $f$ along displaced analytic discs, iterates the resulting estimate, and
obtains $\delta_{D'}(f(z))\le C\exp\big(-c\sqrt{\log(1/\delta_D(z))}\,\big)$ near $\bdy D$. This is weaker than \eqref{eq:distance}, but it
holds for proper maps and for boundaries of class $\smooth^1$. Our proof uses his construction, in the case of a map with one sheet. This concerns the displaced disc, its deformation in the normal direction, the
averages over the circle, and the identification of the extended germ. The difference is in the iteration. We compare the radii of the balls to
which $F$ extends and not the distances to the boundary. In this way each step loses only a constant factor, and we obtain a power of $\delta_X$.
For the first inequality in \eqref{eq:distance} we use that $F$ is invertible. We need only that the boundaries are of class $\smooth^2$.
\end{remark}

If $G$ does not extend continuously to $\ol Y$, one has to deal with its cluster sets. For $y\in\bdy Y$ let
$K_y$ be the set of all points $x\in\bdy X$ such that $(x,y)$ belongs to the closure of the graph of $F$. This is the cluster set of $G$ at $y$.
Theorem \ref{thm:one-sided} deals with the case in which all these sets, or all the cluster sets of $F$, are single points. Our next
result allows larger cluster sets. The hypothesis is a condition on the inward unit normal $\nu$ to $\bdy X$ on $K_y$. We write
$\ip vw=\sum_jv_j\ol{w_j}$ for $v,w\in\C^n$.

\begin{definition}\label{def:normal-fields}
A nonempty compact set $K\subset\bdy X$ is said to \emph{admit almost normal holomorphic fields} if there are constants $c_*,C_*>0$ such that
for every $\epsilon>0$ there is a holomorphic map $V$ from a neighborhood of $K$ in $\C^n$ to $\C^n$ that satisfies
\begin{equation}\label{eq:normal-fields}
 |V|\le C_*,\qquad\Re\ip V\nu\ge c_*,\qquad|\Im\ip V\nu|\le\epsilon\qquad\text{at every point of }K .
\end{equation}
\end{definition}

The constants $c_*$ and $C_*$ do not depend on $\epsilon$. The neighborhood and the derivatives of $V$ may depend on $\epsilon$.

\begin{theorem}\label{thm:fields}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, and let $F:X\to Y$ be a biholomorphic map with inverse $G$.
Suppose that the cluster set $K_y$ of $G$ at $y$ admits almost normal holomorphic fields for each $y\in\bdy Y$. Then $F$ and $G$ extend to
mutually inverse $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$.
\end{theorem}

\begin{remark}\label{rem:fields}
\begin{enumerate}[(1)]
\item If $K_y$ consists of one point $p$, then it admits almost normal holomorphic fields. We can take the constant field $V=\nu(p)$ and
$c_*=C_*=1$. So Theorem \ref{thm:one-sided} follows from Theorem \ref{thm:fields}, applied to $F$ if $G$ extends continuously and to $G$ if $F$
extends continuously. Conversely, if the conclusion of Theorem \ref{thm:fields} holds, then each $K_y$ is a point. Hence the hypothesis of
Theorem \ref{thm:fields} is also necessary.
\item The constants $c_*$ and $C_*$ may depend on $y$.
\item Barrett \cite{Bar86D} proved, without assuming pseudoconvexity, that the Bergman projection of a domain with $\smooth^\infty$ boundary is
continuous on the Sobolev space of order $k$ if there is a holomorphic vector field $V$ that is nowhere tangent to the boundary and satisfies
$|\arg\ip V\nu|<\pi/(4k)$ there; see also \cite[Theorem~16]{BoSt99}. Families of vector fields that depend on a parameter $\epsilon$ and whose
complex normal component has an argument smaller than $\epsilon$ were used by Boas and Straube \cite{BoSt91,BoSt93} in the regularity theory
of the $\overline\partial$-Neumann problem on pseudoconvex domains; see \cite[Theorem~13]{BoSt99}. There the fields are defined near the set of
all boundary points of infinite type. They need not be holomorphic, but the complex normal components of their commutators with
$\partial/\partial\ol z_j$ have to be small. In Theorem \ref{thm:fields} the domains need not be pseudoconvex, and the fields are needed only
near each single cluster set.
\item In Section \ref{sec:examples} we describe a domain that is similar to the worm domains in \cite{DF77} and a compact connected subset
of its boundary that does not admit almost normal holomorphic fields. We do not know whether this set is the cluster set of a
biholomorphic map.
\item A condition of a similar kind occurs in \cite[Proposition~2.2]{Li26}. It means that, for each $t>0$ and each $y\in\ol Y$, the function
$x\mapsto e^{-t|x|^2}$ is a uniform limit of holomorphic polynomials on the set of all $x$ for which $(x,y)$ belongs to the closure of the graph of $F$.
Definition \ref{def:normal-fields} concerns the normal $\nu$ instead of this function, and it allows maps that are holomorphic only near $K$.
\end{enumerate}
\end{remark}

Theorem \ref{thm:fields} imposes a condition only on the cluster sets that contain more than one point. Our next result restricts the
location of these sets. We recall the necessary definitions. Let $p\in\bdy X$ and let $\rho$ be a real-valued $\smooth^\infty$ function near $p$
with $\rho<0$ in $X$, $\rho=0$ on $\bdy X$ and $d\rho(p)\ne0$. The \emph{Levi form} of $\bdy X$ at $p$ is the Hermitian form
$v\mapsto\sum_{j,k}\frac{\partial^2\rho}{\partial z_j\partial\ol z_k}(p)\,v_j\ol{v_k}$ on the complex tangent space
$\{v\in\C^n:\sum_j\frac{\partial\rho}{\partial z_j}(p)\,v_j=0\}$. The number of its negative eigenvalues does not depend on $\rho$. The
\emph{D'Angelo $1$-type} of $\bdy X$ at $p$, which was introduced in \cite{DAn82}, is
\[
 \sup_\gamma\,\frac{\operatorname{ord}_0(\rho\circ\gamma)}{\operatorname{ord}_0(\gamma-p)},
\]
where $\gamma$ runs through all nonconstant germs of holomorphic curves $\gamma:(\C,0)\to(\C^n,p)$, including the singular ones, and
$\operatorname{ord}_0$ denotes the order of vanishing at $0$. The point $p$ is said to be of \emph{finite type} if this number is finite, and
of \emph{infinite type} otherwise.

\begin{theorem}\label{thm:point}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, let $F:X\to Y$ be a biholomorphic map with inverse $G$, and let
$y\in\bdy Y$. Suppose that the cluster set $K_y$ of $G$ at $y$ contains a point that is of finite D'Angelo $1$-type or at which the Levi form of
$\bdy X$ has a negative eigenvalue. Then $K_y$ is a single point.
\end{theorem}

No condition on the other points of $K_y$ and no condition on $\bdy Y$ is needed in Theorem \ref{thm:point}. Let $E^+(X)$ be the set of all
points of $\bdy X$ that are of infinite type and at which the Levi form of $\bdy X$ is positive semidefinite, and let $E^+(Y)$ be defined in
the same way. By Theorem \ref{thm:point}, a cluster set $K_y$ that contains more than one point is a subset of $E^+(X)$. If the projections of
$K_y$ to the coordinate axes have zero area, then the normal $\nu$ can be approximated on $K_y$ by holomorphic maps, and we can apply Theorem
\ref{thm:fields}. In this way we obtain the following result, which has a hypothesis on only one of the two boundaries.

\begin{corollary}\label{cor:E-plus}
Let $X$ and $Y$ be bounded domains in $\C^n$ with $\smooth^\infty$ boundary, and let $F:X\to Y$ be a biholomorphic map with inverse $G$. Suppose
that each connected component of $E^+(X)$ has zero two-dimensional Hausdorff measure, or that each connected component of $E^+(Y)$ has zero
two-dimensional Hausdorff measure. Then $F$ and $G$ extend to mutually inverse $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$.
\end{corollary}

\begin{remark}\label{rem:E-plus}
\begin{enumerate}[(1)]
\item The hypothesis is satisfied if $E^+(X)$ is empty or totally disconnected. It also allows that $E^+(X)$ contains smooth curves; see Example
\ref{ex:circle}. No condition on the type of the points of the other boundary is needed.
\item If $X$ and $Y$ are pseudoconvex and all their boundary points are of finite type, then both domains satisfy Condition~R by the subelliptic
estimates of Catlin \cite{Cat87}, and the conclusion is covered by \cite{BL80}. More generally, let $X$ and $Y$ be
pseudoconvex and suppose that the set of all boundary points of infinite type of $X$ has zero two-dimensional Hausdorff measure. Then $X$
satisfies Condition~R by a theorem of Boas \cite{Boa88}, and the conclusion follows from \cite{Bel81}. If both boundaries are real-analytic, we
also refer to \cite{Edi26b}. In Corollary \ref{cor:E-plus} neither domain has to be pseudoconvex, and the hypothesis concerns only the
connected components of $E^+(X)$ or of $E^+(Y)$.
\end{enumerate}
\end{remark}

\begin{remark}\label{rem:bergman}
The results of this section also hold for surjective isometries of the Bergman distances. In \cite{Sar26} we show that a surjective isometry $F:X\to Y$ of the
Bergman distances of two bounded domains in $\C^n$ is holomorphic or antiholomorphic if the boundary of $X$ is of class $\smooth^2$. For strongly pseudoconvex domains this is due to Greene and Krantz \cite{GK82}.
No condition on the Levi forms is needed. If $F$ is
antiholomorphic, we replace $F$ by its complex conjugate $\ol F$ and $Y$ by its image under the complex conjugation of $\C^n$.
\end{remark}

\subsection*{Outline of the proofs}

We first describe the proof of Theorem \ref{thm:distance}. For $x\in X$ we consider the largest radius $\varrho(x)\le1$ of a ball around $x$ to
which the germ of $F$ at $x$ extends as a holomorphic map with a fixed bound. By averaging $F$ and its local extensions over the boundary of a small analytic disc through $x$, as in \cite[Sections~2 and~3]{Edi26b}, we show that $\varrho(x)$ is at least a constant multiple of $\varrho(x_1)$, where $x_1$ is a point with
$\delta_Y(F(x_1))\ge\kappa_1\delta_Y(F(x))$ and $\kappa_1>1$ is a constant. After at most a constant multiple of $\log(1/\delta_Y(F(x)))$ steps of
this kind we obtain a lower bound for $\varrho(x)$ by a power of $\delta_Y(F(x))$. This implies \eqref{eq:distance}.

The main step in the proof of Theorem \ref{thm:fields} is to show that $JP(F)$ is smooth up to the boundary for each holomorphic polynomial $P$,
where $J$ is the complex Jacobian determinant of $F$. We fix an integer $m$ and consider the $L^2$ norm of the derivatives of order at most $m$ of
these functions, for the monomials $P$ of degree at most $m$, over the set of those $x$ with $\delta_X(x)>r$ whose images $F(x)$ lie near a given point $y\in\ol Y$. The growth of these norms as
$r\to0$ defines an exponent $q(y)$. Thus the growth is localized on the target, and this does not need any continuity of $F$. Our aim is to show
that $q$ is zero for each $m$. If $q$ is not zero, we multiply the functions $JP(F)$ by $e^{NL(F)}$, where $L$ is a suitable complex affine function
and $N=\log(1/r)$, and we obtain an exponent that has its maximum $Q>0$ at only one point $y_*\in\bdy Y$. The part of $X$ that $F$ maps close to $y_*$
lies close to the cluster set $K_{y_*}$, where the fields $V$ from Definition \ref{def:normal-fields} are available. The flow of $V$ moves points from
the boundary into $X$. We pair a derivative of order $2m$ along $V$ of the weighted vector, shifted by the flow for the time $2t$, with the vector
itself. Since $V$ is almost normal, the real part of this pairing is at least $\frac12t^{-2Q+2\sigma}$ for arbitrarily small $t$, where $\sigma>0$ is any sufficiently
small number.

To obtain a contradiction, we bound the same pairing from above. We decompose it by a partition of unity on the target. The part near $y_*$ is
transported to $Y$. There it is the integral of a holomorphic function against a smooth function, and it is bounded by a power of
$\log(1/t)$. In the other parts a small change of the affine function $L$ makes the exponent of one factor smaller than $Q$. These parts contain cutoff
functions of the form $\psi(F)$. Since $F$ is not known to be continuous up to the boundary, we cannot simply integrate by parts. We
approximate $\psi(F)$ by Taylor polynomials of $\psi$ whose centers move with the flow, and we use an interpolation in the integer power of a
monomial. This is done in Section \ref{sec:cutoff}. The resulting upper bound contradicts the lower bound for small $t$, so that $q$ is
zero.

It follows that all products $JP(F)$ are smooth up to the boundary. Together with \eqref{eq:distance} this implies a bound for $F'$ by a power
of $1/\delta_X$ with exponent less than one, and $F$ extends continuously to $\ol X$. Then the cluster sets of $F$ are points, and the same
argument applies to $G$. This gives the smoothness of both maps up to the boundary.

The proof of Theorem \ref{thm:point} at a point with a negative Levi eigenvalue uses the extension of holomorphic functions across the boundary. At a point of
finite type we prove an estimate for analytic discs that stay close to $\bdy X$. It is based on the theorem of Brian\c{c}on and Skoda and on
\L ojasiewicz's inequality. For real-analytic boundaries this estimate and its application to small discs are due to Edigarian \cite[Section~4]{Edi26b}. Together with \eqref{eq:distance} it gives a bound for $G'$ near the point, and $K_y$ cannot contain another point.

\subsection*{Plan of the paper}

Section \ref{sec:preliminaries} contains the notation, several lemmas and the results of other authors that we use. In Section
\ref{sec:distances} we prove Theorem \ref{thm:distance}. The proof of Theorem \ref{thm:fields} is contained in Sections \ref{sec:growth} to
\ref{sec:proofs}. The growth exponent is studied in Section \ref{sec:growth}, and Section \ref{sec:transverse} shows that it is attained by a
derivative along the field $V$. Section \ref{sec:pairing} contains the lower bound for the pairing, and Section \ref{sec:cutoff} the estimate for the
cutoff functions. In Section \ref{sec:proofs} we complete the proofs of Theorems \ref{thm:one-sided} and \ref{thm:fields}. In Section
\ref{sec:clusters} we prove Theorem \ref{thm:point} and Corollary \ref{cor:E-plus}. Section \ref{sec:examples} contains two examples and a
question.

\section{Preliminaries}\label{sec:preliminaries}

In this section we fix the notation and collect the auxiliary facts that are used in the proofs. They concern cluster
sets, exponential weights, paths near the boundary, and the flow of a holomorphic vector field together with an integration
by parts. At the end of the section we state the results of other authors that we need.

\subsection{Notation and conventions}\label{ssec:notation}
The following notation is used throughout the paper.

\begin{itemize}
\item For $v,w\in\C^n$ we write $\ip vw=\sum_{j=1}^nv_j\ol{w_j}$ and $|v|=\ip vv^{1/2}$. Vectors of functions are paired by the
analogous inner product; it is always linear in the first slot. The ball in $\C^n$ with center $x$ and radius $r$ is denoted
by $B(x,r)$, and $\D$ is the open unit disc in $\C$.

\item A vector $v\in\C^n$ is also regarded as a real tangent vector, and $df(v)$ is the derivative of a function $f$ in the
direction $v$. If $f$ is holomorphic, then $df(v)=\sum_jv_j\partial_jf$, where $\partial_j=\partial/\partial z_j$, and
therefore $df(iv)=i\,df(v)$. For a multi-index $\beta$ we write $\partial^\beta=\partial_1^{\beta_1}\cdots\partial_n^{\beta_n}$.

\item Let $\Omega\subset\C^n$ be a bounded domain with $\smooth^\infty$ boundary. We denote by $\delta_\Omega$ the signed distance
to $\bdy\Omega$, which is positive in $\Omega$ and negative outside $\ol\Omega$. It is $1$-Lipschitz. There is a number
$r_\Omega>0$ such that $\delta_\Omega$ is of class $\smooth^\infty$ and satisfies $|\nabla\delta_\Omega|=1$ on the collar
$\{z\in\C^n:|\delta_\Omega(z)|<r_\Omega\}$. At a point $z$ of the collar, $\nabla\delta_\Omega(z)$ is the inward unit normal at the
point of $\bdy\Omega$ nearest to $z$. We have $d\delta_\Omega(v)=\Re\ip v{\nabla\delta_\Omega}$. If $\nu$ is the inward unit
normal to $\bdy\Omega$, then
\begin{equation}\label{eq:d-delta}
 d\delta_\Omega(v)=\Re\ip v\nu,\qquad d\delta_\Omega(iv)=-\Im\ip v\nu\qquad\text{on }\bdy\Omega .
\end{equation}

\item Throughout the paper, $X$ and $Y$ are bounded domains in $\C^n$ with $\smooth^\infty$ boundary, $F:X\to Y$ is a
biholomorphic map, and $G$ is its inverse. We write $J=\det F'$ and $J_G=\det G'$ for the complex Jacobian determinants, so that
\begin{equation}\label{eq:JJ}
 J\cdot(J_G\circ F)=1\qquad\text{on }X .
\end{equation}
For $r>0$ we put $X_r:=\{x\in X:\delta_X(x)>r\}$, and for $S\subset\C^n$ we put $F^{-1}(S):=\{x\in X:F(x)\in S\}$. Since $F$
is a homeomorphism from $X$ onto $Y$, it is proper: for $x_j\in X$ we have $\delta_X(x_j)\to0$ if and only if
$\delta_Y(F(x_j))\to0$.

\item For an integer $m\ge1$ we denote by $\mathcal P_m$ the set of the monomials $y\mapsto y^\mu$ on $\C^n$ with
$|\mu|\le m$. In particular, $1\in\mathcal P_m$.

\item Lebesgue measure on $\C^n$ is denoted by $dV$. If $f$ is a holomorphic function, or a vector of holomorphic functions, on
an open set that contains the measurable set $S$, we put
\begin{equation}\label{eq:norm}
 \|f\|_{m,S}^2:=\sum_{|\beta|\le m}\int_S|\partial^\beta f|^2\dvol .
\end{equation}
Here the derivatives are taken before the restriction to $S$.

\item For $0<t<1$ we put $N_t:=\log(1/t)$. We write $\poly$ for any factor that is bounded by $C(1+N_t)^C$ with a constant $C$
that does not depend on $t$. Such a factor may increase from one occurrence to the next. For each $\varepsilon'>0$ we
have $t^{\varepsilon'}\poly\to0$ as $t\downarrow0$.

\item The letters $c$, $C$ and $C'$ denote positive constants that may change from one occurrence to the next. We say on what a
constant depends wherever this is used. All neighborhoods are open.
\end{itemize}

\subsection{Cluster sets}\label{ssec:clusters}

For $y\in\bdy Y$ the cluster set of $G$ at $y$ is
\[
 K_y=\{x\in\bdy X:(x,y)\in\ol{\operatorname{graph}F}\}.
\]
Thus $x\in K_y$ if and only if there are points $x_j\in X$ with $x_j\to x$ and $F(x_j)\to y$. The second part of the following
lemma expresses that the closure of the graph of $F$ is compact. It takes the place of the continuity of $G$ in our arguments.

\begin{lemma}\label{lem:cluster}
Let $y\in\bdy Y$. Then:
\begin{enumerate}[(1)]
\item The set $K_y$ is nonempty, compact and connected.
\item If $O$ is a relatively open subset of $\ol X$ that contains $K_y$, then there is a neighborhood $U$ of $y$ in $\C^n$ such
that $F^{-1}(U)\subset O$.
\item If $K_y$ consists of a single point $p$, then $G(y')\to p$ as $y'\to y$ in $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r_0>0$ be so small that $Y\cap B(y,r)$ is connected for $0<r\le r_0$. The sets $\ol{G(Y\cap B(y,r))}$, $0<r\le r_0$, are
nonempty, compact and connected, and they decrease as $r$ decreases. Hence their intersection is nonempty, compact and
connected. A point $x$ belongs to this intersection if and only if there are $x_j\in X$ with $x_j\to x$ and $F(x_j)\to y$. In
this case $x\notin X$, because $x\in X$ would give $y=F(x)\in Y$. Therefore the intersection is $K_y$. This proves (1).

If (2) is false, then there are $x_j\in X\setminus O$ with $F(x_j)\to y$. By passing to a subsequence, we may assume that $x_j$
converges to a point $x\in\ol X\setminus O$. As before, $x\notin X$. Hence $x\in K_y\subset O$, which is a contradiction. Part (3)
follows from (2) with $O=\ol X\cap B(p,r)$ and $r\downarrow0$.
\end{proof}

\subsection{Change of the exponential weight}\label{ssec:weight}

In Section \ref{sec:growth} we multiply the functions $JP(F)$, $P\in\mathcal P_m$, by exponentials $e^{N\Lambda(F)}$, where
$\Lambda$ is a complex affine function on $\C^n$. The next lemma compares the derivatives of these products for different values
of $N$. We write $|d\Lambda|$ for the norm of the linear part of $\Lambda$.

\begin{lemma}\label{lem:weight}
Let $m\ge1$ and $m_1\ge0$ be integers. Let $\Lambda$ be a complex affine function on $\C^n$ with $|d\Lambda|\le1$, let $P_1$ be a
holomorphic polynomial on $\C^n$ of degree at most $m_1$ whose coefficients are bounded by $1$, and let $P\in\mathcal P_m$. Let
$x\in X$, let $D_0$ be a complex-linear functional on the space of $m$-jets at $x$ of holomorphic functions, and let $N,N'\in\R$.
Then
\begin{multline}\label{eq:weight}
 \big|D_0\big(e^{N\Lambda(F)}J\,(PP_1)(F)\big)\big|\\
 \le C(1+|N-N'|)^m\,e^{(N-N')\Re\Lambda(F(x))}
 \Big(\sum_{P'\in\mathcal P_m}\big|D_0\big(e^{N'\Lambda(F)}J\,P'(F)\big)\big|^2\Big)^{1/2},
\end{multline}
where the constant $C$ depends only on $m$, $m_1$, $n$ and $\sup_{y\in Y}|y|$.
\end{lemma}

\begin{proof}
Put $\Xi:=e^{(N-N')\Lambda}PP_1$ and let $\Xi_m$ be the Taylor polynomial of $\Xi$ of degree $m$ at the point $c:=F(x)$. The
function $\Xi-\Xi_m$ vanishes to order $m+1$ at $c$. Hence $(\Xi-\Xi_m)(F)$ vanishes to order $m+1$ at $x$, and so does its
product with $e^{N'\Lambda(F)}J$. Since $D_0$ depends only on the $m$-jet at $x$, we get
\[
 D_0\big(e^{N\Lambda(F)}J\,(PP_1)(F)\big)=D_0\big(e^{N'\Lambda(F)}J\,\Xi(F)\big)=D_0\big(e^{N'\Lambda(F)}J\,\Xi_m(F)\big).
\]
By the product rule, the derivatives of $\Xi$ of order at most $m$ at $c$ are bounded by
$C(1+|N-N'|)^me^{(N-N')\Re\Lambda(c)}$. We expand the powers of $y-c$ in $\Xi_m(y)$ into powers of $y$. Since $c$ belongs to
the bounded set $Y$, this gives
\[
 \Xi_m=\sum_{P'\in\mathcal P_m}\tau_{P'}P',\qquad |\tau_{P'}|\le C(1+|N-N'|)^me^{(N-N')\Re\Lambda(F(x))}.
\]
The numbers $\tau_{P'}$ depend on $x$, but $x$ is fixed when $D_0$ is applied. Therefore
$D_0(e^{N'\Lambda(F)}J\,\Xi_m(F))=\sum_{P'}\tau_{P'}D_0(e^{N'\Lambda(F)}J\,P'(F))$, and the lemma follows from the
Cauchy--Schwarz inequality.
\end{proof}

Note that the degree of $PP_1$ may be larger than $m$, while the sum in \eqref{eq:weight} contains only monomials of degree at
most $m$. This is possible because $D_0$ acts on $m$-jets.

\subsection{Paths near the boundary}\label{ssec:paths}

The second part of the next lemma is a variant of an argument of Hardy and Littlewood. The first part is used again in Section
\ref{sec:clusters}.

\begin{lemma}\label{lem:paths}
Let $\Omega$ be a bounded domain in $\C^n$ with $\smooth^\infty$ boundary and let $0\le\beta_0<1$. Then:
\begin{enumerate}[(1)]
\item There are constants $C\ge1$ and $r_1>0$, depending on $\Omega$ and $\beta_0$, such that for each $p\in\bdy\Omega$, each
$r\in(0,r_1]$ and all $x,x'\in\Omega\cap B(p,r)$ there is a piecewise smooth path $\Gamma$ in $\Omega\cap B(p,Cr)$ that joins $x$ to
$x'$ and satisfies
\[
 \int_\Gamma\delta_\Omega^{-\beta_0}\,|dz|\le C\,r^{1-\beta_0}.
\]
\item If $f$ is a holomorphic map on $\Omega$ with $\|f'\|\le C'\delta_\Omega^{-\beta_0}$ for some constant $C'$, then $f$ extends
continuously to $\ol\Omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
There is a number $r_*>0$ with the following property. For each $p\in\bdy\Omega$ there are Euclidean coordinates
$(\xi,\xi_{2n})\in\R^{2n-1}\times\R$ of $\C^n=\R^{2n}$ centered at $p$ such that in the box $\{|\xi|<r_*,\ |\xi_{2n}|<r_*\}$ the
domain $\Omega$ is given by $\xi_{2n}>\varphi(\xi)$, where $\varphi$ is a smooth function with $\varphi(0)=0$ and
$|\nabla\varphi|\le1/2$. We call $\xi_{2n}-\varphi(\xi)$ the height of the point $(\xi,\xi_{2n})$. For points of $\Omega$ with
$|\xi|,|\xi_{2n}|\le r_*/4$ the height $\mathsf t$ satisfies
\begin{equation}\label{eq:height}
 \tfrac12\mathsf t\le\delta_\Omega\le\mathsf t .
\end{equation}
Indeed, $\varphi$ is $\frac12$-Lipschitz, $\mathsf t\le\frac38r_*$, and the points of $\bdy\Omega$ outside the box have distance at
least $\frac34r_*$ from the given point.

Let $r\le r_1:=r_*/16$ and let $x,x'\in\Omega\cap B(p,r)$. The heights of $x$ and $x'$ are at most $2r$. We move from $x$ in the
direction of $\xi_{2n}$ up to the height $2r$. Then we keep the height $2r$ while $\xi$ runs through the segment between the
first coordinates of $x$ and $x'$. Finally we move down to $x'$. This path lies in $\Omega\cap B(p,4r)$. By \eqref{eq:height}, each
of the two vertical parts contributes at most $2^{\beta_0}\int_0^{2r}\mathsf t^{-\beta_0}\,d\mathsf t$ to the integral in (1). The
middle part has length at most $3r$, and $\delta_\Omega\ge r$ on it. This proves (1).

If $f$ is as in (2), then (1) gives $|f(x)-f(x')|\le CC'r^{1-\beta_0}$ for $x,x'\in\Omega\cap B(p,r)$ and $p\in\bdy\Omega$. Hence $f$
has a limit at each point of $\bdy\Omega$, and the extension of $f$ by these limits is continuous on $\ol\Omega$.
\end{proof}

\subsection{The flow of a holomorphic field}\label{ssec:flow}

Let $V$ be a holomorphic map from an open subset of $\C^n$ to $\C^n$. We regard $V$ as a vector field and denote by $\Phi_z$ its
local flow for complex times $z$, i.e., $\partial_z\Phi_z(x)=V(\Phi_z(x))$ and $\Phi_0(x)=x$. The point $\Phi_z(x)$ depends
holomorphically on $(z,x)$, and $\Phi_{z+z'}=\Phi_z\circ\Phi_{z'}$ for small $z$ and $z'$. In suitable holomorphic coordinates near a
point at which $V\ne0$, the map $\Phi_z$ is the translation by $z$ in the last variable.

\begin{lemma}\label{lem:flow}
Let $\Omega$ be a bounded domain in $\C^n$ with $\smooth^\infty$ boundary and inward unit normal $\nu$, and let $K$ be a nonempty
compact subset of $\bdy\Omega$. Let $c_*,C_*>0$ and $\epsilon\in(0,1]$, and let $V$ be a holomorphic map from a neighborhood of $K$
to $\C^n$ such that $|V|\le C_*$, $\Re\ip V\nu\ge c_*$ and $|\Im\ip V\nu|\le\epsilon$ on $K$. Put
$c_0:=\min\{\frac14,\frac{c_*}{8C_*}\}$. Then there are neighborhoods $\mathcal N_2\Subset\mathcal N_1\Subset\mathcal N_0$ of $K$ and a
number $s_V\in(0,1)$, all depending on $\Omega$, $K$ and $V$, such that the following holds.
\begin{enumerate}[(1)]
\item The map $V$ is holomorphic and $\delta_\Omega$ is of class $\smooth^\infty$ in a neighborhood of $\ol{\mathcal N_0}$, and
\begin{equation}\label{eq:V-near-K}
 |V|\le2C_*,\qquad d\delta_\Omega(V)\ge c_*/2,\qquad|d\delta_\Omega(iV)|\le2\epsilon\qquad\text{on }\mathcal N_0 .
\end{equation}
\item For $|z|<s_V$ the map $\Phi_z$ is defined, holomorphic and injective on $\mathcal N_1$, $\Phi_z(\mathcal N_1)\subset\mathcal N_0$,
$\Phi_z(\mathcal N_2)\subset\mathcal N_1$, and the real Jacobian determinant $|\det\Phi_z'|^2$ takes values in $[\frac12,2]$.
\item If $x\in\mathcal N_1$, $\tau\ge0$ and $\zeta\in\C$ satisfy $\tau+|\zeta|<s_V$, then
\begin{equation}\label{eq:flow-depth}
 \delta_\Omega(\Phi_{\tau+\zeta}(x))\ge\delta_\Omega(x)+\tfrac{c_*}2\tau-2C_*|\zeta|,\qquad
 |\Phi_{\tau+\zeta}(x)-x|\le2C_*(\tau+|\zeta|).
\end{equation}
In particular, $\delta_\Omega(\Phi_{\tau+\zeta}(x))\ge\delta_\Omega(x)+\frac{c_*}4\tau$ if $|\zeta|\le c_0\tau$.
\item If $f\in L^2(\Omega)$, then $f\circ\Phi_s\to f$ in $L^2(\Omega\cap\mathcal N_2)$ as $s\downarrow0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{eq:d-delta} we have $d\delta_\Omega(V)\ge c_*$ and $|d\delta_\Omega(iV)|\le\epsilon$ on $K$. Hence (1) holds for a small
neighborhood $\mathcal N_0$ of $K$. We choose neighborhoods $\mathcal N_2\Subset\mathcal N_1\Subset\mathcal N_0$ of $K$. As $z\to0$, the maps
$\Phi_z$ and their first derivatives converge to those of the identity, uniformly on $\mathcal N_1$. If $s_V$ is small enough,
this gives (2) except for the injectivity. If $\Phi_z(x)=\Phi_z(x')$, then the curves $\theta\mapsto\Phi_{\theta z}(x)$ and
$\theta\mapsto\Phi_{\theta z}(x')$, $0\le\theta\le1$, solve the same differential equation and agree at $\theta=1$. Hence they
agree at $\theta=0$, i.e., $x=x'$.

To prove (3), we first note that $\frac{d}{ds}\delta_\Omega(\Phi_s(x))=d\delta_\Omega(V)(\Phi_s(x))\ge c_*/2$ for $0\le s\le\tau$. The
curve $\theta\mapsto\Phi_{\tau+\theta\zeta}(x)$, $0\le\theta\le1$, has velocity $\zeta V$, whose norm is at most $2C_*|\zeta|$. Since
$\delta_\Omega$ is $1$-Lipschitz, the first inequality in \eqref{eq:flow-depth} follows. The second one is proved in the same
way. If $|\zeta|\le c_0\tau$, then $2C_*|\zeta|\le\frac{c_*}4\tau$, and this gives the last assertion of (3).

Let $f\in L^2(\Omega)$ and $\varepsilon'>0$, and choose a continuous function $\widetilde f$ with compact support in $\Omega$ such that
$\|f-\widetilde f\|_{L^2(\Omega)}\le\varepsilon'$. By (2) and (3), $\Phi_s$ maps $\Omega\cap\mathcal N_2$ injectively into $\Omega$ and
$\|(f-\widetilde f)\circ\Phi_s\|_{L^2(\Omega\cap\mathcal N_2)}\le\sqrt2\,\varepsilon'$. Since $\widetilde f\circ\Phi_s\to\widetilde f$
uniformly on $\Omega\cap\mathcal N_2$, assertion (4) follows.
\end{proof}

In the situation of Lemma \ref{lem:flow} we shall use the following notation. For a function $f$ on a subset $S$ of $\mathcal N_0$ and
for $|z|<s_V$, we put
\[
 f_z:=f\circ\Phi_z\qquad\text{on }\{x\in\mathcal N_1:\Phi_z(x)\in S\}.
\]
We call $f_z$ the \emph{shift} of $f$ by $z$. We write $D$ for the real derivative along $V$, i.e., $Df:=df(V)$. If $f$ is
holomorphic, then
\begin{equation}\label{eq:shift}
 D^j(f_z)=(D^jf)_z,\qquad\partial_zf_z=(Df)_z,\qquad\ol{Df}=D\ol f .
\end{equation}
For a measurable set $S\subset\mathcal N_1$ and a measurable function $f\ge0$ on $\Phi_z(S)$, part (2) of the lemma gives
\begin{equation}\label{eq:change}
 \int_Sf_z\dvol\le2\int_{\Phi_z(S)}f\dvol .
\end{equation}

\subsection{Tangential integration by parts}\label{ssec:parts}

Let $\Omega$ be a bounded domain in $\C^n$ with $\smooth^\infty$ boundary, let $\mathcal N$ be an open subset of $\C^n$ on which
$\delta_\Omega$ is of class $\smooth^\infty$, and let $V$ be a holomorphic vector field on $\mathcal N$ with $d\delta_\Omega(V)>0$. On
$\mathcal N$ we define the real function $\varkappa$, the real vector field $T$ and the complex function $A$ by
\begin{equation}\label{eq:TA}
 \varkappa:=\frac{d\delta_\Omega(iV)}{d\delta_\Omega(V)},\qquad
 T:=iV-\frac{d\delta_\Omega(iV)}{d\delta_\Omega(V)}V,\qquad
 A:=\left(i-\frac{d\delta_\Omega(iV)}{d\delta_\Omega(V)}\right)^{-1}.
\end{equation}
Here $iV$ is the real vector field obtained from $V$ by the multiplication by $i$. We have $T\delta_\Omega=0$, so that $T$ is
tangent to all level sets of $\delta_\Omega$. If $\phi$ is holomorphic, then $T\phi=(i-\varkappa)D\phi$, and since $T$ is real,
\begin{equation}\label{eq:DAT}
 D\phi=AT\phi,\qquad\ol{D\phi}=\ol A\,T\ol\phi .
\end{equation}
Thus the derivative of a holomorphic function along the transverse field $V$ is a multiple of a tangential derivative. This is
used in the following lemma, where $\operatorname{div}T$ is the divergence of $T$ with respect to $dV$.

\begin{lemma}\label{lem:parts}
Let $\Omega$, $\mathcal N$, $V$, $T$ and $A$ be as above.
\begin{enumerate}[(1)]
\item Let $\psi$ be a function of class $\smooth^1$ with compact support in $\mathcal N$, and let $\phi$ be holomorphic in a
neighborhood of $\ol\Omega\cap\supp\psi$. Then
\begin{equation}\label{eq:parts}
 \int_\Omega(D\phi)\,\psi\dvol=\int_\Omega\phi\,\mathcal T\psi\dvol,\qquad\mathcal T\psi:=-T(A\psi)-A\psi\operatorname{div}T .
\end{equation}
\item Let $f\in\smooth_c^\infty(\mathcal N)$ and let $\phi$ and $\phi_1$ be holomorphic in a neighborhood of
$\ol\Omega\cap\supp f$. Then
\begin{equation}\label{eq:parts-1}
 \int_\Omega f\,(D\phi)\,\ol{\phi_1}\dvol=-\int_\Omega f\,\frac A{\ol A}\,\phi\,\ol{D\phi_1}\dvol
  -\int_\Omega\big[T(fA)+fA\operatorname{div}T\big]\phi\,\ol{\phi_1}\dvol
\end{equation}
and
\begin{equation}\label{eq:parts-2}
 \int_\Omega f\,\phi\,\ol{D\phi_1}\dvol=-\int_\Omega f\,\frac{\ol A}A\,(D\phi)\,\ol{\phi_1}\dvol
  -\int_\Omega\big[T(f\ol A)+f\ol A\operatorname{div}T\big]\phi\,\ol{\phi_1}\dvol .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The vector field $A\psi\phi\,T$ has compact support in $\mathcal N$ and is tangent to $\bdy\Omega$. By the divergence theorem,
\[
 0=\int_\Omega\operatorname{div}(A\psi\phi\,T)\dvol=\int_\Omega\big[A\psi\,T\phi+\phi\,T(A\psi)+A\psi\phi\operatorname{div}T\big]\dvol .
\]
Since $AT\phi=D\phi$, this is \eqref{eq:parts}. If $\psi=f\ol{\phi_1}$, then
$\mathcal T\psi=-[T(fA)+fA\operatorname{div}T]\ol{\phi_1}-fA\,T\ol{\phi_1}$, and $T\ol{\phi_1}=\ol A^{\,-1}\,\ol{D\phi_1}$ by
\eqref{eq:DAT}. This gives \eqref{eq:parts-1}. If we replace $f$ by $\ol f$ and exchange $\phi$ and $\phi_1$ in
\eqref{eq:parts-1}, then the complex conjugate of the resulting identity is \eqref{eq:parts-2}, because $T$ is real.
\end{proof}

Only the values near $\ol\Omega$ are used in these formulas. So it is enough in part (1) that $\psi$ is of class $\smooth^1$ in a
neighborhood of $\ol\Omega$ and vanishes outside a compact subset of $\mathcal N$. If $\psi$ also vanishes in a neighborhood of $\bdy\Omega$,
then it is enough that $\phi$ is holomorphic in $\Omega\cap\mathcal N$. The two multipliers that occur in the proofs are
\begin{equation}\label{eq:multipliers}
 -\frac A{\ol A}=\frac{i+\varkappa}{i-\varkappa},\qquad
 B:=-1-\frac{\ol A}A=-\frac{2\varkappa}{i+\varkappa}.
\end{equation}
The first one has modulus $1$ and argument $-2\arctan\varkappa$. Therefore
\begin{equation}\label{eq:multiplier-size}
 \Big|\frac A{\ol A}\Big|=1,\qquad \Re\Big[\Big(-\frac A{\ol A}\Big)^m\Big]=\cos(2m\arctan\varkappa),\qquad |B|\le2|\varkappa| .
\end{equation}
In the situation of Lemma \ref{lem:flow} we have $|\varkappa|\le4\epsilon/c_*$ on $\mathcal N_0$ by \eqref{eq:V-near-K}. Hence the first
multiplier is close to $1$ and $B$ is close to $0$ if $\epsilon$ is small.
The condition that the real part of a power of this multiplier is positive also occurs in the proof of the theorem of Barrett \cite{Bar86D}
that is mentioned in Remark \ref{rem:fields}(3).

\subsection{Results of other authors}\label{ssec:results}

In Section \ref{sec:clusters} we have to show that certain ideals of holomorphic germs contain a power of the maximal ideal. For
this we shall use the theorem of Brian\c{c}on and Skoda in the form of a size criterion.

\begin{result}[Brian\c{c}on--Skoda \cite{BS74}; cf. \cite{Szn10}]\label{res:BS}
Let $\mathsf u_1,\dots,\mathsf u_l$ and $\varphi$ be germs of holomorphic functions at $0\in\C^n$. Suppose that
$|\varphi|\le C(|\mathsf u_1|+\dots+|\mathsf u_l|)^{\min\{n,l\}}$ near $0$ for some constant $C$. Then $\varphi$ belongs to the ideal
generated by $\mathsf u_1,\dots,\mathsf u_l$.
\end{result}

The theorem is often stated in terms of the integral closure of a power of the ideal. The size condition above is equivalent to
membership in that integral closure.

The next two facts on semialgebraic sets are also used in Section \ref{sec:clusters}. The first one is \L ojasiewicz's inequality.

\begin{result}[\L ojasiewicz; see \cite{BM88}]\label{res:loj}
Let $\mathcal K$ be a compact semialgebraic subset of $\R^N$ and let $f_1,f_2:\mathcal K\to\R$ be continuous semialgebraic functions
such that $f_1=0$ at every point of $\mathcal K$ at which $f_2=0$. Then there are constants $C,\vartheta>0$ such that
$|f_1|\le C|f_2|^\vartheta$ on $\mathcal K$.
\end{result}

The second one is the curve selection lemma.

\begin{result}[Curve selection; see \cite{Mil68,BM88}]\label{res:curve}
Let $S$ be a semialgebraic subset of $\R^N$ and let $\xi_0\in\ol S\setminus S$. Then there is a real-analytic map
$\lambda:[0,1)\to\R^N$ such that $\lambda(0)=\xi_0$ and $\lambda(s)\in S$ for $0<s<1$.
\end{result}

To approximate the normal on small cluster sets by holomorphic maps we use the theorem of Hartogs and Rosenthal.

\begin{result}[Hartogs--Rosenthal \cite{HR31}; see also \cite{Gam69}]\label{res:HR}
Let $\mathcal K$ be a compact subset of $\C$ of zero area. Then every continuous function on $\mathcal K$ is a uniform limit on
$\mathcal K$ of rational functions with poles off $\mathcal K$.
\end{result}

We recall the short proof. By duality it is enough to show that a finite complex measure $\mu$ on $\mathcal K$ that annihilates all
rational functions with poles off $\mathcal K$ is zero. The Cauchy transform $\widehat\mu(w)=\int(z-w)^{-1}\,d\mu(z)$ is locally
integrable on $\C$, and it vanishes for $w\notin\mathcal K$ by the assumption on $\mu$. Since $\mathcal K$ has zero area, $\widehat\mu=0$
almost everywhere. The distributional derivative $\partial\widehat\mu/\partial\ol w$ equals $-\pi\mu$. Hence $\mu=0$.

\section{Comparison of the boundary distances}\label{sec:distances}

In this section we prove Theorem \ref{thm:distance}. We consider the largest radius of a ball around $x\in X$ to which the germ of
$F$ at $x$ extends as a bounded holomorphic map, and we show that this radius is bounded from below by a constant multiple of a
power of $\delta_Y(F(x))$.

The construction in Subsection \ref{ssec:one-step} is the one that Edigarian \cite[Sections~2 and~3]{Edi26b} uses for proper holomorphic maps. There
the iteration is carried out for the distance to the boundary. Here it is carried out for the radius of extension.

\subsection{The extension radius}\label{ssec:radius}

We fix a number $M_0>\sup_X|F|$. For $x\in X$ let $\varrho(x)$ be the supremum of all $r\in(0,1]$ for which there is a holomorphic
map $\widetilde F_{x,r}:B(x,r)\to\C^n$ that coincides with $F$ near $x$ and satisfies $|\widetilde F_{x,r}|\le M_0$. We call
$\varrho(x)$ the \emph{extension radius} of $F$ at $x$. The map $\widetilde F_{x,r}$ is unique by the identity theorem, it exists for
each $r<\varrho(x)$, and it coincides with $F$ on $B(x,\min\{r,\delta_X(x)\})$. In particular, $\varrho\ge\min\{1,\delta_X\}$. The maps
$\widetilde F_{x,r}$ and $F$ need not coincide on the other components of $X\cap B(x,r)$. We shall never use that they do.

\begin{lemma}\label{lem:radius}
The extension radius has the following properties.
\begin{enumerate}[(1)]
\item The function $\varrho$ is continuous on $X$.
\item There is a constant $C$ that depends only on $n$, $M_0$ and the diameter of $Y$ such that
\begin{equation}\label{eq:radius-depth}
 \delta_Y(F(x))\,\varrho(x)\le C\,\delta_X(x)\qquad\text{for every }x\in X .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $x,x'\in X$ with $|x-x'|<\frac13\min\{\delta_X(x),\varrho(x)\}$. If $|x-x'|<r<\varrho(x)$, then $\widetilde F_{x,r}$
coincides with $F$ near $x'$, and its restriction to $B(x',r-|x-x'|)$ shows that $\varrho(x')\ge r-|x-x'|$. Hence
$\varrho(x')\ge\varrho(x)-|x-x'|$. It follows that $\varrho(x')$ and $\delta_X(x')$ are larger than $|x-x'|$. So the same argument
applies with $x$ and $x'$ exchanged, and we get $|\varrho(x)-\varrho(x')|\le|x-x'|$.

(2) Put $d:=\delta_X(x)$. If $d\ge\varrho(x)/4$, then \eqref{eq:radius-depth} holds with $C=4\operatorname{diam}(Y)$. Let
$d<\varrho(x)/4$. We choose $r$ with $\frac34\varrho(x)<r<\varrho(x)$ and a point $p\in\bdy X$ with $|x-p|=d$. For each point $q$ of the
segment $[x,p]$ the ball $B(q,\varrho(x)/2)$ is contained in $B(x,r)$. Hence Cauchy's estimate gives
$\|\widetilde F_{x,r}'\|\le C_nM_0/\varrho(x)$ on this segment, and therefore
\[
 |\widetilde F_{x,r}(p)-F(x)|\le C_nM_0\,\frac d{\varrho(x)} .
\]
The half-open segment $[x,p)$ is contained in $B(x,d)$, where $\widetilde F_{x,r}=F$. Thus $\widetilde F_{x,r}(p)$ is the limit of
$F(q)$ as $q\to p$ along the segment, and it belongs to $\bdy Y$ because $F$ is proper. Consequently,
$\delta_Y(F(x))\le C_nM_0\,d/\varrho(x)$.
\end{proof}

\subsection{One step of the iteration}\label{ssec:one-step}

The next lemma compares $\varrho(x)$ with the extension radius at a point $x_1$ whose image has larger depth in $Y$ than $F(x)$.

\begin{lemma}\label{lem:one-step}
There are constants $\kappa_1>1$ and $c_1\in(0,1)$ that depend only on $X$, and a constant $s_0>0$ that depends on $X$, $Y$ and
$F$, such that for each $x\in X$ with $\delta_Y(F(x))\le s_0$ there is a point $x_1\in X$ with
\begin{equation}\label{eq:one-step}
 \delta_Y(F(x_1))\ge\kappa_1\,\delta_Y(F(x)),\qquad\varrho(x)\ge c_1\,\varrho(x_1).
\end{equation}
\end{lemma}

\begin{proof}
\emph{An auxiliary function.} Put $\Theta(\zeta):=-\zeta/(40-36\zeta)$. This function is holomorphic for $|\zeta|<\frac{10}9$,
$\Theta(0)=0$, and $|\Theta|\le\frac14$ on $\ol\D$. Moreover,
\begin{equation}\label{eq:Theta}
 \Re\Theta(\zeta)\ge b_0:=\tfrac1{91}\qquad\text{if }|\zeta|=1\text{ and }\Re\zeta\le\tfrac12 .
\end{equation}
Indeed, with $r=\frac9{10}$ we have $72\,\Theta(\zeta)=1-\frac{1+r\zeta}{1-r\zeta}$, so that
$72\Re\Theta(\zeta)=1-\frac{1-r^2}{|1-r\zeta|^2}$ for $|\zeta|=1$. If $\Re\zeta\le\frac12$, then $|1-r\zeta|^2\ge1+r^2-r=0.91$, and
\eqref{eq:Theta} follows since $1-r^2=0.19$.

\emph{Choice of the constants.} We make the following choices, in this order.
\begin{enumerate}[(i)]
\item Let $r_0\in(0,r_X/2)$ be so small that $|\nabla\delta_X(z)-\nabla\delta_X(x)|\le2b_0$ whenever $x\in X$, $\delta_X(x)\le r_0$ and
$|z-x|\le r_0$.
\item Let $h_0\in(0,\frac12]$ be such that $\operatorname{diam}(X)\,h_0\le r_0/2$.
\item Put $\eta_0:=\min\{1,2r_0\}$, $\kappa_1:=1+h_0/4$ and $c_1:=\eta_0b_0/2$.
\item By Taylor's formula there is a constant $C_Y$ such that
$\delta_Y(y+v)\ge\delta_Y(y)+\Re\ip v{\nabla\delta_Y(y)}-C_Y|v|^2$ for all $y\in Y$ and $v\in\C^n$ with $\delta_Y(y)\le r_Y/4$ and
$|v|\le r_Y/4$. Let $s_0\in(0,r_Y/4]$ be so small that $C_Yh_0s_0\le\frac14$ and that $\delta_Y(F(x))\le s_0$ implies
$\delta_X(x)\le r_0$. The last requirement can be met because $F$ is proper.
\end{enumerate}
The numbers $r_0$, $h_0$, $\eta_0$, $\kappa_1$ and $c_1$ depend only on $X$. Note that $c_1<\frac14$.

\emph{A disc through $x$.} Let $x\in X$ with $s:=\delta_Y(F(x))\le s_0$. Put $y:=F(x)$, $\nu':=\nabla\delta_Y(y)$ and
\[
 \gamma(\zeta):=G(y+h_0s\zeta\nu').
\]
Since $B(y,s)\subset Y$ and $h_0\le\frac12$, the map $\gamma$ is holomorphic for $|\zeta|<2$, and $\gamma(0)=x$. We apply the Schwarz
lemma to the map $\xi\mapsto G(y+s\xi\nu')-x$ on $\D$, whose norm is at most $\operatorname{diam}(X)$. This gives
\begin{equation}\label{eq:disc-close}
 |\gamma(\zeta)-x|\le\operatorname{diam}(X)\,h_0\le r_0/2\qquad\text{for }|\zeta|\le1 .
\end{equation}
Let $I:=\{\zeta\in\bdy\D:\Re\zeta\ge\frac12\}$. For $\zeta\in I$ the choice of $s_0$ gives
\begin{equation}\label{eq:depth-gain}
 \delta_Y(F(\gamma(\zeta)))=\delta_Y(y+h_0s\zeta\nu')\ge s+h_0s\Re\zeta-C_Yh_0^2s^2\ge\Big(1+\frac{h_0}4\Big)s=\kappa_1s .
\end{equation}
By Lemma \ref{lem:radius} the number $\mu_0:=\min_{\zeta\in I}\varrho(\gamma(\zeta))$ is positive, and $\mu_0\le1$. Let $\zeta_1\in I$ be a
point at which the minimum is attained and put $x_1:=\gamma(\zeta_1)$. By \eqref{eq:depth-gain} the point $x_1$ satisfies the first
inequality in \eqref{eq:one-step}. It remains to prove that $\varrho(x)\ge c_1\mu_0$.

\emph{A deformation of the disc.} Put $\nu_x:=\nabla\delta_X(x)$ and $v(\zeta):=\eta_0\mu_0\Theta(\zeta)\nu_x$. Then
$|v|\le\eta_0\mu_0/4\le r_0/2$ on $\ol\D$. Let $|\zeta|=1$, $\Re\zeta\le\frac12$ and $0\le\tau\le1$. By \eqref{eq:disc-close} the
point $\gamma(\zeta)+\tau v(\zeta)$ has distance at most $r_0$ from $x$, and $\delta_X(x)\le r_0$ by the choice of $s_0$. Hence, with
$\nabla\delta_X$ evaluated at $\gamma(\zeta)+\tau v(\zeta)$,
\begin{align*}
 \frac{d}{d\tau}\,\delta_X(\gamma(\zeta)+\tau v(\zeta))
 &=\eta_0\mu_0\Re\big(\Theta(\zeta)\ip{\nu_x}{\nabla\delta_X}\big)\\
 &\ge\eta_0\mu_0\big(\Re\Theta(\zeta)-|\Theta(\zeta)|\,|\nabla\delta_X-\nu_x|\big)
 \ge\eta_0\mu_0\Big(b_0-\frac{b_0}2\Big).
\end{align*}
It follows that
\begin{equation}\label{eq:push}
 \delta_X(\gamma(\zeta)+\tau v(\zeta))\ge\delta_X(\gamma(\zeta))+\tau\eta_0\mu_0b_0/2,\qquad0\le\tau\le1 .
\end{equation}
In particular, all these points belong to $X$.

\emph{The averaged map.} For $\zeta\in I$ put $\widetilde F_\zeta:=\widetilde F_{\gamma(\zeta),\mu_0/2}$, which exists because
$\varrho(\gamma(\zeta))\ge\mu_0$. We claim that $(\zeta,\xi)\mapsto\widetilde F_\zeta(\gamma(\zeta)+\xi)$ is continuous on
$I\times B(0,\mu_0/2)$. Let $\zeta'\in I$. If $\zeta\in I$ is close to $\zeta'$, then
$|\gamma(\zeta)-\gamma(\zeta')|<\min\{\delta_X(\gamma(\zeta')),\mu_0/2\}$. In this case $\widetilde F_{\zeta'}$ and $\widetilde F_\zeta$
coincide with $F$ near $\gamma(\zeta)$. So they coincide on the intersection of the balls $B(\gamma(\zeta'),\mu_0/2)$ and
$B(\gamma(\zeta),\mu_0/2)$, which is convex. The claim follows from the continuity of $\widetilde F_{\zeta'}$.

For $\tau\in\C$ and $\xi\in\C^n$ we put
\[
 \mathcal A(\tau,\xi):=\frac1{2\pi}\int_I\widetilde F_\zeta(\gamma(\zeta)+\tau v(\zeta)+\xi)\,|d\zeta|
 +\frac1{2\pi}\int_{\bdy\D\setminus I}F(\gamma(\zeta)+\tau v(\zeta)+\xi)\,|d\zeta|,
\]
whenever the arguments lie in the domains of $\widetilde F_\zeta$ and of $F$. Let $\tau=1$ and $|\xi|<c_1\mu_0$. For $\zeta\in I$ we have
$|v(\zeta)+\xi|<\frac{\mu_0}4+\frac{\mu_0}4=\frac{\mu_0}2$. For $\zeta\in\bdy\D\setminus I$ we have
$\delta_X(\gamma(\zeta)+v(\zeta)+\xi)>0$ by \eqref{eq:push} and $c_1=\eta_0b_0/2$. Hence $\mathcal A(1,\cdot)$ is a holomorphic map on
$B(0,c_1\mu_0)$ with $|\mathcal A(1,\cdot)|\le M_0$. If we show that
\begin{equation}\label{eq:germ}
 \mathcal A(1,\xi)=F(x+\xi)\qquad\text{for all sufficiently small }\xi,
\end{equation}
then $z\mapsto\mathcal A(1,z-x)$ extends the germ of $F$ at $x$ to $B(x,c_1\mu_0)$, and $\varrho(x)\ge c_1\mu_0=c_1\varrho(x_1)$ follows.

\emph{Proof of \eqref{eq:germ}.} By \eqref{eq:push} the points $\gamma(\zeta)+\tau v(\zeta)$ with $|\zeta|=1$, $\Re\zeta\le\frac12$ and
$0\le\tau\le1$ form a compact subset of $X$. Hence there are a connected neighborhood $\mathcal S$ of $[0,1]$ in $\C$ and a number
$r_1>0$ such that $\mathcal A$ is defined and holomorphic on $\mathcal S\times B(0,r_1)$. Let
$\mu_1:=\min_{|\zeta|\le1}\delta_X(\gamma(\zeta))>0$. If $|\tau|\max_{\ol\D}|v|+|\xi|<\min\{\mu_1,\mu_0/2\}$, then
$\widetilde F_\zeta(\gamma(\zeta)+\tau v(\zeta)+\xi)=F(\gamma(\zeta)+\tau v(\zeta)+\xi)$ for $\zeta\in I$, and the map
$\zeta\mapsto F(\gamma(\zeta)+\tau v(\zeta)+\xi)$ is holomorphic in a neighborhood of $\ol\D$. By the mean value property,
\[
 \mathcal A(\tau,\xi)=F(\gamma(0)+\tau v(0)+\xi)=F(x+\xi).
\]
Thus, for each sufficiently small $\xi$, the holomorphic map $\mathcal A(\cdot,\xi)$ is constant near $\tau=0$ with the value
$F(x+\xi)$. By the identity theorem it has this value at $\tau=1$. This proves \eqref{eq:germ} and the lemma.
\end{proof}

\subsection{Proof of Theorem \ref{thm:distance}}\label{ssec:proof-distance}

Let $x\in X$ and $s:=\delta_Y(F(x))$. We first show that
\begin{equation}\label{eq:one-sided-distance}
 \delta_Y(F(x))\le C\,\delta_X(x)^{\alpha_1}\qquad\text{for every }x\in X
\end{equation}
with a constant $\alpha_1\in(0,1]$ that depends only on $X$. If $s>s_0$, then $\delta_X(x)$ is bounded from below by a positive
constant, because $F$ is proper, and \eqref{eq:one-sided-distance} holds for a suitable $C$. Let $s\le s_0$. We put $x_0:=x$ and apply
Lemma \ref{lem:one-step} repeatedly. As long as $\delta_Y(F(x_j))\le s_0$, we obtain a point $x_{j+1}$ with
$\delta_Y(F(x_{j+1}))\ge\kappa_1\delta_Y(F(x_j))$ and $\varrho(x_j)\ge c_1\varrho(x_{j+1})$. Hence $\delta_Y(F(x_j))\ge\kappa_1^js$, and the
iteration stops at a first index $k$ with $\delta_Y(F(x_k))>s_0$. Since $\kappa_1^{k-1}s\le s_0$, we have
\[
 k\le1+\frac{\log(s_0/s)}{\log\kappa_1}.
\]
The point $x_k$ belongs to the compact subset $G(\{y\in Y:\delta_Y(y)\ge s_0\})$ of $X$, on which $\varrho$ is bounded from below by a
constant $\varrho_0>0$. Therefore
\[
 \varrho(x)\ge c_1^k\varrho_0\ge c_1\varrho_0\Big(\frac s{s_0}\Big)^{A_0},\qquad A_0:=\frac{\log(1/c_1)}{\log\kappa_1}.
\]
By \eqref{eq:radius-depth} we get $s^{A_0+1}\le C\delta_X(x)$. This is \eqref{eq:one-sided-distance} with $\alpha_1:=1/(A_0+1)$. The
constants $\kappa_1$ and $c_1$ depend only on $X$, and so does $\alpha_1$.

We now interchange $F$ and $G$. This gives $\delta_X(x)\le C\delta_Y(F(x))^{\alpha_2}$ for every $x\in X$, where $\alpha_2\in(0,1]$ depends
only on $Y$. Since $\delta_X$ and $\delta_Y$ are bounded, both estimates hold with the exponent $\alpha:=\min\{\alpha_1,\alpha_2\}$. The
estimate $\delta_X(x)\le C\delta_Y(F(x))^\alpha$ is equivalent to the first inequality in \eqref{eq:distance} for a suitable constant.
This completes the proof of Theorem \ref{thm:distance}.\qed

\section{The growth exponent on the target}\label{sec:growth}

In this section we measure how fast the derivatives of the functions $JP(F)$, $P\in\mathcal P_m$, grow near $\bdy X$. We localize
this growth over neighborhoods of the points of $\ol Y$. In this way we avoid any use of the continuity of $F$ up to the boundary.

Throughout Sections \ref{sec:growth}, \ref{sec:transverse} and \ref{sec:pairing} we fix an integer $m\ge1$ and put
\[
 \mathbf h:=(JP(F))_{P\in\mathcal P_m}.
\]
The objects constructed below depend on $m$. This applies in particular to the function $q$, the affine function $L$, the point
$y_*$, the number $Q$, the set $K$ and, in Section \ref{sec:transverse}, to the number $\epsilon$ and the field $V$. We do not show
this dependence in the notation. From now on, $\alpha$ is the constant of Theorem \ref{thm:distance}.

\subsection{An estimate on layers}\label{ssec:layers}

\begin{lemma}\label{lem:layers}
We have $\mathbf h\in L^2(X)$, and there is a constant $C$ that depends on $m$, $X$, $Y$ and $F$ such that
\begin{equation}\label{eq:layers}
 \|\mathbf h\|_{m,X_r}\le C\,r^{-m+\alpha/2}\qquad\text{for }0<r\le1 .
\end{equation}
\end{lemma}

\begin{proof}
The change of variables $y=F(x)$ gives $\int_X|JP(F)|^2\dvol=\int_Y|P|^2\dvol<\infty$. In the same way, the second inequality in
\eqref{eq:distance} gives
\begin{equation}\label{eq:collar-mass}
 \int_{\{\delta_X<r\}}|\mathbf h|^2\dvol\le C\operatorname{Vol}\{y\in Y:\delta_Y(y)<Cr^\alpha\}\le C'r^\alpha,\qquad r>0 .
\end{equation}
Let $|\beta|=j\le m$ and let $x\in X$ with $r<\delta_X(x)\le2r$. Cauchy's estimate on the ball $B(x,r/2)$ gives
$|\partial^\beta\mathbf h(x)|^2\le Cr^{-2j-2n}\int_{B(x,r/2)}|\mathbf h|^2\dvol$. We integrate over all such $x$, exchange the order of
integration, and use \eqref{eq:collar-mass}. This gives
\[
 \int_{\{r<\delta_X\le2r\}}|\partial^\beta\mathbf h|^2\dvol\le Cr^{-2j}\int_{\{r/2<\delta_X<5r/2\}}|\mathbf h|^2\dvol\le Cr^{\alpha-2j}.
\]
We sum this estimate over the layers $\{2^ir<\delta_X\le2^{i+1}r\}$, $i\ge0$, which cover $X_r$. For $1\le j\le m$ we have
$\alpha-2j<0$, so that the sum is at most a constant multiple of its first term. For $j=0$ we use that $\mathbf h\in L^2(X)$. Since $r\le1$,
the total is at most $Cr^{\alpha-2m}$.
\end{proof}

\subsection{The exponent and its maximizer}\label{ssec:maximizer}

Let $t_0>0$. For a function $f:(0,t_0)\to[0,\infty)$ we call
\[
 \mathfrak e(f):=\limsup_{t\downarrow0}\frac{\log(1+f(t))}{\log(1/t)}
\]
the \emph{growth exponent} of $f$. For a number $e\ge0$ we have $\mathfrak e(f)\le e$ if and only if for each $\varepsilon'>0$ there is a
constant $C$ with $f(t)\le Ct^{-e-\varepsilon'}$ for all small $t$. It follows that
\begin{equation}\label{eq:growth-rules}
 \mathfrak e(f_1+f_2)\le\max\{\mathfrak e(f_1),\mathfrak e(f_2)\},\qquad\mathfrak e(f_1f_2)\le\mathfrak e(f_1)+\mathfrak e(f_2),\qquad
 \mathfrak e(\poly f)\le\mathfrak e(f),
\end{equation}
and that $t\mapsto f(ct)$ has the same growth exponent as $f$ for each constant $c>0$.

For $y\in\ol Y$ we define
\begin{equation}\label{eq:q}
 q(y):=\inf_{U\ni y}\limsup_{r\downarrow0}\frac{\log(1+\|\mathbf h\|_{m,X_r\cap F^{-1}(U)})}{\log(1/r)},
\end{equation}
where the infimum is taken over all open neighborhoods $U$ of $y$ in $\C^n$. The number $q(y)$ measures the growth of the derivatives
of $\mathbf h$ on the part of $X$ that $F$ maps close to $y$.

\begin{lemma}\label{lem:exponent}
The function $q$ is upper semicontinuous on $\ol Y$, it satisfies $0\le q\le m-\alpha/2$, and it is zero on $Y$.
\end{lemma}

\begin{proof}
If $q(y)<e$, then there is a neighborhood $U$ of $y$ for which the limsup in \eqref{eq:q} is less than $e$. Since $U$ is also a
neighborhood of each $y'\in U\cap\ol Y$, we get $q(y')<e$ for these $y'$. This proves the upper semicontinuity. It is clear that $q\ge0$, and
the upper bound follows from \eqref{eq:layers}. If $y\in Y$, we choose $U$ relatively compact in $Y$. Then $F^{-1}(U)$ is relatively compact in $X$, the norms in
\eqref{eq:q} are bounded, and $q(y)=0$.
\end{proof}

We shall eventually show that $q\equiv0$. If $q$ is not identically zero, we use the following lemma to pass to a situation in which
the exponent has only one maximizer.

\begin{lemma}\label{lem:maximizer}
Suppose that $\max_{\ol Y}q>0$, and let
\begin{equation}\label{eq:a}
 0<a<\min\{\alpha/8,\ \tfrac12\max_{\ol Y}q\}.
\end{equation}
Then there is a complex affine function $L$ on $\C^n$ with $|dL|\le\frac12$ such that the function $\ell:=\Re L$ has the following
properties.
\begin{enumerate}[(1)]
\item $-a<\ell<0$ on $\ol Y$.
\item The function $q+\ell$ attains its maximum over $\ol Y$ at exactly one point $y_*$.
\item The number $Q:=\max_{\ol Y}(q+\ell)$ is positive, and $y_*\in\bdy Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\xi\in\C^n=\R^{2n}$ let $\varphi(\xi):=\max_{y\in\ol Y}(q(y)+\Re\ip y\xi)$. The maximum exists by Lemma \ref{lem:exponent}. As a
maximum of affine functions with uniformly bounded gradients, $\varphi$ is convex and Lipschitz on $\R^{2n}$. Let $y$ be a maximizer
for $\xi$. Then $\varphi(\xi')\ge q(y)+\Re\ip y{\xi'}=\varphi(\xi)+\Re\ip y{\xi'-\xi}$ for every $\xi'$, i.e., $y$ is a
subgradient of $\varphi$ at $\xi$. By Rademacher's theorem $\varphi$ is differentiable at almost every $\xi$. At such a point the
gradient is the only subgradient, and therefore the maximizer is unique. We choose a point $\xi$ of this kind with $|\xi|\le\frac12$ and
$2|\xi|\sup_{y\in Y}|y|<a$. The oscillation of $y\mapsto\Re\ip y\xi$ on $\ol Y$ is less than $a$. Hence there is a real constant $c_\xi$
such that $L(y):=\ip y\xi-c_\xi$ satisfies (1), and (2) holds by the choice of $\xi$. Finally, $Q\ge\max q-a>0$ by \eqref{eq:a}. Since
$q+\ell=\ell<0$ on $Y$, the point $y_*$ belongs to $\bdy Y$.
\end{proof}

\subsection{The weighted vector}\label{ssec:weighted}

For a complex affine function $\Lambda$ on $\C^n$ and $N\in\R$ we put $\mathbf g_N^\Lambda:=e^{N\Lambda(F)}\mathbf h$. At the scale $t$ we use
the weight $N=N_t=\log(1/t)$, for which $|e^{N_t\Lambda(F)}|=t^{-\Re\Lambda(F)}$.

\begin{lemma}\label{lem:weighted-growth}
Let $\Lambda$ be a complex affine function on $\C^n$ with $|d\Lambda|\le1$ and $\Re\Lambda<0$ on $\ol Y$. Let $S$ be a nonempty closed
subset of $\ol Y$ and let $c>0$. Then the growth exponent of the function
$t\mapsto\|\mathbf g^\Lambda_{N_t}\|_{m,X_{ct}\cap F^{-1}(S)}$ is at most $\max\{0,\max_S(q+\Re\Lambda)\}$.
\end{lemma}

\begin{proof}
Let $\varepsilon'>0$. Each $y\in S$ has a neighborhood $U$ for which the limsup in \eqref{eq:q} is less than
$q(y)+\varepsilon'$ and on which $|\Re\Lambda-\Re\Lambda(y)|<\varepsilon'$. Finitely many of these neighborhoods, say
$U_1,\dots,U_k$ belonging to $y_1,\dots,y_k\in S$, cover $S$. We apply Lemma \ref{lem:weight} with $P_1=1$, $N=N_t$ and $N'=0$ to the
functionals $f\mapsto\partial^\beta f(x)$, $|\beta|\le m$. For $x\in F^{-1}(U_i)$ this gives
\[
 |\partial^\beta\mathbf g^\Lambda_{N_t}(x)|\le C(1+N_t)^m\,t^{-\Re\Lambda(F(x))}|\partial^\beta\mathbf h(x)|
 \le\poly\,t^{-\Re\Lambda(y_i)-\varepsilon'}|\partial^\beta\mathbf h(x)| .
\]
Therefore, for all small $t$,
\[
 \|\mathbf g^\Lambda_{N_t}\|_{m,X_{ct}\cap F^{-1}(S)}
 \le\sum_{i=1}^k\poly\,t^{-\Re\Lambda(y_i)-\varepsilon'}\|\mathbf h\|_{m,X_{ct}\cap F^{-1}(U_i)}
 \le\sum_{i=1}^k\poly\,t^{-\Re\Lambda(y_i)-q(y_i)-2\varepsilon'} .
\]
Since $\varepsilon'$ is arbitrary, the lemma follows.
\end{proof}

Suppose now that $\max_{\ol Y}q>0$ and let $L$ and $\ell=\Re L$ be as in Lemma \ref{lem:maximizer}. We write
\begin{equation}\label{eq:gN}
 \mathbf g_N:=\mathbf g_N^L=e^{NL(F)}\mathbf h .
\end{equation}
For $x\in X$, for a functional $D_0$ as in Lemma \ref{lem:weight}, and for $N,N'\in\R$, that lemma with $P_1=1$ gives
\begin{equation}\label{eq:weight-g}
 |D_0\mathbf g_N(x)|\le C(1+|N-N'|)^m\,e^{(N-N')\ell(F(x))}\,|D_0\mathbf g_{N'}(x)| .
\end{equation}
Here $D_0$ is applied to each component, and $C$ depends only on $m$, $n$ and $\sup_Y|y|$.

\begin{lemma}\label{lem:Q}
Suppose that $\max_{\ol Y}q>0$, let $L$, $y_*$ and $Q$ be as in Lemma \ref{lem:maximizer}, and let $c>0$. Then:
\begin{enumerate}[(1)]
\item $\|\mathbf g_N\|_{L^2(X)}\le\|\mathbf h\|_{L^2(X)}$ for every $N\ge0$.
\item The growth exponent of $t\mapsto\|\mathbf g_{N_t}\|_{m,X_{ct}}$ is equal to $Q$.
\item If $S$ is a closed subset of $\ol Y$ with $y_*\notin S$, then the growth exponent of
$t\mapsto\|\mathbf g_{N_t}\|_{m,X_{ct}\cap F^{-1}(S)}$ is less than $Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) holds because $|\mathbf g_N|=e^{N\ell(F)}|\mathbf h|$ and $\ell<0$ on $\ol Y$. By Lemma \ref{lem:weighted-growth} with $\Lambda=L$
and $S=\ol Y$, the growth exponent in (2) is at most $Q$. In (3) we may assume that $S\ne\emptyset$. Since $q+\ell$ is upper
semicontinuous and $y_*\notin S$ is its only maximizer, we have $\max_S(q+\ell)<Q$. Since $Q>0$, part (3) follows from the same lemma.

It remains to show that the growth exponent $e$ in (2) is at least $Q$. Let $\varepsilon'>0$ and let $U$ be a neighborhood of $y_*$ with
$\ell>\ell(y_*)-\varepsilon'$ on $U$. For $x\in F^{-1}(U)$ and $|\beta|\le m$, \eqref{eq:weight-g} with $N=0$ and $N'=N_t$ gives
\[
 |\partial^\beta\mathbf h(x)|\le C(1+N_t)^m\,t^{\ell(F(x))}|\partial^\beta\mathbf g_{N_t}(x)|
 \le\poly\,t^{\ell(y_*)-\varepsilon'}|\partial^\beta\mathbf g_{N_t}(x)| .
\]
Hence $\|\mathbf h\|_{m,X_{ct}\cap F^{-1}(U)}\le\poly\,t^{\ell(y_*)-\varepsilon'}\|\mathbf g_{N_t}\|_{m,X_{ct}}$. By the definition of $q$ the
growth exponent of the left side is at least $q(y_*)$, and $q(y_*)=Q-\ell(y_*)>0$. Since $\ell(y_*)<0$, it follows that
$q(y_*)\le e-\ell(y_*)+\varepsilon'$, i.e., $Q\le e+\varepsilon'$. Since $\varepsilon'$ is arbitrary, we get $e\ge Q$.
\end{proof}

\section{The transverse derivative}\label{sec:transverse}

In this section we show that, near the cluster set $K_{y_*}$, the growth exponent $Q$ is attained by the derivative of order $m$
along a single holomorphic vector field.

\subsection{The setting}\label{ssec:setting}

In this section and in Section \ref{sec:pairing} we assume that $\max_{\ol Y}q>0$, and we fix $a$, $L$, $\ell$, $y_*$ and $Q$ as in
Lemma \ref{lem:maximizer}. We put
\[
 K:=K_{y_*}
\]
and assume that $K$ admits almost normal holomorphic fields. Let $c_*$ and $C_*$ be constants as in Definition
\ref{def:normal-fields} for this set. We fix a number $\epsilon\in(0,1]$ and a holomorphic map $V$ from a neighborhood of $K$ to
$\C^n$ such that
\begin{equation}\label{eq:V-on-K}
 |V|\le C_*,\qquad\Re\ip V\nu\ge c_*,\qquad|\Im\ip V\nu|\le\epsilon\qquad\text{on }K .
\end{equation}
The number $\epsilon$ will be specified in Proposition \ref{prop:lower-bound}. Let $c_0$, $\mathcal N_2\Subset\mathcal N_1\Subset\mathcal N_0$,
$s_V$ and $\Phi_z$ be as in Lemma \ref{lem:flow} with $\Omega=X$. We also fix a function $\eta\in\smooth_c^\infty(\mathcal N_2)$ with
$0\le\eta\le1$ that is equal to $1$ in a neighborhood of $K$, and a neighborhood $\mathcal N_3$ of $K$ such that $\ol{\mathcal N_3}$ is
contained in the interior of $\{\eta=1\}$. These assumptions are in force in all statements of this section and of Section
\ref{sec:pairing}.

We have to keep track of the constants that enter the choice of $\epsilon$. We call a constant \emph{admissible} if it depends only
on $n$, $m$, $c_*$, $C_*$ and $\sup_{y\in Y}|y|$. An admissible constant does not depend on $\epsilon$, on $V$ and its derivatives, on
$\mathcal N_0,\dots,\mathcal N_3$, or on $\eta$. The number $c_0$ is admissible. We need not list the number $a$ and the function $L$, because
only the inequalities $a<\frac18$ and $|dL|\le\frac12$ are used.

At the scale $t$ we use the vector $\mathbf g_{N_t}$ from \eqref{eq:gN}. A shift does not change the weight, i.e.,
$(D^j\mathbf g_{N_t})_s$ is the function $x\mapsto(D^j\mathbf g_{N_t})(\Phi_s(x))$ also if $s\ne t$. We consider the function
\begin{equation}\label{eq:M}
 M(t):=\big\|\sqrt\eta\,(D^m\mathbf g_{N_t})_t\big\|_{L^2(X)},\qquad 0<t<s_V .
\end{equation}
By \eqref{eq:flow-depth} the shift by $t$ maps $X\cap\supp\eta$ into $X_{c_*t/2}$. So the integrand in \eqref{eq:M} is bounded for each
$t$, and $M$ is a continuous function of $t$. The aim of this section is to prove the following proposition.

\begin{proposition}\label{prop:transverse}
In the setting of Subsection \ref{ssec:setting}, the growth exponent of $M$ is $Q$, i.e.,
\[
 \limsup_{t\downarrow0}\frac{\log(1+M(t))}{\log(1/t)}=Q .
\]
\end{proposition}

\subsection{Tangential derivatives}\label{ssec:tangential}

We first show that the derivatives of $\mathbf g_{N_t}$ of order less than $m$, and the derivatives of order $m$ with at least one
complex tangential direction, have a growth exponent that is smaller than $Q$. By a smooth $(1,0)$ vector field on $\mathcal N_0$ we
mean a field $Z=\sum_jb_j\partial_j$ with $b_j\in\smooth^\infty(\ol{\mathcal N_0})$.

\begin{lemma}\label{lem:tangential}
Let $c>0$.
\begin{enumerate}[(1)]
\item The growth exponent of $t\mapsto\|\mathbf g_{N_t}\|_{m-1,X_{ct}}$ is at most $(1-\frac1m)Q$.
\item Let $Z$ be a smooth $(1,0)$ vector field on $\mathcal N_0$ with $Z\delta_X=0$, let $\widetilde\chi\in\smooth_c^\infty(\mathcal N_0)$ be real-valued
and let $|\beta|=m-1$. Then the growth exponent of $t\mapsto\|\widetilde\chi\,Z\partial^\beta\mathbf g_{N_t}\|_{L^2(X_{ct})}$ is at most
$(1-\frac1{2m})Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For small $r\ge0$ the map $x\mapsto x+r\beta_1(\delta_X(x))\nabla\delta_X(x)$, where $\beta_1$ is a cutoff function on $\R$ that is equal
to $1$ near $0$, is a diffeomorphism from $\ol X$ onto $\ol{X_r}$. The derivatives of these maps and of their inverses are bounded
independently of $r$. For a holomorphic function, the norm \eqref{eq:norm} is equivalent to the Sobolev norm of order $m$. Hence the
Sobolev interpolation inequality on $X$ gives
\[
 \|\mathbf g_{N_t}\|_{m-1,X_{ct}}\le C\,\|\mathbf g_{N_t}\|_{L^2(X)}^{1/m}\,\|\mathbf g_{N_t}\|_{m,X_{ct}}^{1-1/m}
\]
with a constant $C$ that does not depend on $t$. Now (1) follows from parts (1) and (2) of Lemma \ref{lem:Q}.

(2) Let $f$ be a component of $\partial^\beta\mathbf g_{N_t}$. The field $\ol Z$ satisfies $\ol Z\delta_X=0$, so that it is tangent to
$\bdy X_{ct}$, and $\ol Zf=0$. Since $\ol{Zf}=\ol Z\,\ol f$ and $\ol ZZf=[\ol Z,Z]f$, the divergence theorem gives
\begin{align*}
 \int_{X_{ct}}\widetilde\chi^{\,2}|Zf|^2\dvol
 &=\int_{X_{ct}}\widetilde\chi^{\,2}\,(Zf)\,\ol Z\,\ol f\dvol\\
 &=-\int_{X_{ct}}\widetilde\chi^{\,2}\,([\ol Z,Z]f)\,\ol f\dvol
  -\int_{X_{ct}}\big(\ol Z\widetilde\chi^{\,2}+\widetilde\chi^{\,2}\operatorname{div}\ol Z\big)(Zf)\,\ol f\dvol .
\end{align*}
The boundary term vanishes because $\ol Z$ is tangent to $\bdy X_{ct}$. Consequently,
\[
 \|\widetilde\chi\,Zf\|_{L^2(X_{ct})}^2\le C\,\|f\|_{L^2(X_{ct})}\big(\|\nabla f\|_{L^2(X_{ct})}+\|f\|_{L^2(X_{ct})}\big)
 \le C\,\|\mathbf g_{N_t}\|_{m-1,X_{ct}}\|\mathbf g_{N_t}\|_{m,X_{ct}} .
\]
By (1) and Lemma \ref{lem:Q} the growth exponent of the right side is at most $(1-\frac1m)Q+Q$. This proves (2).
\end{proof}

Next we express all derivatives of order $m$ by the derivative along $V$, tangential derivatives and derivatives of lower order. We
write $V=\sum_kV_k\partial_k$ for the corresponding $(1,0)$ vector field on $\mathcal N_0$. Since $d\delta_X(V)=2\Re(V\delta_X)$, where
$V\delta_X:=\sum_kV_k\partial_k\delta_X$, we have $|V\delta_X|\ge c_*/4$ on $\mathcal N_0$ by \eqref{eq:V-near-K}. Hence
\[
 a_j:=\frac{\partial_j\delta_X}{V\delta_X},\qquad Z_j:=\partial_j-a_jV,\qquad1\le j\le n,
\]
are smooth on $\mathcal N_0$, and $Z_j\delta_X=0$. For a holomorphic function $f$ the derivatives of order $m$ are the values of a symmetric
$m$-linear form on the coordinate vectors $\partial_{j_1},\dots,\partial_{j_m}$. We substitute $\partial_j=a_jV+Z_j$ in each slot. The
term that contains only $V$ is a multiple of $D^mf$ up to derivatives of order less than $m$, and in each other term at least one
slot is occupied by some $Z_j$. Therefore
\begin{equation}\label{eq:split}
 \sum_{|\beta|=m}|\partial^\beta f|\le C\Big(|D^mf|+\sum_{j=1}^n\sum_{|\beta|=m-1}|Z_j\partial^\beta f|
 +\sum_{|\beta|<m}|\partial^\beta f|\Big)\qquad\text{on }\mathcal N_1\cap X .
\end{equation}

\subsection{Proof of Proposition \ref{prop:transverse}}\label{ssec:proof-transverse}

\emph{The upper bound.} By \eqref{eq:change} and \eqref{eq:flow-depth},
\begin{equation}\label{eq:M-upper}
 M(t)^2\le2\int_{\Phi_t(X\cap\supp\eta)}|D^m\mathbf g_{N_t}|^2\dvol\le C\,\|\mathbf g_{N_t}\|_{m,X_{c_*t/2}}^2 .
\end{equation}
By Lemma \ref{lem:Q}(2) the growth exponent of $M$ is at most $Q$.

\emph{The lower bound.} Put $\widehat C:=2C_*+1$. If $t$ is small and $x\in\mathcal N_3$ satisfies $\delta_X(x)>\widehat C t$, then
$|\Phi_{-t}(x)-x|\le2C_*t$ by \eqref{eq:flow-depth} with $\tau=0$, and therefore $\Phi_{-t}(x)\in X\cap\{\eta=1\}$. Hence, by
\eqref{eq:change},
\begin{equation}\label{eq:M-lower}
 \int_{\mathcal N_3\cap X_{\widehat C t}}|D^m\mathbf g_{N_t}|^2\dvol
 \le2\int_{X\cap\{\eta=1\}}|(D^m\mathbf g_{N_t})_t|^2\dvol\le2M(t)^2 .
\end{equation}
Here we applied \eqref{eq:change} to the shift by $-t$ and the function $|(D^m\mathbf g_{N_t})_t|^2$.

By Lemma \ref{lem:Q}(2) the growth exponent of $t\mapsto\|\mathbf g_{N_t}\|_{m,X_{\widehat C t}}$ is $Q$. We split this norm into the
following parts.
\begin{enumerate}[(i)]
\item The norm over $X_{\widehat C t}\setminus\mathcal N_3$. By Lemma \ref{lem:cluster}(2) there is a neighborhood $U$ of $y_*$ with
$F^{-1}(U)\subset\mathcal N_3$. Thus $X\setminus\mathcal N_3\subset F^{-1}(S)$ for the closed set $S:=\ol Y\setminus U$, which does not
contain $y_*$. By Lemma \ref{lem:Q}(3) this part has a growth exponent less than $Q$.
\item The derivatives of order less than $m$ on $\mathcal N_3\cap X_{\widehat C t}$, and the terms $Z_j\partial^\beta\mathbf g_{N_t}$ in
\eqref{eq:split} on the same set. By Lemma \ref{lem:tangential}, applied with a function $\widetilde\chi$ that is equal to $1$ on $\mathcal N_3$,
their growth exponents are at most $(1-\frac1{2m})Q<Q$.
\item The norm $\|D^m\mathbf g_{N_t}\|_{L^2(\mathcal N_3\cap X_{\widehat C t})}$, which is at most $\sqrt2M(t)$ by \eqref{eq:M-lower}.
\end{enumerate}
By \eqref{eq:split} the norm $\|\mathbf g_{N_t}\|_{m,X_{\widehat C t}}$ is bounded by a constant multiple of the sum of these terms. By
\eqref{eq:growth-rules} at least one of them has growth exponent at least $Q$. This can only be the last one. Hence the growth
exponent of $M$ is at least $Q$, and the proof is complete.\qed

\section{A pairing with a positive leading term}\label{sec:pairing}

In this section we study an integral that pairs the derivative $D^{2m}\mathbf g_{N_t}$, shifted by $2t$, with $\mathbf g_{N_t}$. We
show that its real part is at least $\frac12M(t)^2$ for certain arbitrarily small $t$, provided that the number $\epsilon$ in
\eqref{eq:V-on-K} is small. The setting and the notation are those of Subsection \ref{ssec:setting}.

Let $0<t<s_V/8$ and put $\mathbf g:=\mathbf g_{N_t}$. For $0\le u\le t$ we define
\begin{equation}\label{eq:H}
 \mathcal H(u):=\int_X\eta\,\ip{(D^{2m}\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol .
\end{equation}
The function $\mathcal H$ depends on $t$. The weight of $\mathbf g$ is $N_t$ for all values of $u$. By \eqref{eq:flow-depth} the first
factor is bounded on $X\cap\supp\eta$, and the second one belongs to $L^2(X\cap\supp\eta)$.

\subsection{The choice of the scales}\label{ssec:scales}

Let $0<\sigma<Q$. We call $t\in(0,s_V/8)$ a \emph{selected scale} for $\sigma$ if
\begin{equation}\label{eq:scales}
 M(t)\ge t^{-Q+\sigma}\qquad\text{and}\qquad M(u)\le\Big(\frac tu\Big)^{m+2}M(t)\quad\text{for }0<u\le t .
\end{equation}

\begin{lemma}\label{lem:scales}
For each $\sigma\in(0,Q)$ there are arbitrarily small selected scales for $\sigma$.
\end{lemma}

\begin{proof}
By \eqref{eq:M-upper}, by \eqref{eq:weight-g} with $N'=0$, and by \eqref{eq:layers}, we have
$M(r)\le\mathcal L_r\|\mathbf h\|_{m,X_{c_*r/2}}\le\mathcal L_r\,r^{-m+\alpha/2}$ for small $r$. So the continuous function $r^{m+2}M(r)$
tends to $0$ as $r\downarrow0$. By Proposition \ref{prop:transverse} there are arbitrarily small $t_1\in(0,s_V/8)$ with
$M(t_1)\ge t_1^{-Q+\sigma}$. For such a $t_1$ let $t$ be a point at which $r^{m+2}M(r)$ attains its maximum over $0<r\le t_1$. We have
$Q\le\max q<m$ by Lemma \ref{lem:exponent}, and therefore
\[
 t^{m+2}M(t)\ge t_1^{m+2}M(t_1)\ge t_1^{m+2-Q+\sigma}\ge t^{m+2-Q+\sigma},
\]
which is the first inequality in \eqref{eq:scales}. The second one holds because $t$ is a maximizer.
\end{proof}

In particular, $M(t/2)\le2^{m+2}M(t)$ for each selected scale $t$. From now on, $o(1)$ denotes a quantity that tends to $0$ as $t$
tends to $0$ through the selected scales for a given $\sigma$, uniformly in $u\in(0,t]$. It may depend on $\sigma$ and on all the
objects fixed in Subsection \ref{ssec:setting}, including $V$.

\subsection{Bounds for the shifted derivatives}\label{ssec:shifted}

The next lemma contains the bounds on the neighborhood $\mathcal N_3$ of $K$. The choice of $\epsilon$ in Proposition
\ref{prop:lower-bound} is possible because the constants in this lemma are admissible.

\begin{lemma}\label{lem:shifted}
For each integer $j\ge0$ there is an admissible constant $C_j$ such that, for each $\sigma\in(0,Q)$, for all sufficiently small selected
scales $t$ for $\sigma$ and for $0<u\le t$,
\begin{equation}\label{eq:shifted}
 \|(D^{m+j}\mathbf g)_{2t-u}\|_{L^2(X\cap\mathcal N_3)}\le C_j\,t^{-j}M(t),\qquad
 \|\sqrt\eta\,(D^m\mathbf g)_u\|_{L^2(X)}\le C_0\Big(\frac tu\Big)^{m+3}M(t).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The first bound.} Let $x\in X\cap\mathcal N_3$. By \eqref{eq:shift} the function $z\mapsto(D^m\mathbf g)_z(x)$ is holomorphic near the
disc $|z-(2t-u)|\le c_0t$, and its derivative of order $j$ is $(D^{m+j}\mathbf g)_z(x)$. By Cauchy's estimate on this disc and
Minkowski's inequality,
\begin{equation}\label{eq:cauchy-time}
 \|(D^{m+j}\mathbf g)_{2t-u}\|_{L^2(X\cap\mathcal N_3)}
 \le j!\,(c_0t)^{-j}\sup_{|z-(2t-u)|=c_0t}\|(D^m\mathbf g)_z\|_{L^2(X\cap\mathcal N_3)} .
\end{equation}
For these $z$ we write $\Phi_z=\Phi_{t/2}\circ\Phi_{z-t/2}$, where $z-\frac t2=\tau+\zeta$ with $\tau=\frac{3t}2-u\ge\frac t2$ and
$|\zeta|=c_0t$. By \eqref{eq:flow-depth} and the choice of $c_0$,
\[
 \delta_X(\Phi_{z-t/2}(x))\ge\delta_X(x)+\frac{c_*}4t-2C_*c_0t\ge\delta_X(x)>0 .
\]
Since the displacement is at most $4C_*t$, it follows that $\Phi_{z-t/2}$ maps $X\cap\mathcal N_3$ into $X\cap\{\eta=1\}$ if $t$ is small.
By \eqref{eq:change},
\[
 \|(D^m\mathbf g)_z\|_{L^2(X\cap\mathcal N_3)}\le\sqrt2\,\big\|\sqrt\eta\,(D^m\mathbf g_{N_t})_{t/2}\big\|_{L^2(X)} .
\]
We change the weight from $N_t$ to $N_{t/2}=N_t+\log2$. By \eqref{eq:weight-g} with the functional $D^m$, applied at the point
$\Phi_{t/2}(x')$ for $x'\in X\cap\supp\eta$, and by $\ell>-a$, the right side is at most
$C(1+\log2)^m2^aM(t/2)\le C'2^{m+2}M(t)$ with admissible constants. This proves the first bound.

\emph{The second bound.} Now we change the weight from $N_t$ to $N_u=N_t+\log(t/u)$. By \eqref{eq:weight-g} and $\ell>-a$,
\begin{equation}\label{eq:weight-u}
 |(D^l\mathbf g_{N_t})_u|\le C\Big(1+\log\frac tu\Big)^m\Big(\frac tu\Big)^a|(D^l\mathbf g_{N_u})_u|
 \le C'\,\frac tu\,|(D^l\mathbf g_{N_u})_u|,\qquad0\le l\le m,
\end{equation}
on $X\cap\supp\eta$. The constants $C$ and $C'$ are admissible, because $a<\frac18$ and because the constant in \eqref{eq:weight-g}
does not depend on the functional. For $l=m$ it follows that the left side of the second inequality in \eqref{eq:shifted} is at most
$C'\frac tuM(u)$, and the claim follows from \eqref{eq:scales}.
\end{proof}

On the remaining part of $\supp\eta$, and for derivatives of lower order in the second factor, there are better bounds.

\begin{lemma}\label{lem:gaps}
There is a number $\gamma_0\in(0,Q)$ that depends on the objects fixed in Subsection \ref{ssec:setting} such that, for each
$\sigma\in(0,\gamma_0)$, for each integer $j\ge0$, for the selected scales $t$ for $\sigma$ and for $0<u\le t$, the following holds.
\begin{enumerate}[(1)]
\item $\|(D^{m+j}\mathbf g)_{2t-u}\|_{L^2(X\cap\supp\eta\setminus\mathcal N_3)}=o(1)\,t^{-j}M(t)$.
\item $\|(D^m\mathbf g)_u\|_{L^2(X\cap\supp\eta\setminus\mathcal N_3)}=o(1)\,(t/u)^{m+3}M(t)$.
\item $\|(D^l\mathbf g)_u\|_{L^2(X\cap\supp\eta)}=o(1)\,(t/u)^{m+3}M(t)$ for $0\le l<m$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set $\supp\eta\setminus\mathcal N_3$ is compact and disjoint from $K$. For small $t_0>0$ there is a compact set
$\mathcal E\subset\mathcal N_0$ with $\mathcal E\cap K=\emptyset$ that contains all points $\Phi_z(x)$ with $x\in\supp\eta\setminus\mathcal N_3$ and
$|z|\le3t_0$. We apply Lemma \ref{lem:cluster}(2) to $O=\ol X\setminus\mathcal E$. It gives a neighborhood $U$ of $y_*$ with
$F^{-1}(U)\cap\mathcal E=\emptyset$. Hence $X\cap\mathcal E\subset F^{-1}(\ol Y\setminus U)$. By Lemma \ref{lem:Q}(3) there is a number
$\gamma_1\in(0,Q)$ such that, for small $r$,
\begin{equation}\label{eq:gap-1}
 \|\mathbf g_{N_r}\|_{m,X_{c_*r/4}\cap\mathcal E}\le C\,r^{-Q+\gamma_1} .
\end{equation}
Put $\gamma_2:=Q/(2m)$. By Lemma \ref{lem:tangential}(1) we have, for small $r$,
\begin{equation}\label{eq:gap-2}
 \|\mathbf g_{N_r}\|_{m-1,X_{c_*r/2}}\le C\,r^{-Q+\gamma_2} .
\end{equation}
We show that $\gamma_0:=\min\{\gamma_1,\gamma_2\}$ has the required properties. Let $0<\sigma<\gamma_0$. By \eqref{eq:scales} we have
$t^{-Q}\le t^{-\sigma}M(t)$.

(1) We use \eqref{eq:cauchy-time} with $\supp\eta\setminus\mathcal N_3$ in place of $\mathcal N_3$. For $|z-(2t-u)|=c_0t$ and
$x\in X\cap\supp\eta\setminus\mathcal N_3$, \eqref{eq:flow-depth} with $\tau=2t-u\ge t$ shows that $\Phi_z(x)\in X_{c_*t/4}\cap\mathcal E$. By
\eqref{eq:change} and \eqref{eq:gap-1} the left side of (1) is at most
\[
 Ct^{-j}\|\mathbf g_{N_t}\|_{m,X_{c_*t/4}\cap\mathcal E}\le Ct^{-j}t^{-Q+\gamma_1}\le Ct^{\gamma_1-\sigma}\,t^{-j}M(t).
\]

(2) By \eqref{eq:weight-u}, \eqref{eq:change} and \eqref{eq:gap-1} the left side of (2) is at most $C\frac tuu^{-Q+\gamma_1}$. We divide
this by $(t/u)^{m+3}M(t)$ and use $M(t)\ge t^{-Q+\sigma}$. The quotient is at most
\begin{equation}\label{eq:quotient}
 C\Big(\frac ut\Big)^{m+2}u^{-Q+\gamma_1}\,t^{Q-\sigma}
 =C\,t^{\gamma_1-\sigma}\Big(\frac ut\Big)^{m+2-Q+\gamma_1}\le C\,t^{\gamma_1-\sigma},
\end{equation}
because $Q<m$.

(3) We first estimate the vector with the weight $N_u$ at depths of order $u$, and we change the weight afterwards. In this way
the bound is uniform for $u$ much smaller than $t$. By \eqref{eq:change} and \eqref{eq:gap-2} we have
$\|(D^l\mathbf g_{N_u})_u\|_{L^2(X\cap\supp\eta)}\le C\|\mathbf g_{N_u}\|_{m-1,X_{c_*u/2}}\le Cu^{-Q+\gamma_2}$. By \eqref{eq:weight-u} the left side
of (3) is at most $C\frac tuu^{-Q+\gamma_2}$, and we conclude as in \eqref{eq:quotient} with $\gamma_2$ in place of $\gamma_1$.
\end{proof}

We combine the two lemmas. Since $\eta=1$ on $\mathcal N_3$, we get, for $\sigma\in(0,\gamma_0)$, for all sufficiently small selected scales $t$
for $\sigma$ and for $0<u\le t$,
\begin{equation}\label{eq:combined}
 \|(D^{m+j}\mathbf g)_{2t-u}\|_{L^2(X\cap\supp\eta)}\le2C_jt^{-j}M(t),\qquad
 \|(D^m\mathbf g)_u\|_{L^2(X\cap\supp\eta)}\le2C_0\Big(\frac tu\Big)^{m+3}M(t).
\end{equation}

\subsection{The derivatives of the pairing}\label{ssec:derivatives}

We now differentiate $\mathcal H$ and transfer derivatives between the two factors. Let $\varkappa$, $T$ and $A$ be the functions and the
vector field in \eqref{eq:TA} for $\Omega=X$ and $\mathcal N=\mathcal N_0$, and let $B=-1-\ol A/A$ as in \eqref{eq:multipliers}. The
following observation explains the next lemma. If $\varkappa=0$, then $-A/\ol A=1$ and $B=0$. In this case an integration by parts moves $D$ from one
factor to the other without a change of sign, so that, up to terms of lower order, $\mathcal H(t)=M(t)^2$ and $\mathcal H$ is constant. For
small $\varkappa$ this remains true approximately.

\begin{lemma}\label{lem:structure}
For each integer $j\ge0$ there are functions $a_{i,l}\in\smooth_c^\infty(\mathcal N_2)$, $0\le i\le j$, $0\le l\le m$, $(i,l)\ne(j,m)$, that
are supported in $\supp\eta$ and do not depend on $t$ and $u$, such that for $0<u\le t$
\begin{multline}\label{eq:structure}
 \mathcal H^{(j)}(u)=\int_X\eta\,B^j\Big(-\frac A{\ol A}\Big)^m\ip{(D^{m+j}\mathbf g)_{2t-u}}{(D^m\mathbf g)_u}\dvol\\
 +\sum_{(i,l)\ne(j,m)}\int_Xa_{i,l}\,\ip{(D^{m+i}\mathbf g)_{2t-u}}{(D^l\mathbf g)_u}\dvol .
\end{multline}
\end{lemma}

\begin{proof}
For $0<u\le t$ the shifts $u$ and $2t-u$ are positive. By \eqref{eq:flow-depth} the functions $(D^k\mathbf g)_{2t-u}$ and
$(D^k\mathbf g)_u$ are holomorphic in a neighborhood of $\ol X\cap\supp\eta$. So we may differentiate under the integral sign and apply Lemma
\ref{lem:parts}(2) to each component. Below, $f$ is a function in $\smooth_c^\infty(\mathcal N_2)$ that is supported in $\supp\eta$ and does
not depend on $t$ and $u$.

\emph{Step 1.} We claim that
\begin{equation}\label{eq:step-1}
 \mathcal H^{(j)}(u)=\int_X\eta\,B^j\ip{(D^{2m+j}\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol
 +\sum_{i=0}^{j-1}\int_Xf_i\,\ip{(D^{2m+i}\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol
\end{equation}
with functions $f_i$ of the same kind as $f$. For $j=0$ this is the definition of $\mathcal H$. By \eqref{eq:shift}, a derivative
$\partial_u$ acts on the first factor as $-D$ and on the second factor as $D$. We transfer the second derivative to the first factor by
\eqref{eq:parts-2}. For $k\ge0$ this gives
\begin{multline*}
 \partial_u\int_Xf\,\ip{(D^k\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol
 =\int_Xf\Big(-1-\frac{\ol A}A\Big)\ip{(D^{k+1}\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol\\
 -\int_X\big[T(f\ol A)+f\ol A\operatorname{div}T\big]\ip{(D^k\mathbf g)_{2t-u}}{(\mathbf g)_u}\dvol .
\end{multline*}
The claim follows by induction on $j$.

\emph{Step 2.} By \eqref{eq:parts-1} we have, for $k,l\ge0$,
\begin{multline*}
 \int_Xf\,\ip{(D^{k+1}\mathbf g)_{2t-u}}{(D^l\mathbf g)_u}\dvol
 =\int_Xf\Big(-\frac A{\ol A}\Big)\ip{(D^k\mathbf g)_{2t-u}}{(D^{l+1}\mathbf g)_u}\dvol\\
 -\int_X\big[T(fA)+fA\operatorname{div}T\big]\ip{(D^k\mathbf g)_{2t-u}}{(D^l\mathbf g)_u}\dvol .
\end{multline*}
We apply this $m$ times to an integral in \eqref{eq:step-1} whose first factor has order $2m+i$. Each application lowers the order of the
first factor by one, so that this order becomes $m+i$. The order of the second factor either increases by one, with the additional
multiplier $-A/\ol A$, or stays the same. Hence the result is
\[
 \int_Xf\Big(-\frac A{\ol A}\Big)^m\ip{(D^{m+i}\mathbf g)_{2t-u}}{(D^m\mathbf g)_u}\dvol
 +\sum_{l=0}^{m-1}\int_X\widetilde f_l\,\ip{(D^{m+i}\mathbf g)_{2t-u}}{(D^l\mathbf g)_u}\dvol
\]
with functions $\widetilde f_l$ of the same kind as $f$. For $i=j$ and $f=\eta B^j$ the first integral is the first term in
\eqref{eq:structure}. All other integrals have $i<j$ or $l<m$. This proves the lemma.
\end{proof}

We write $\|B\|_\infty$ for the supremum of $|B|$ over $\supp\eta$ and put $k:=m+5$.

\begin{lemma}\label{lem:pairing-derivatives}
Let $\gamma_0$ be as in Lemma \ref{lem:gaps} and let $\sigma\in(0,\gamma_0)$. Then:
\begin{enumerate}[(1)]
\item For the selected scales $t$ for $\sigma$,
\begin{equation}\label{eq:H-at-t}
 \mathcal H(t)=\int_X\eta\Big(-\frac A{\ol A}\Big)^m|(D^m\mathbf g)_t|^2\dvol+o(1)\,M(t)^2 .
\end{equation}
\item There are admissible constants $C_1',\dots,C_k'$ such that, for $1\le j\le k$, for all sufficiently small selected scales $t$ for
$\sigma$ and for $0<u\le t$,
\begin{equation}\label{eq:H-derivatives}
 |\mathcal H^{(j)}(u)|\le\big(C_j'\|B\|_\infty^j+o(1)\big)\,t^{-j}\Big(\frac tu\Big)^{m+3}M(t)^2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We estimate the integrals in \eqref{eq:structure}. If $i<j$, then the first bound in \eqref{eq:combined} with $i$ in place of $j$ contains
the factor $t^{-i}=t^{j-i}t^{-j}$. Together with the second bound in \eqref{eq:combined} for $l=m$, or with Lemma \ref{lem:gaps}(3) for
$l<m$, this shows that the integral is $o(1)t^{-j}(t/u)^{m+3}M(t)^2$. If $i=j$, then $l<m$, and the same bound follows from
\eqref{eq:combined} and Lemma \ref{lem:gaps}(3).

For $j=0$ and $u=t$ this proves (1). Let $1\le j\le k$. We split the first integral in \eqref{eq:structure} into the parts over
$X\cap\mathcal N_3$ and $X\cap\supp\eta\setminus\mathcal N_3$. By \eqref{eq:multiplier-size} and Lemma \ref{lem:shifted}, the first part is at
most $\|B\|_\infty^jC_jC_0\,t^{-j}(t/u)^{m+3}M(t)^2$. By Lemma \ref{lem:gaps} the second part is $o(1)t^{-j}(t/u)^{m+3}M(t)^2$. This proves
(2) with $C_j':=C_jC_0$.
\end{proof}

\subsection{The lower bound}\label{ssec:lower-bound}

\begin{proposition}\label{prop:lower-bound}
There is an admissible constant $\epsilon_1\in(0,1]$ with the following property. Suppose that, in the setting of Subsection
\ref{ssec:setting}, $\epsilon\le\epsilon_1$ in \eqref{eq:V-on-K}. Let $\gamma_0$ be as in Lemma \ref{lem:gaps} and let
$\sigma\in(0,\gamma_0)$. Then, for all sufficiently small selected scales $t$ for $\sigma$,
\begin{equation}\label{eq:lower-bound}
 \tfrac12t^{-2Q+2\sigma}\le\tfrac12M(t)^2\le\Re\mathcal H(0).
\end{equation}
\end{proposition}

\begin{proof}
Let $\sigma\in(0,\gamma_0)$ and let $t$ be a small selected scale for $\sigma$. The function $\mathcal H$ is smooth on $(0,t]$. It is also
continuous at $0$: as $u\downarrow0$, $(\mathbf g)_u$ converges to $\mathbf g$ in $L^2(X\cap\supp\eta)$ by Lemma \ref{lem:flow}(4), and
$(D^{2m}\mathbf g)_{2t-u}$ converges to $(D^{2m}\mathbf g)_{2t}$ uniformly on $X\cap\supp\eta$. We apply Taylor's formula at the point $t$ on
the interval $[u_0,t]$ and let $u_0\downarrow0$. This gives
\begin{equation}\label{eq:taylor-H}
 |\mathcal H(0)-\mathcal H(t)|\le\sum_{j=1}^{k-1}\frac{t^j}{j!}|\mathcal H^{(j)}(t)|
 +\frac1{(k-1)!}\int_0^tu^{k-1}|\mathcal H^{(k)}(u)|\,du .
\end{equation}
Since $k=m+5$, we have $\int_0^tu^{k-1}t^{-k}(t/u)^{m+3}\,du=\frac12$. By \eqref{eq:H-derivatives} the right side of \eqref{eq:taylor-H}
is at most
\[
 \Big(\sum_{j=1}^{k-1}\frac{C_j'\|B\|_\infty^j}{j!}+\frac{C_k'\|B\|_\infty^k}{2(k-1)!}+o(1)\Big)M(t)^2 .
\]
Together with \eqref{eq:H-at-t} we obtain
\begin{equation}\label{eq:lower-bound-sum}
 \Re\mathcal H(0)\ge\Big(\inf_{\supp\eta}\Re\Big[\Big(-\frac A{\ol A}\Big)^m\Big]-\sum_{j=1}^{k-1}\frac{C_j'\|B\|_\infty^j}{j!}
 -\frac{C_k'\|B\|_\infty^k}{2(k-1)!}-o(1)\Big)M(t)^2 .
\end{equation}

We choose $\kappa_0\in(0,1]$ such that
\[
 \cos(2m\arctan\kappa_0)\ge\frac78,\qquad 2m\arctan\kappa_0\le\frac\pi2,\qquad
 \sum_{j=1}^{k-1}\frac{C_j'(2\kappa_0)^j}{j!}+\frac{C_k'(2\kappa_0)^k}{2(k-1)!}\le\frac14 ,
\]
and put $\epsilon_1:=\min\{1,c_*\kappa_0/4\}$. Since the constants $C_j'$ are admissible, so are $\kappa_0$ and $\epsilon_1$. If
$\epsilon\le\epsilon_1$, then $|\varkappa|\le4\epsilon/c_*\le\kappa_0$ on $\mathcal N_0$ by \eqref{eq:V-near-K}. By \eqref{eq:multiplier-size} the
infimum in \eqref{eq:lower-bound-sum} is at least $\frac78$, and $\|B\|_\infty\le2\kappa_0$. Hence
$\Re\mathcal H(0)\ge(\frac78-\frac14-o(1))M(t)^2\ge\frac12M(t)^2$ for all sufficiently small selected scales $t$. The first inequality in
\eqref{eq:lower-bound} is the first inequality in \eqref{eq:scales}.
\end{proof}

\section{The cutoff estimate}\label{sec:cutoff}

In this section we estimate integrals of the form $\int_X\chi\,\mathfrak a_t\,\ol b\,\psi(F)\dvol$, where $\mathfrak a_t$ and $b$ are
holomorphic in the part of $X$ near a compact subset of $\bdy X$ and $\psi$ is a smooth function on the target. If $F$ were smooth up to the boundary, one could
integrate by parts and let the derivatives of the second and the third factor compensate the growth of $\mathfrak a_t$. We do not know
that $F$ is continuous up to the boundary. The idea is to replace $\psi(F)$ by Taylor polynomials of $\psi$ whose centers move with
the flow.

\subsection{The statement}\label{ssec:cutoff-statement}

Throughout this section, let $\Phi_z$, $c_*$, $s_V$ and $\mathcal N_2\Subset\mathcal N_1\Subset\mathcal N_0$ be as in Lemma \ref{lem:flow} for
$\Omega=X$, for some nonempty compact set $K\subset\bdy X$ and some holomorphic map $V$ as in that lemma. Let $\mathbb B$ be a ball that
contains $\ol Y$. For $\chi\in\smooth_c^\infty(\mathcal N_2)$ we denote by $\|\cdot\|$ the norm of $L^2(X\cap\supp\chi)$. The support of
$\chi$ may meet $\bdy X$.

\begin{proposition}\label{prop:cutoff}
Let $m\ge1$ be an integer, and let $q_0,q_1>0$ and $\omega\ge0$ be such that $q_1+\omega<m$. Let $\chi\in\smooth_c^\infty(\mathcal N_2)$
and $0<R<s_V$. For each small $t>0$ let $\mathfrak a_t$ be a bounded holomorphic function on $X\cap\mathcal N_1$, let $b$ be a
holomorphic function in $L^2(X\cap\mathcal N_1)$, and let $\psi$ be a $\smooth^\infty$ function on $\mathbb B$ whose derivatives of order at
most $5m+1$ are bounded by $\poly$. The functions $b$ and $\psi$ may depend on $t$. Put $w(s):=s^{-q_1}\max\{1,t/s\}^\omega$, and suppose
that
\begin{align}
 \|(\mathfrak a_t)_s\|&\le\poly\,(t+s)^{-m-q_0},&&0\le s\le R,\label{eq:hyp-a}\\
 \|(D^j[b\,P(F)])_s\|&\le\poly\,w(s),&&0<s\le R,\ 0\le j\le m,\label{eq:hyp-b}
\end{align}
for all monomials $P$ of degree at most $4m$. Then
\begin{equation}\label{eq:cutoff}
 \Big|\int_X\chi\,\mathfrak a_t\,\ol b\,\psi(F)\dvol\Big|\le\poly\,t^{-q_0-q_1}.
\end{equation}
The factor $\poly$ in \eqref{eq:cutoff} depends on the factors in the hypotheses, on $m$, $q_0$, $q_1$, $\omega$, $\chi$, $R$, $V$, $X$, $Y$
and $F$, but not on $t$, $\mathfrak a_t$, $b$ and $\psi$.
\end{proposition}

If the norms of $b$ in $L^2(X\cap\supp\chi)$ are bounded independently of $t$, then \eqref{eq:hyp-a} with $s=0$ and the Cauchy--Schwarz
inequality give the bound $\poly t^{-m-q_0}$ for the integral in \eqref{eq:cutoff}. The proposition replaces $m$ by the smaller number
$q_1$. Note that $\psi$ may depend on $y$ and on $\ol y$.

The proof of Proposition \ref{prop:cutoff} is contained in the remaining subsections. The hypotheses of the proposition are in force in
all lemmas of this section, and the factors $\poly$ in the lemmas depend on the same data as in \eqref{eq:cutoff}. We assume that
$t\le R$. We put $F_s:=F\circ\Phi_s$. By \eqref{eq:flow-depth},
\begin{equation}\label{eq:depth-7}
 \delta_X(\Phi_s(x))\ge\delta_X(x)+\frac{c_*}2s\qquad\text{for }x\in\ol X\cap\supp\chi,\ 0\le s\le R .
\end{equation}

\subsection{Powers with a moving center}\label{ssec:centered}

For $x\in X\cap\supp\chi$ and $0<r\le R$ we put
\[
 c_x:=F_r(x)\qquad\text{and}\qquad\Delta_s=\Delta_s(x):=F_s(x)-c_x,\quad 0\le s\le r .
\]
Thus $\Delta_r=0$. The dependence of $c_x$ and $\Delta_s$ on $r$ is not shown in the notation. When we differentiate with respect to $s$,
the point $c_x$ is kept fixed.

\begin{lemma}\label{lem:centered}
Let $t\le r\le R$, $0<s\le r$ and $0\le j<m$, and let $\mu$ and $\beta$ be multi-indices with $|\mu|+|\beta|\le4m$. Suppose that
$|\beta|\ge m$ or $|\mu|\ge m+j$. Then
\begin{equation}\label{eq:centered}
 \big\|\Delta_s^\mu\,\partial_s^j[b_s\Delta_s^\beta]\big\|\le\poly\,r^{m-j}w(s).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Case 1.} $|\beta|\ge m$. We fix $x\in X\cap\supp\chi$ and put $\phi(u):=b_u(x)\Delta_u(x)^\beta$ for $0<u\le r$. This function
vanishes to order at least $m$ at $u=r$. By Taylor's formula at $r$,
\[
 \phi^{(j)}(s)=(-1)^{m-j}\int_s^r\frac{(u-s)^{m-j-1}}{(m-j-1)!}\,\phi^{(m)}(u)\,du .
\]
We expand $\Delta_u^\beta$ into powers of $F_u$. By \eqref{eq:shift},
\[
 \phi^{(m)}(u)=\sum_{\beta'\le\beta}\binom\beta{\beta'}(-c_x)^{\beta-\beta'}\big(D^m[b\,F^{\beta'}]\big)_u(x).
\]
The coefficients depend on $x$ and $r$ but not on $u$, and they are bounded because $c_x\in Y$. Thus, as a function of $x$,
$\phi^{(m)}(u)$ has norm at most $\poly w(u)$ by \eqref{eq:hyp-b}. By Minkowski's inequality, and since $w$ is decreasing,
\[
 \big\|\partial_s^j[b_s\Delta_s^\beta]\big\|\le\poly\int_s^r(u-s)^{m-j-1}w(u)\,du\le\poly\,r^{m-j}w(s).
\]
Since $\Delta_s^\mu$ is bounded, this proves \eqref{eq:centered} in the first case.

\emph{Case 2.} $|\mu|\ge m+j$. We fix $x\in X\cap\supp\chi$ and $s$. If $\Delta_s(x)=0$, then the function in \eqref{eq:centered}
vanishes at $x$. Suppose that $\Delta_s(x)\ne0$. We choose a coordinate $z(u)$ of $\Delta_u(x)$ for which $|z(s)|$ is maximal, and
we put $f(u):=b_u(x)\Delta_u(x)^\beta$. By the product rule and the chain rule,
\[
 k\longmapsto z(s)^{-k}\,(fz^k)^{(j)}(s)
\]
agrees on the integers $k\ge0$ with a polynomial in $k$ of degree at most $j$, where $(fz^k)^{(j)}$ is the derivative of order $j$ of
$u\mapsto f(u)z(u)^k$. Indeed, a derivative of order $i\le j$ of $z^k$ is a
sum of terms $k(k-1)\cdots(k-l+1)z^{k-l}E_l$, $l\le i$, where $E_l$ does not depend on $k$. The value of the polynomial at $k=0$ is
$f^{(j)}(s)$. By Lagrange interpolation at the $j+1$ points $m,\dots,m+j$ there are numbers $\varpi_k$ that depend only on $m$, $j$ and
$k$ such that
\[
 f^{(j)}(s)=\sum_{k=m}^{m+j}\varpi_k\,z(s)^{-k}\,(fz^k)^{(j)}(s).
\]
Since $|\Delta_s^\mu|\le C|z(s)|^{m+j}$, it follows that
\[
 |\Delta_s^\mu f^{(j)}(s)|\le C\sum_{k=m}^{m+j}|z(s)|^{m+j-k}\,\big|(fz^k)^{(j)}(s)\big| .
\]
The factors $|z(s)|^{m+j-k}$ are bounded. We estimate the right side by the sum over all $n$ coordinates $z$ of $\Delta$, so that the
choice of the coordinate no longer depends on $x$. Each function $f(u)z(u)^k$ has the form $b_u\Delta_u^{\beta'}$ with
$m\le k\le|\beta'|=|\beta|+k\le|\beta|+m+j\le|\beta|+|\mu|\le4m$. Hence \eqref{eq:centered} follows from the first case.
\end{proof}

The interpolation is needed for the following reason. In the integrals below, most of the powers of $\Delta_s$ may occur outside the
derivative $\partial_s^j$. Then the differentiated factor alone need not vanish at $s=r$, and the first case does not apply.

\begin{lemma}\label{lem:remainder}
We have
\begin{equation}\label{eq:remainder}
 \big\|\,|b|\,|F-F_t|^m\,\big\|\le\poly\,t^{m-q_1}.
\end{equation}
\end{lemma}

\begin{proof}
We use the first case of the previous proof with $r=t$, $j=0$ and $\beta=me_i$, where $e_i$ is the $i$-th unit multi-index in
$\mathbb N^n$. For
$0<s\le t$ it gives
\[
 \big\|b_s\Delta_s^{me_i}\big\|\le\poly\int_0^tu^{m-1}w(u)\,du=\poly\,t^\omega\int_0^tu^{m-1-q_1-\omega}\,du
 =\frac{\poly\,t^{m-q_1}}{m-q_1-\omega}.
\]
The integral converges because $q_1+\omega<m$. At each point of $X\cap\supp\chi$ we have $b_s\to b$ and $F_s\to F$ as $s\downarrow0$. By
Fatou's lemma the same bound holds for $b\,(F-F_t)^{me_i}$. We sum over $i=1,\dots,n$.
\end{proof}

\subsection{The moving Taylor polynomial}\label{ssec:moving}

For $x\in X\cap\supp\chi$ and $0<r\le R$ let $P_r(x,\cdot)$ be the Taylor polynomial of $\psi$ of total degree $4m$ at the point $F_r(x)$
with respect to the real coordinates of $\C^n=\R^{2n}$, and put $W_r:=r\partial_rP_r$. We regard polynomials in the real coordinates as
polynomials in $y$ and $\ol y$. A linear combination of the monomials $(y-c)^\mu\ol{(y-c)}^\beta$ with $|\mu|+|\beta|=d$ is said to be
\emph{centered at $c$ of degree $d$}. For a multi-index $\lambda\in\mathbb N^{2n}$ we write $\psi^{(\lambda)}$ for the corresponding
real partial derivative of $\psi$, and $e_1,\dots,e_{2n}$ are the unit multi-indices.

\begin{lemma}\label{lem:moving-taylor}
The polynomials $P_r$ and $W_r$ have the following properties.
\begin{enumerate}[(1)]
\item For $x\in X\cap\supp\chi$,
\[
 \psi(F(x))=P_R(x,F(x))-\int_t^RW_r(x,F(x))\,\frac{dr}r+\mathcal R_t(x),\qquad|\mathcal R_t(x)|\le\poly\,|F(x)-F_t(x)|^m .
\]
\item In real coordinates,
\begin{equation}\label{eq:W}
 W_r(x,y)=\sum_{i=1}^{2n}\big(r\partial_rF_r(x)\big)_i\sum_{|\lambda|=4m}\frac{\psi^{(\lambda+e_i)}(F_r(x))}{\lambda!}\,(y-F_r(x))^\lambda .
\end{equation}
\item Let $0\le l\le m$ and $t\le r\le R$. Apply the operator $T^l$ to $\chi(x)W_r(x,y)$ with respect to $x$ for fixed $y$, where $T$ is
the field in \eqref{eq:TA} for $\Omega=X$. The result is a sum of polynomials in $(y,\ol y)$ that are centered at $F_r(x)$, that have
degrees between $4m-l$ and $4m$, and whose coefficients are bounded by $\poly\,r^{-l}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\mathbb B$ is convex, Taylor's formula gives $|\psi(F(x))-P_t(x,F(x))|\le\poly|F(x)-F_t(x)|^{4m+1}$, and $F$ is bounded. It
remains to note that $P_t=P_R-\int_t^R\partial_rP_r\,dr$ and $\partial_rP_r=r^{-1}W_r$.

(2) We have $P_r(x,y)=\sum_{|\lambda|\le4m}\frac1{\lambda!}\psi^{(\lambda)}(c)(y-c)^\lambda$ with $c=F_r(x)$. The derivative of this
polynomial with respect to the $i$-th real coordinate of $c$ is
\[
 \sum_{|\lambda|\le4m}\frac{\psi^{(\lambda+e_i)}(c)}{\lambda!}(y-c)^\lambda
 -\sum_{|\lambda|\le4m,\ \lambda_i\ge1}\frac{\psi^{(\lambda)}(c)}{(\lambda-e_i)!}(y-c)^{\lambda-e_i}.
\]
We replace $\lambda$ by $\lambda+e_i$ in the second sum. Then all terms with $|\lambda|<4m$ cancel, and the terms with $|\lambda|=4m$ of the
first sum remain. The chain rule gives \eqref{eq:W}.

(3) The maps $\Phi_r$, $0\le r\le R$, are uniformly Lipschitz on $\mathcal N_2$. By \eqref{eq:depth-7} there is a constant $c'>0$ such
that $\Phi_r$ maps $B(x,c'r)$ into $X_{c_*r/4}$ for all $x\in\ol X\cap\supp\chi$ and $0<r\le R$. Since $F$ is bounded, Cauchy's
estimates show that the derivatives of order $i$ of $F_r$ at $x$ are bounded by $C_ir^{-i}$. Moreover, $r\partial_rF_r=r(DF)_r$ is
bounded on $B(x,c'r)$, because $|DF|\le C/\delta_X$ on $X\cap\mathcal N_0$. So its derivatives of order $i$ at $x$ are also bounded by
$C_ir^{-i}$. Now we apply $T$ repeatedly to the product of $\chi$ and \eqref{eq:W}. A derivative that falls on $\chi$, on $r\partial_rF_r$ or on $\psi^{(\lambda+e_i)}(F_r)$ does not change the degree in
$y-F_r(x)$. A derivative that falls on a power of $y-F_r(x)$ lowers the degree by one and produces a derivative of $F_r$. In each case the
coefficients are multiplied by a factor of size at most $\poly r^{-1}$. This proves (3). Here derivatives of $\psi$ of order at most
$4m+1+l\le5m+1$ occur.
\end{proof}

\subsection{Transfer of the derivatives}\label{ssec:transfer}

Let $\mathcal W(x,y)=\sum_{|\mu|+|\beta|\le4m}c_{\mu\beta}(x)\,y^\mu\ol y^\beta$ be a polynomial in $(y,\ol y)$ whose coefficients are
$\smooth^\infty$ functions in a neighborhood of $\ol X$ in $\C^n$ that are supported in $\supp\chi$. For $0\le s\le R$ we put
\begin{equation}\label{eq:I}
 I(s):=\int_X(\mathfrak a_t)_s\,\ol{b_s}\,\mathcal W(x,F_s(x))\dvol .
\end{equation}

\begin{lemma}\label{lem:transfer}
For $0<s\le R$ and $0\le k\le m$ the derivative $I^{(k)}(s)$ is a sum of integrals of the form
\begin{equation}\label{eq:transfer}
 \int_Xa_0(x)\,(\mathfrak a_t)_s\sum_{\mu,\beta}(T^lc_{\mu\beta})(x)\,F_s^\mu\,\ol{\partial_s^j[b_sF_s^\beta]}\dvol,\qquad j+l\le k .
\end{equation}
The number of the integrals and the functions $a_0\in\smooth^\infty(\ol{\mathcal N_0})$ depend only on $k$, $V$ and $X$. In particular, $a_0$
does not depend on $\mu$ and $\beta$.
\end{lemma}

\begin{proof}
By the definition of $\mathcal W$ we have
\[
 I(s)=\sum_{\mu,\beta}\int_Xc_{\mu\beta}(x)\,(\mathfrak a_tF^\mu)_s\,\ol{(b\,F^\beta)_s}\dvol .
\]
This is the assertion for $k=0$, with $a_0=1$. We consider one of the integrals in \eqref{eq:transfer} and fix $\mu$ and $\beta$. Put
$c^{(l)}:=T^lc_{\mu\beta}$, $\phi:=(\mathfrak a_tF^\mu)_s$ and $\phi_j:=(D^j[bF^\beta])_s=\partial_s^j[b_sF_s^\beta]$. These functions are
smooth in a neighborhood of $\ol X\cap\supp\chi$, since $s>0$, and $\phi$ and $\phi_j$ are holomorphic there. By \eqref{eq:shift} and
\eqref{eq:DAT},
\[
 \partial_s\phi=D\phi=A\,T\phi,\qquad\partial_s\ol{\phi_j}=\ol{\phi_{j+1}}=\ol A\,T\ol{\phi_j}.
\]
By \eqref{eq:parts} with $\psi=a_0c^{(l)}\ol{\phi_j}$ we get
\begin{multline*}
 \partial_s\int_Xa_0c^{(l)}\phi\,\ol{\phi_j}\dvol
 =\int_Xa_0\Big(1-\frac A{\ol A}\Big)c^{(l)}\,\phi\,\ol{\phi_{j+1}}\dvol\\
 -\int_Xa_0A\,c^{(l+1)}\,\phi\,\ol{\phi_j}\dvol
 -\int_X\big[T(a_0A)+a_0A\operatorname{div}T\big]c^{(l)}\,\phi\,\ol{\phi_j}\dvol .
\end{multline*}
The new functions in place of $a_0$ are independent of $\mu$ and $\beta$, and $j+l$ increases by at most one. We sum over $\mu$ and
$\beta$, and the lemma follows by induction on $k$.
\end{proof}

Note that $D$ is applied to the product $\mathfrak a_tF^\mu$, and that the derivative of its shift is a multiple of a tangential
derivative of this product. No derivative of $F_s^\mu$ alone occurs. This is the reason for the expansion into the powers of $y$ and
$\ol y$ in \eqref{eq:transfer}.

We now apply the lemma with $\mathcal W=\chi W_r$. For $t\le r\le R$ and $0\le s\le r$ let
\[
 I_r(s):=\int_X(\mathfrak a_t)_s\,\ol{b_s}\,\chi(x)W_r(x,F_s(x))\dvol .
\]

\begin{lemma}\label{lem:Ir}
Let $t\le r\le R$. For $0<s\le r$ we have
\begin{equation}\label{eq:Ir-bound}
 |I_r^{(k)}(s)|\le\poly\,(t+s)^{-m-q_0}\,r^{m-k}w(s),\qquad0\le k\le m .
\end{equation}
Moreover, $I_r^{(k)}(r)=0$ for $0\le k<m$.
\end{lemma}

\begin{proof}
We consider the integrals \eqref{eq:transfer} for $\mathcal W=\chi W_r$. We fix $x$ and $s$ and denote by $\Upsilon$ the linear map from the
polynomials in $(y,\ol y)$ to $\C$ that is given by
\[
 \Upsilon(y^\mu\ol y^\beta):=F_s(x)^\mu\,\ol{\partial_s^j[b_sF_s^\beta](x)} .
\]
If $c\in\C^n$ does not depend on $s$, then the binomial formula gives
\begin{equation}\label{eq:recombine}
 \Upsilon\big((y-c)^{\mu'}\ol{(y-c)}^{\beta'}\big)=(F_s(x)-c)^{\mu'}\,\ol{\partial_s^j[b_s(F_s-c)^{\beta'}](x)} .
\end{equation}
The inner sum in \eqref{eq:transfer} is the value of $\Upsilon$ at the polynomial $T^l(\chi W_r)(x,\cdot)$. We expand this polynomial in
centered monomials as in Lemma \ref{lem:moving-taylor}(3) and use \eqref{eq:recombine} with $c=c_x=F_r(x)$. Thus the inner sum is a linear
combination, with coefficients bounded by $\poly r^{-l}$, of the terms
\begin{equation}\label{eq:centered-terms}
 \Delta_s^{\mu'}\,\ol{\partial_s^j[b_s\Delta_s^{\beta'}]},\qquad4m-l\le|\mu'|+|\beta'|\le4m .
\end{equation}

Let $j<m$. If $|\beta'|\le m-1$, then $|\mu'|\ge4m-l-(m-1)=3m-l+1\ge m+j$, because $j+l\le k\le m$. So one of the two conditions in Lemma
\ref{lem:centered} is satisfied, and the norm of the inner sum is at most
\[
 \poly\,r^{-l}r^{m-j}w(s)\le\poly\,r^{m-k}w(s).
\]
Let $j=m$. Then $k=m$ and $l=0$. In this case the coefficients of $\chi W_r$ with respect to the monomials $y^\mu\ol y^\beta$ are bounded
by $\poly$, and by \eqref{eq:hyp-b} the norm of the inner sum is at most $\poly w(s)$. In both cases \eqref{eq:Ir-bound} follows from
\eqref{eq:hyp-a} and the Cauchy--Schwarz inequality.

At $s=r$ we have $\Delta_r=0$. A term in \eqref{eq:centered-terms} can be different from zero at $s=r$ only if $\mu'=0$ and
$|\beta'|\le j$. This is impossible, since $|\mu'|+|\beta'|\ge3m>j$. Hence $I_r^{(k)}(r)=0$ for $0\le k<m$.
\end{proof}

\subsection{Proof of Proposition \ref{prop:cutoff}}\label{ssec:proof-cutoff}

By Lemma \ref{lem:moving-taylor}(1) and Fubini's theorem, which applies because $\mathfrak a_t$ is bounded and $b\in L^2(X\cap\mathcal N_1)$,
\[
 \int_X\chi\,\mathfrak a_t\,\ol b\,\psi(F)\dvol
 =\widetilde I(0)-\int_t^RI_r(0)\,\frac{dr}r+\int_X\chi\,\mathfrak a_t\,\ol b\,\mathcal R_t\dvol ,
\]
where $\widetilde I(s)$ is the integral \eqref{eq:I} for $\mathcal W=\chi P_R$. We estimate the three terms.

\emph{The last term.} By \eqref{eq:hyp-a} with $s=0$ and by \eqref{eq:remainder} it is at most
$\poly\,t^{-m-q_0}\,t^{m-q_1}=\poly\,t^{-q_0-q_1}$.

\emph{The integral over $r$.} Let $t\le r\le R$. The function $I_r$ is continuous at $0$. Indeed, as $s\downarrow0$, $b_s\to b$ in
$L^2(X\cap\supp\chi)$ by Lemma \ref{lem:flow}(4), while $(\mathfrak a_t)_s\to\mathfrak a_t$ and $W_r(x,F_s(x))\to W_r(x,F(x))$ pointwise and
boundedly. By Lemma \ref{lem:Ir} and Taylor's formula at the point $r$,
\[
\begin{aligned}
 |I_r(0)|&\le\frac1{(m-1)!}\int_0^rs^{m-1}|I_r^{(m)}(s)|\,ds\\
 &\le\poly\int_0^rs^{m-1-q_1}(t+s)^{-m-q_0}\max\{1,t/s\}^\omega\,ds .
\end{aligned}
\]
We split the last integral at $s=t$. The two parts are at most
\begin{equation}\label{eq:two-integrals}
 \int_0^ts^{m-1-q_1}t^{-m-q_0}\Big(\frac ts\Big)^\omega ds=\frac{t^{-q_0-q_1}}{m-q_1-\omega},\qquad
 \int_t^\infty s^{m-1-q_1}s^{-m-q_0}\,ds=\frac{t^{-q_0-q_1}}{q_0+q_1}.
\end{equation}
Here we used $q_1+\omega<m$ in the first integral and $q_0+q_1>0$ in the second one. Hence $|I_r(0)|\le\poly t^{-q_0-q_1}$ uniformly in $r$,
and the integration with respect to $dr/r$ over $[t,R]$ gives an additional factor of at most $\log(1/t)$.

\emph{The term $\widetilde I(0)$.} Since $R$ is fixed, all derivatives up to order $m$ of the coefficients of $\chi P_R$ with respect to the
monomials $y^\mu\ol y^\beta$ are bounded by $\poly$. By Lemma \ref{lem:transfer}, \eqref{eq:hyp-b}, \eqref{eq:hyp-a} and the Cauchy--Schwarz
inequality,
\[
 |\widetilde I^{(k)}(s)|\le\poly\,(t+s)^{-m-q_0}w(s),\qquad0<s\le R,\ 0\le k\le m .
\]
In particular, $|\widetilde I^{(k)}(R)|\le\poly$ for $0\le k<m$. The function $\widetilde I$ is continuous at $0$ for the same reasons as $I_r$.
By Taylor's formula at the point $R$ and by \eqref{eq:two-integrals},
\[
 |\widetilde I(0)|\le\sum_{k=0}^{m-1}\frac{R^k}{k!}|\widetilde I^{(k)}(R)|
 +\frac1{(m-1)!}\int_0^Rs^{m-1}|\widetilde I^{(m)}(s)|\,ds\le\poly\,t^{-q_0-q_1}.
\]
This completes the proof of Proposition \ref{prop:cutoff}.\qed

\section{Proofs of Theorems \ref{thm:one-sided} and \ref{thm:fields}}\label{sec:proofs}

In this section we bound the pairing $\mathcal H(0)$ from above and compare the result with Proposition \ref{prop:lower-bound}. It
follows that the function $q$ in \eqref{eq:q} is zero for each $m$. From this we derive the smoothness of $F$ and $G$ up to the
boundary.

\subsection{A holomorphic pairing on the target}\label{ssec:target}

The first lemma concerns the integral of a holomorphic function on $Y$ against a smooth function that is supported near a boundary
point. The integral is bounded even if the holomorphic function grows like a power of $1/\delta_Y$. We write
$\|\psi\|_{\smooth^k(\ol Y)}$ for the maximum of the derivatives of $\psi$ of order at most $k$ on $\ol Y$.

\begin{lemma}\label{lem:target-pairing}
Let $y_*\in\bdy Y$ and let $\mathcal U$ be a neighborhood of $y_*$ in $\C^n$. Then there are neighborhoods
$\mathfrak B'\Subset\mathfrak B\subset\mathcal U$ of $y_*$ such that the following holds. For each $A_1>0$ there is a constant $C$ that
depends only on $Y$, $\mathfrak B$, $\mathfrak B'$ and $A_1$ such that, with $k:=\lfloor A_1\rfloor+1$,
\begin{equation}\label{eq:target-pairing}
 \Big|\int_Yf\,\psi\dvol\Big|\le C\,\|\psi\|_{\smooth^k(\ol Y)}
\end{equation}
for each holomorphic function $f\in L^1(Y\cap\mathfrak B)$ with $|f|\le\delta_Y^{-A_1}$ and each $\psi\in\smooth_c^k(\mathfrak B')$.
\end{lemma}

\begin{proof}
After a translation and a unitary change of the coordinates we may assume that $y_*=0$ and that the inward normal to $\bdy Y$ at $0$ is
the vector $V:=(0,\dots,0,1)$. We write $y=(y',y_n)\in\C^{n-1}\times\C$. For $r_2>0$ let $\mathfrak B$ be the set of all $y$ with
$|y'|<r_2$, $|\Re y_n|<r_2$ and $|\Im y_n|<r_2$, and let $\mathfrak B'$ be the corresponding set for $r_2/16$. If $r_2$ is small, then
$\mathfrak B\subset\mathcal U$, the function $\delta_Y$ is smooth on $\mathfrak B$ with $d\delta_Y(V)\ge\frac12$, and
\[
 Y\cap\mathfrak B=\{y\in\mathfrak B:\Re y_n>\varphi(y',\Im y_n)\},\qquad\varphi(0)=0,\quad|\nabla\varphi|\le\tfrac18 ,
\]
with a smooth function $\varphi$.

Put $w_0:=r_2/2$. Let $(y',y_n)\in Y\cap\mathfrak B'$ and let $\xi=y_n+\tau(w_0-y_n)$ with $0\le\tau\le1$ be a point of the segment
$[y_n,w_0]$. The height $\Re\xi-\varphi(y',\Im\xi)$ has the derivative at least
$\frac7{16}r_2-\frac18\cdot\frac1{16}r_2\ge\frac14r_2\ge\frac14|w_0-y_n|$ with respect to $\tau$, and it is at least $\delta_Y(y',y_n)$ for
$\tau=0$. Since $\varphi$ is $\frac18$-Lipschitz and $(y',\xi)$ has distance at least $r_2/2$ from the complement of $\mathfrak B$, the
number $\delta_Y(y',\xi)$ is at least half of the height. Consequently,
\begin{equation}\label{eq:cone}
 \delta_Y(y',\xi)\ge\tfrac18\big(\delta_Y(y',y_n)+|\xi-y_n|\big).
\end{equation}

Let $f$ be as in the lemma. For $(y',y_n)\in Y\cap\mathfrak B'$ we define
\[
 \widehat f(y',y_n):=\int_{w_0}^{y_n}\frac{(y_n-\xi)^{k-1}}{(k-1)!}\,f(y',\xi)\,d\xi ,
\]
where the integral is taken along the segment. By \eqref{eq:cone} we have $|f(y',\xi)|\le8^{A_1}|\xi-y_n|^{-A_1}$. Since $k>A_1$, it follows
that
\[
 |\widehat f|\le C\int_0^{r_2}\tau^{k-1-A_1}\,d\tau\le C'\qquad\text{on }Y\cap\mathfrak B' .
\]
If $(y',y_n)$ varies in a small neighborhood of a point of $Y\cap\mathfrak B'$, then the segments $\{y'\}\times[y_n,w_0]$ remain in a compact
subset of $Y$. So $\widehat f$ is holomorphic. By Cauchy's theorem in the variable $\xi$ we may differentiate with respect to the endpoint
$y_n$, and we get $\partial^k\widehat f/\partial y_n^k=f$.

Let $D$ be the derivative along the constant field $V$ and let $T$, $A$ and $\mathcal T$ be as in \eqref{eq:TA} and \eqref{eq:parts} for
$\Omega=Y$ and $\mathcal N=\mathfrak B'$. Since $T$ and $A$ are smooth on $\mathfrak B$ and $\mathfrak B'\Subset\mathfrak B$, all their
derivatives are bounded on $\mathfrak B'$. We have $D^k\widehat f=f$ on $Y\cap\mathfrak B'$. Let $\beta_1\in\smooth^\infty(\R)$ be equal to $0$ on $(-\infty,1]$ and equal
to $1$ on $[2,\infty)$, and put $\beta_{\varepsilon'}:=\beta_1(\delta_Y/\varepsilon')$ for $\varepsilon'>0$. We have $T\beta_{\varepsilon'}=0$,
because $T\delta_Y=0$. We apply Lemma \ref{lem:parts}(1) $k$ times. This is possible because $\beta_{\varepsilon'}\psi$ vanishes near
$\bdy Y$. We obtain
\[
 \int_Y\beta_{\varepsilon'}f\,\psi\dvol=\int_Y\beta_{\varepsilon'}(D^k\widehat f)\,\psi\dvol
 =\int_Y\beta_{\varepsilon'}\widehat f\,\mathcal T^k\psi\dvol .
\]
Since $|\mathcal T^k\psi|\le C\|\psi\|_{\smooth^k(\ol Y)}$ on $Y$, the right side is bounded by $C\|\psi\|_{\smooth^k(\ol Y)}$ with a constant
that does not depend on $\varepsilon'$. As $\varepsilon'\downarrow0$, the left side converges to $\int_Yf\psi\dvol$ by dominated
convergence, because $f\in L^1(Y\cap\mathfrak B)$. This proves \eqref{eq:target-pairing}.
\end{proof}

\subsection{The parts away from the maximizer}\label{ssec:separation}

Away from the maximizer $y_*$ in Lemma \ref{lem:maximizer} we change the affine function $L$ slightly, in such a way that the maximum of the
exponent becomes smaller.

\begin{lemma}\label{lem:separation}
Suppose that $\max_{\ol Y}q>0$, and let $a$, $L$, $\ell$, $y_*$ and $Q$ be as in Lemma \ref{lem:maximizer}. Let
$\theta\in\smooth_c^\infty(\C^n)$ be a function with $0\le\theta\le1$ that is equal to $1$ near $y_*$. Then there are finitely many
functions $\chi_1,\dots,\chi_\iota\in\smooth_c^\infty(\C^n)$, complex affine functions $\Lambda_1,\dots,\Lambda_\iota$ on $\C^n$ and numbers
$\lambda_1,\dots,\lambda_\iota>0$ such that the functions $L_i:=L+\lambda_i\Lambda_i$ have the following properties.
\begin{enumerate}[(1)]
\item $1-\theta=\chi_1+\dots+\chi_\iota$ on $\ol Y$, and $\Re\Lambda_i>0$ on $\supp\chi_i$ for each $i$.
\item For each $i$ we have $|dL_i|\le1$ and
\begin{equation}\label{eq:Qi}
 -2a<\Re L_i<0\quad\text{on }\ol Y,\qquad Q_i:=\max_{\ol Y}(q+\Re L_i)<Q .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $y_1\in\ol Y\cap\supp(1-\theta)$ put $d:=|y_1-y_*|>0$ and $\Lambda(y):=\ip{y-y_*}{y_1-y_*}-\frac12d^2$. This is a complex affine function
with $\Re\Lambda(y_*)=-\frac12d^2$ and $\Re\Lambda\ge\frac14d^2$ on $\ol{B(y_1,d/4)}$. By compactness, finitely many of the balls
$B(y_1,d/4)$ cover $\ol Y\cap\supp(1-\theta)$. Let $B(y_i,d_i/4)$, $1\le i\le\iota$, be these balls and let $\Lambda_i$ be the
corresponding affine functions. By a partition of unity we find $\chi_i\in\smooth_c^\infty(B(y_i,d_i/4))$ with
$\sum_i\chi_i=1-\theta$ on $\ol Y$. This proves (1).

We show that (2) holds if $\lambda_i>0$ is sufficiently small. This is clear for $|dL_i|\le1$, since $|dL|\le\frac12$, and for the
inequalities $-2a<\Re L_i<0$, since $-a<\ell<0$ on the compact set $\ol Y$. The set $S_i$ of all $y\in\ol Y$ with
$\Re\Lambda_i(y)\ge-\frac14d_i^2$ is compact and does not contain $y_*$. By Lemma \ref{lem:maximizer}(2) and the upper semicontinuity of $q$ there is a
number $\varepsilon_i>0$ with $q+\ell\le Q-\varepsilon_i$ on $S_i$. Hence $q+\Re L_i<Q$ on $S_i$ if $\lambda_i\sup_Y|\Lambda_i|<\varepsilon_i$. On
$\ol Y\setminus S_i$ we have $q+\Re L_i\le Q-\frac{\lambda_i}4d_i^2$. This proves $Q_i<Q$, because the upper semicontinuous function
$q+\Re L_i$ attains its maximum.
\end{proof}

\subsection{The order of the choices}\label{ssec:choices}

Suppose that $K_y$ admits almost normal holomorphic fields for each $y\in\bdy Y$, and that $\max_{\ol Y}q>0$ for some $m$. In the next
subsection we derive a contradiction. For this we choose the parameters in the following order.
\begin{enumerate}[(i)]
\item The exponent $\alpha$ is given by Theorem \ref{thm:distance}, and the integer $m$ is fixed.
\item We choose $a$ as in \eqref{eq:a} and then $L$, $\ell$, $y_*$ and $Q$ by Lemma \ref{lem:maximizer}. This determines $K=K_{y_*}$. Let
$c_*$ and $C_*$ be the constants of Definition \ref{def:normal-fields} for $K$.
\item Let $\epsilon:=\epsilon_1$ be the number from Proposition \ref{prop:lower-bound}. It is admissible, i.e., it depends only on
$n$, $m$, $c_*$, $C_*$ and $\sup_Y|y|$.
\item We choose a field $V$ that satisfies \eqref{eq:V-on-K} for this $\epsilon$. Lemma \ref{lem:flow} gives the neighborhoods
$\mathcal N_0$, $\mathcal N_1$, $\mathcal N_2$ and the number $s_V$. We choose $\eta$ and $\mathcal N_3$ as in Subsection \ref{ssec:setting}. Now
the function $M$ in \eqref{eq:M} and the number $\gamma_0$ of Lemma \ref{lem:gaps} are determined.
\item By Lemma \ref{lem:cluster}(2) there is a neighborhood $\mathcal U$ of $y_*$ such that $G(Y\cap\mathcal U)$ is contained in the
interior of $\{\eta=1\}$. We choose $\mathfrak B'\Subset\mathfrak B\subset\mathcal U$ as in Lemma \ref{lem:target-pairing}, a function
$\theta\in\smooth_c^\infty(\mathfrak B')$ with $0\le\theta\le1$ that is equal to $1$ near $y_*$, and then $\chi_i$, $\Lambda_i$, $\lambda_i$,
$L_i$ and $Q_i$, $1\le i\le\iota$, by Lemma \ref{lem:separation}.
\item We choose $q_1$ and then $q_0$ such that
\begin{equation}\label{eq:q0q1}
 \max\{0,Q_1,\dots,Q_\iota\}<q_1<Q<q_0\qquad\text{and}\qquad q_0+q_1<2Q .
\end{equation}
\item We choose $\sigma$ with $0<\sigma<\min\{\gamma_0,\ Q-\frac12(q_0+q_1)\}$.
\item Finally, $t$ tends to $0$ through the selected scales for $\sigma$, which exist by Lemma \ref{lem:scales}.
\end{enumerate}
Each choice depends only on the previous ones. The number $\epsilon$ is compared only with admissible constants, and these are known
before $V$ is chosen. The derivatives of $V$ and the sizes of the neighborhoods have an influence on the constants in the
later steps and on how small $t$ has to be, but not on $\epsilon$.

\subsection{The growth exponent is zero}\label{ssec:zero}

\begin{proposition}\label{prop:exponent-zero}
Suppose that $K_y$ admits almost normal holomorphic fields for each $y\in\bdy Y$. Then, for each integer $m\ge1$, the function $q$ in
\eqref{eq:q} is zero on $\ol Y$.
\end{proposition}

\begin{proof}
Assume, to get a contradiction, that $\max_{\ol Y}q>0$ for some $m$. We make the choices of Subsection \ref{ssec:choices}. Let $t$ be a
small selected scale for $\sigma$ and let $\mathbf g=\mathbf g_{N_t}$ with the components $g_P:=e^{N_tL(F)}JP(F)$, $P\in\mathcal P_m$. By
the choice of $\mathcal U$ and $\theta$ we have $\eta\,\theta(F)=\theta(F)$ on $X$. By \eqref{eq:H} and Lemma \ref{lem:separation}(1),
\begin{multline}\label{eq:H-split}
 \mathcal H(0)=\sum_{P\in\mathcal P_m}\int_X\theta(F)\,(D^{2m}g_P)_{2t}\,\ol{g_P}\dvol\\
 +\sum_{P\in\mathcal P_m}\sum_{i=1}^\iota\int_X\eta\,\chi_i(F)\,(D^{2m}g_P)_{2t}\,\ol{g_P}\dvol .
\end{multline}

\emph{The integrals near $y_*$.} We substitute $x=G(y)$. Then $dV(x)=|J_G(y)|^2\,dV(y)$, and by \eqref{eq:JJ} we have
$\ol{g_P(G(y))}\,|J_G(y)|^2=J_G(y)\,\ol{e^{N_tL(y)}P(y)}$. So the integral with the factor $\theta(F)$ is equal to
\begin{equation}\label{eq:main-term}
 \int_YJ_G(y)\,(D^{2m}g_P)(\Phi_{2t}(G(y)))\,\theta(y)\,\ol{e^{N_tL(y)}P(y)}\dvol .
\end{equation}
Let $f(y)$ be the product of the first two factors for $y\in Y\cap\mathfrak B$. Since $G$ maps $Y\cap\mathfrak B$ into the interior of
$\{\eta=1\}$, the function $f$ is holomorphic on $Y\cap\mathfrak B$. Cauchy's estimates give $|J_G|\le C\delta_Y^{-n}$ on $Y$, and by Lemma
\ref{lem:Q}(1) they give $|D^{2m}g_P|\le C\delta_X^{-2m-n}$ on $X\cap\mathcal N_1$. By \eqref{eq:flow-depth} and the second inequality in
\eqref{eq:distance},
\[
 \delta_X(\Phi_{2t}(G(y)))\ge\delta_X(G(y))\ge c\,\delta_Y(y)^{1/\alpha}.
\]
Hence $|f|\le C\delta_Y^{-A_1}$ with $A_1:=n+(2m+n)/\alpha$, where $C$ does not depend on $t$. For each fixed $t$ we have
$f\in L^1(Y\cap\mathfrak B)$, because $(D^{2m}g_P)_{2t}$ is bounded on $X\cap\mathcal N_2$ and $\int_Y|J_G|^2\dvol=\operatorname{Vol}(X)$. The
function $\psi:=\theta\,\ol{e^{N_tL}P}$ satisfies $\|\psi\|_{\smooth^k(\ol Y)}\le\poly$ for each fixed $k$, because $\ell<0$ on $\ol Y$. By
Lemma \ref{lem:target-pairing}, the integrals in \eqref{eq:main-term} are bounded by $\poly$.

\emph{The other integrals.} We fix $P$ and $i$ and apply Proposition \ref{prop:cutoff} with $R:=s_V/4$, $\omega:=3a$ and
\[
\begin{alignedat}{2}
 \mathfrak a_t&:=(D^{2m}g_P)_{2t},&\qquad b&:=JP(F)\,e^{N_tL_i(F)},\\
 \chi&:=\eta,&\qquad\psi(y)&:=\chi_i(y)\,e^{-N_t\lambda_i\ol{\Lambda_i(y)}} .
\end{alignedat}
\]
Since $L_i=L+\lambda_i\Lambda_i$, we have
\[
 \ol b\,\psi(F)=\ol{JP(F)}\,e^{N_t\ol{L(F)}}\,e^{N_t\lambda_i\ol{\Lambda_i(F)}}\,\chi_i(F)\,e^{-N_t\lambda_i\ol{\Lambda_i(F)}}
 =\ol{g_P}\,\chi_i(F),
\]
so that $\int_X\chi\,\mathfrak a_t\,\ol b\,\psi(F)\dvol$ is the integral in \eqref{eq:H-split}. We check the hypotheses. Let $t<s_V/16$. By
\eqref{eq:flow-depth} the function $\mathfrak a_t$ is holomorphic and bounded on $X\cap\mathcal N_1$ for each fixed $t$. Since $\Re L_i<0$ on
$\ol Y$, we have $|b|\le|JP(F)|$ and $b\in L^2(X)$. On $\supp\chi_i$ we have $\Re\Lambda_i>0$ and hence $|e^{-N_t\lambda_i\ol{\Lambda_i}}|\le1$.
So the derivatives of $\psi$ up to any fixed order are bounded by $\poly$ on $\C^n$. By \eqref{eq:q0q1} and \eqref{eq:a}, and since
$Q\le\max q\le m-\alpha/2$ by Lemma \ref{lem:exponent},
\[
 q_1+\omega<Q+3a\le m-\frac\alpha2+\frac{3\alpha}8<m .
\]
Thus the condition $q_1+\omega<m$ in Proposition \ref{prop:cutoff} is a consequence of the estimate on layers in Lemma \ref{lem:layers}.

We verify \eqref{eq:hyp-a}. Let $0\le s\le R$. Then $(\mathfrak a_t)_s=(D^{2m}g_P)_{2t+s}$. We apply Cauchy's estimate for the derivative of
order $m$ with respect to $z$ on the circle $|z-(2t+s)|=c_0(2t+s)$, as in \eqref{eq:cauchy-time}. By \eqref{eq:flow-depth}, $\Phi_z$ maps
$X\cap\supp\eta$ into $X_{c(t+s)}$ with $c:=c_*/4$ for these $z$, and by \eqref{eq:change}
\[
 \|(\mathfrak a_t)_s\|\le C(t+s)^{-m}\,\|\mathbf g_{N_t}\|_{m,X_{c(t+s)}}\le\poly\,(t+s)^{-m}\,\|\mathbf g_{N_{t+s}}\|_{m,X_{c(t+s)}} .
\]
In the second step we used \eqref{eq:weight-g}, where the exponential factor is at most $1$ because $N_t\ge N_{t+s}$ and $\ell<0$. Since
$q_0>Q$, Lemma \ref{lem:Q}(2) shows that the last norm is at most $C(t+s)^{-q_0}$ if $t+s$ is small. If $t+s$ is bounded from below,
then this norm is bounded. This proves \eqref{eq:hyp-a}.

We verify \eqref{eq:hyp-b}. Let $0<s\le R$, let $0\le j\le m$ and let $P'$ be a monomial of degree at most $4m$. By \eqref{eq:change}
and \eqref{eq:flow-depth} the left side of \eqref{eq:hyp-b} for $P'$ is at most $\sqrt2$ times the norm of
$D^j[b\,P'(F)]=D^j[e^{N_tL_i(F)}J\,(PP')(F)]$ in $L^2(X_{c_*s/2}\cap\mathcal N_1)$. We apply Lemma \ref{lem:weight} with $\Lambda=L_i$, $P_1=P'$,
$N=N_t$ and $N'=N_s$. Although $PP'$ may have degree $5m$, only monomials of degree at most $m$ occur on the right side of
\eqref{eq:weight}. For $x\in X\cap\mathcal N_1$ this gives
\[
 \big|D^j[b\,P'(F)](x)\big|\le C\Big(1+\Big|\log\frac ts\Big|\Big)^me^{(N_t-N_s)\Re L_i(F(x))}\,\big|D^j\mathbf g^{L_i}_{N_s}(x)\big| .
\]
If $s\ge t$, then $N_t-N_s=\log(s/t)\ge0$ and the exponential factor is at most $1$, because $\Re L_i<0$. If $s<t$, then the exponential
factor is at most $(t/s)^{2a}$ by \eqref{eq:Qi}, and $(1+\log\frac ts)^m(\frac ts)^{2a}\le C(\frac ts)^{3a}$. Therefore
\[
 \|(D^j[b\,P'(F)])_s\|\le\poly\,\max\{1,t/s\}^{3a}\,\|\mathbf g^{L_i}_{N_s}\|_{m,X_{c_*s/2}} .
\]
By Lemma \ref{lem:weighted-growth} with $\Lambda=L_i$ and $S=\ol Y$, and by $q_1>\max\{0,Q_i\}$, the last norm is at most $Cs^{-q_1}$ for
$0<s\le R$, where $C$ does not depend on $t$. This proves \eqref{eq:hyp-b} with $\omega=3a$.

Proposition \ref{prop:cutoff} now shows that each integral in the second sum of \eqref{eq:H-split} is bounded by $\poly t^{-q_0-q_1}$.

\emph{Conclusion.} We have shown that $|\mathcal H(0)|\le\poly\,t^{-q_0-q_1}$. On the other hand, Proposition \ref{prop:lower-bound} gives
$\Re\mathcal H(0)\ge\frac12t^{-2Q+2\sigma}$ for all sufficiently small selected scales $t$ for $\sigma$. Hence
$t^{-(2Q-2\sigma-q_0-q_1)}\le\poly$ for these $t$. This is a contradiction, because $2\sigma<2Q-q_0-q_1$ by the choice of $\sigma$.
\end{proof}

\subsection{From the growth exponent to the regularity of the maps}\label{ssec:regularity}

\begin{lemma}\label{lem:smooth-products}
Let $m\ge1$ be an integer for which the function $q$ in \eqref{eq:q} is zero on $\ol Y$. Then $JP(F)$ belongs to the Sobolev space
$W^{m-1,2}(X)$ for each $P\in\mathcal P_m$.
\end{lemma}

\begin{proof}
By \eqref{eq:q}, each $y\in\ol Y$ has a neighborhood $U$ for which the limsup in \eqref{eq:q} is less than $\frac12$. Finitely many of these
neighborhoods cover $\ol Y$. Therefore
\begin{equation}\label{eq:half}
 \|JP(F)\|_{m,X_r}\le C\,r^{-1/2}\qquad\text{for all small }r>0 .
\end{equation}
Put $f:=JP(F)$ and let $|\beta|\le m-1$. For $p\in\bdy X$ let $e$ be the inward unit normal at $p$. There are a neighborhood
$\mathcal U_p$ of $p$ and numbers $c,s_0>0$ such that $\delta_X(x+ue)\ge c(\delta_X(x)+u)$ for $x\in X\cap\mathcal U_p$ and $0\le u\le s_0$. We
integrate the derivative $\partial_e\partial^\beta f$ in the direction $e$ along the segments from $x+se$ to $x+s_0e$. By
Minkowski's inequality and \eqref{eq:half}, with norms in $L^2(X\cap\mathcal U_p)$ and after decreasing $s_0$,
\[
 \|\partial^\beta f(\cdot+se)\|\le\|\partial^\beta f(\cdot+s_0e)\|+\int_s^{s_0}\|\partial_e\partial^\beta f(\cdot+ue)\|\,du
 \le C+C\int_0^{s_0}u^{-1/2}\,du,\qquad0<s<s_0 .
\]
By Fatou's lemma we may let $s\downarrow0$, and we get $\partial^\beta f\in L^2(X\cap\mathcal U_p)$. Since $\bdy X$ is compact and $f$ is smooth
in $X$, it follows that $\partial^\beta f\in L^2(X)$.
\end{proof}

The next lemma recovers information on $F$ from the products $JP(F)$. It is related to the division theorem of Bell and Catlin \cite{BC82} and
Diederich and Fornaess \cite{DF82}. We need only a bound for $F'$, and this has a short proof.

\begin{lemma}\label{lem:derivative-bound}
Let $k>n/\alpha$ be an integer and suppose that $JP(F)\in\smooth^k(\ol X)$ for each monomial $P$ of degree at most $k$. Then there is a
constant $C$ that depends on $k$, $X$, $Y$ and $F$ such that
\begin{equation}\label{eq:derivative-bound}
 \|F'(x)\|\le C\,\delta_X(x)^{-n/(\alpha k)}\qquad\text{for every }x\in X,
\end{equation}
and $F$ extends continuously to $\ol X$.
\end{lemma}

\begin{proof}
Since $|J_G|\le C\delta_Y^{-n}$, \eqref{eq:JJ} and the first inequality in \eqref{eq:distance} give
\begin{equation}\label{eq:J-lower}
 |J(x)|\ge c\,\delta_Y(F(x))^n\ge c'\,\delta_X(x)^{n/\alpha}\qquad\text{for }x\in X .
\end{equation}
Let $F_i$ be a component of $F$ and let $D_v$ be the derivative in the direction of a unit vector $v\in\C^n$. For fixed $x\in X$ the function
$z\mapsto(F_i(z)-F_i(x))^k$ vanishes to order at least $k$ at $x$. Hence
\[
 D_v^k\big[J(z)\,(F_i(z)-F_i(x))^k\big]_{z=x}=k!\,J(x)\,(D_vF_i(x))^k .
\]
By the binomial formula the left side is a linear combination of the numbers $D_v^k[JF_i^j](x)$, $0\le j\le k$, whose coefficients are
bounded because $F$ is bounded. By the hypothesis the left side is bounded independently of $x$ and $v$. Together with
\eqref{eq:J-lower} we get $|D_vF_i(x)|^k\le C\delta_X(x)^{-n/\alpha}$. This is \eqref{eq:derivative-bound}. Since $n/(\alpha k)<1$, Lemma
\ref{lem:paths}(2) shows that $F$ extends continuously to $\ol X$.
\end{proof}

\subsection{Proofs of the theorems}\label{ssec:proofs}

\begin{proof}[Proof of Theorem \ref{thm:fields}]
By Proposition \ref{prop:exponent-zero} the function $q$ is zero for each $m$. Let $P$ be a monomial and let $k\ge0$ be an integer. We
apply Lemma \ref{lem:smooth-products} with $m\ge\max\{k+1,\deg P\}$ and get $JP(F)\in W^{k,2}(X)$. Since $k$ is arbitrary, the Sobolev
embedding theorem gives $JP(F)\in\smooth^\infty(\ol X)$ for each monomial $P$. By Lemma \ref{lem:derivative-bound}, $F$ extends continuously
to $\ol X$.

We now interchange the roles of the maps. For $x\in\bdy X$ the cluster set of $F$ at $x$ is the point $F(x)\in\bdy Y$. The constant field
whose value is the inward unit normal to $\bdy Y$ at $F(x)$ shows that this set admits almost normal holomorphic fields. Hence the first
part of the proof applies to $G:Y\to X$, and it gives $J_GP(G)\in\smooth^\infty(\ol Y)$ for each monomial $P$.

In particular, $J$ and $J_G$ are bounded. By \eqref{eq:JJ} both are bounded away from zero. Therefore the components $F_i=(JF_i)/J$ of $F$
belong to $\smooth^\infty(\ol X)$, and the components of $G$ belong to $\smooth^\infty(\ol Y)$. By continuity, $G\circ F$ is the identity on
$\ol X$ and $F\circ G$ is the identity on $\ol Y$. Hence $F$ and $G$ extend to mutually inverse $\smooth^\infty$ diffeomorphisms between
$\ol X$ and $\ol Y$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:one-sided}]
Suppose first that $G$ extends continuously to $\ol Y$. If $x\in K_y$ and $x_j\in X$ satisfy $x_j\to x$ and $F(x_j)\to y$, then
$x_j=G(F(x_j))\to G(y)$. Thus $K_y=\{G(y)\}$ for each $y\in\bdy Y$. The constant field with the value $\nu(G(y))$ satisfies
\eqref{eq:normal-fields} for each $\epsilon>0$ with $c_*=C_*=1$. The theorem follows from Theorem \ref{thm:fields}. If $F$ extends
continuously to $\ol X$, we apply the same argument to $G:Y\to X$ and its inverse $F$.
\end{proof}

We also prove the statement on the Lipschitz property in Remark \ref{rem:one-sided}. Suppose that $F$ and $G$ extend to mutually inverse
$\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$. It is enough to show that $|F(x)-F(x')|\le C|x-x'|$ for $x,x'\in X$, because
the same argument applies to $G$. Let $r_1>0$ be small. If $|x-x'|\ge r_1$, the estimate holds because $Y$ is bounded. If $|x-x'|<r_1$ and
the segment $[x,x']$ is contained in $X$, it holds because $F'$ is bounded. In the remaining case $x$ and $x'$ belong to $B(p,r_1)$ for
some $p\in\bdy X$. In the coordinates $(\xi,\xi_{2n})$ from the proof of Lemma \ref{lem:paths}, the diffeomorphism
$(\xi,\xi_{2n})\mapsto(\xi,\xi_{2n}-\varphi(\xi))$ maps $X$ near $p$ to a half space. The inverse image of the segment between the images of
$x$ and $x'$ is a path in $X$ of length at most $C|x-x'|$, and we use again that $F'$ is bounded.

\begin{remark}\label{rem:one-epsilon}
In Theorem \ref{thm:fields} it is enough to have the field $V$ for a single number $\epsilon$. More precisely, let $k$ be the smallest integer
larger than $n/\alpha$ and put $m:=k+n+2$. Suppose that for each $y\in\bdy Y$ there are constants $c_*,C_*>0$ and a holomorphic map $V$ from a
neighborhood of $K_y$ to $\C^n$ that satisfies \eqref{eq:normal-fields} on $K=K_y$ with $\epsilon=\epsilon_1$, where
$\epsilon_1$ is the number from Proposition \ref{prop:lower-bound} for this $m$ and these constants $c_*$ and $C_*$. This number depends only on $n$, $\alpha$, $\sup_Y|y|$, $c_*$ and
$C_*$. Then the conclusion of Theorem \ref{thm:fields} holds.

Indeed, the proof of Proposition \ref{prop:exponent-zero} for a given $m$ uses only a field for this value of $\epsilon$. Hence $q$ is zero for
$m=k+n+2$. By Lemma \ref{lem:smooth-products}, $JP(F)\in W^{k+n+1,2}(X)$ for each monomial $P$ of degree at most $k$. Since $X$ has real
dimension $2n$, the Sobolev embedding theorem gives $JP(F)\in\smooth^k(\ol X)$. By Lemma \ref{lem:derivative-bound}, $F$ extends
continuously to $\ol X$, and Theorem \ref{thm:one-sided} applies.
\end{remark}

\section{Cluster sets and boundary geometry}\label{sec:clusters}

In this section we prove Theorem \ref{thm:point} and Corollary \ref{cor:E-plus}. We first consider a point of $K_y$ at which the Levi form
of $\bdy X$ has a negative eigenvalue. Then we consider points of finite type. The proof in the second case uses analytic discs whose
images stay close to $\bdy X$.

\subsection{A negative Levi direction}\label{ssec:negative}

\begin{lemma}\label{lem:negative-levi}
Let $y\in\bdy Y$ and suppose that $K_y$ contains a point $p$ at which the Levi form of $\bdy X$ has a negative eigenvalue. Then
$K_y=\{p\}$.
\end{lemma}

\begin{proof}
\emph{A disc at $p$.} Let $\rho$ be a defining function for $X$ near $p$ with $\rho<0$ in $X$. We denote its derivatives at $p$ by $\rho_j$,
$\rho_{jk}$ and $\rho_{j\ol k}$. By assumption there is a vector $v\in\C^n$ with $\sum_j\rho_jv_j=0$ and
$\sum_{j,k}\rho_{j\ol k}v_j\ol{v_k}<0$. Since $\rho_1,\dots,\rho_n$ are not all zero, there is a vector $v'\in\C^n$ with
$\sum_j\rho_jv'_j=-\frac12\sum_{j,k}\rho_{jk}v_jv_k$. Put
\[
 \gamma(\zeta):=p+\zeta v+\zeta^2v' .
\]
By the choice of $v'$ the terms of $\rho\circ\gamma$ that are multiples of $\zeta^2$ and $\ol\zeta^2$ vanish, and
\begin{equation}\label{eq:levi-disc}
 \rho(\gamma(\zeta))=|\zeta|^2\sum_{j,k}\rho_{j\ol k}v_j\ol{v_k}+O(|\zeta|^3)\le-c|\zeta|^2
\end{equation}
for all sufficiently small $\zeta$, with a constant $c>0$.

\emph{Extension of holomorphic functions.} Let $r>0$ be small and fixed. The circle $\gamma(\{|\zeta|=r\})$ is a compact subset of $X$.
Hence there is a number $r_1>0$ such that, for each holomorphic function $f$ on $X$,
\[
 \widetilde f(z):=\frac1{2\pi}\int_0^{2\pi}f\big(\gamma(re^{i\theta})+z-p\big)\,d\theta
\]
is a well-defined holomorphic function on $B(p,r_1)$. We show that $\widetilde f=f$ on $B(p,r_1)\cap X$ if $r$ and $r_1$ are small. Let $\nu$ be the
inward unit normal at $p$ and let $z=p+\tau\nu+z'$ with small $\tau>0$ and $|z'|\le c'\tau$. For $|\zeta|\le r$ we have, by
\eqref{eq:levi-disc},
\[
 \rho(\gamma(\zeta)+z-p)\le-c|\zeta|^2-c''\tau+C|z'|<0
\]
if $r$ and $c'$ are small, where $c''>0$ depends only on $\rho$. So the whole translated disc is contained in $X$, and the mean value
property gives $\widetilde f(z)=f(\gamma(0)+z-p)=f(z)$. These points $z$ form a set with nonempty interior in $B(p,r_1)\cap X$, and this
intersection is connected for small $r_1$. By the identity theorem, $\widetilde f=f$ on $B(p,r_1)\cap X$.

\emph{Extension of $F$.} We apply this to the components of $F$ and to the function $1/J$. We obtain a holomorphic map
$\widetilde F:B(p,r_1)\to\C^n$ and a holomorphic function $\widetilde{(1/J)}$. The identity $\det\widetilde F'\cdot\widetilde{(1/J)}=1$ holds on
$B(p,r_1)\cap X$, and therefore on $B(p,r_1)$. Hence $\widetilde F$ is locally biholomorphic at $p$. Since $p\in K_y$, there are $x_j\in X$
with $x_j\to p$ and $F(x_j)\to y$, and it follows that $\widetilde F(p)=y$.

\emph{The sides of the boundaries.} We choose a small ball $U$ with center $y$ and a neighborhood $\mathcal B$ of $p$ in $B(p,r_1)$ such
that $\widetilde F$ maps $\mathcal B$ biholomorphically onto $U$, that $U\cap\bdy Y$ is connected, and that $U\setminus\bdy Y$ has exactly the two components
$U\cap Y$ and $U\setminus\ol Y$. Since $F$ is proper, $\widetilde F$ maps $\mathcal B\cap\bdy X$ into $\bdy Y$. The image of
$\mathcal B\cap\bdy X$ is open in $U\cap\bdy Y$, because $\widetilde F$ is a diffeomorphism and both sets are hypersurfaces. It is also closed in
$U\cap\bdy Y$, because $\mathcal B\cap\bdy X$ is closed in $\mathcal B$, and it contains $y$. Hence
$\widetilde F(\mathcal B\cap\bdy X)=U\cap\bdy Y$, and $\widetilde F$ maps $\mathcal B\setminus\bdy X$ homeomorphically onto $U\setminus\bdy Y$. The set
$\mathcal B\cap X$ is open and closed in $\mathcal B\setminus\bdy X$. So its image is a union of components of $U\setminus\bdy Y$. This image is not
empty and it is contained in $Y$. Therefore $\widetilde F(\mathcal B\cap X)=U\cap Y$, and the inverse of $\widetilde F:\mathcal B\to U$ coincides with
$G$ on $U\cap Y$. Consequently, $G(y')\to p$ as $y'\to y$ in $Y$, i.e., $K_y=\{p\}$.
\end{proof}

\subsection{Finite type and thin analytic discs}\label{ssec:finite-type}

Let $p\in\bdy X$ be a point of finite type. We fix an integer $\tau$ that is larger than the D'Angelo $1$-type of $\bdy X$ at $p$. Let
$\mathcal O_0$ be the ring of germs of holomorphic functions at $0\in\C^n$, let $\mathfrak m$ be its maximal ideal, and put
\[
 \mathsf B:=\dim_\C\mathcal O_0/\mathfrak m^{n\tau}=\binom{n+n\tau-1}n,\qquad\kappa:=2\mathsf B .
\]
We use the defining function $\rho:=-\delta_X$ near $p$. Let $\mathcal V$ be the finite-dimensional real vector space of the real-valued
polynomials in $(z,\ol z)$, $z\in\C^n$, of degree at most $\kappa$ without constant term.
We use the Euclidean norm of the vector of coefficients on $\mathcal V$, so that closed balls in $\mathcal V$ are semialgebraic. Let $\mathsf P\in\mathcal V$ be the Taylor polynomial of
degree $\kappa$ of $z\mapsto\rho(p+z)$ at $0$.

We write the elements of $\mathcal V$ in a special form. Let $\mathsf Z=\mathsf Z(z)$ be the column vector of all monomials $z^\mu$ with
$1\le|\mu|\le\kappa$. For $\mathsf P'\in\mathcal V$ let $2\Re\mathsf h$, with a holomorphic polynomial $\mathsf h$ and $\mathsf h(0)=0$, be the sum
of the pure terms of $\mathsf P'$, i.e., of the terms that are multiples of $z^\mu$ or $\ol z^\mu$. The sum of the other terms has the form
$\mathsf Z^*\mathsf A\mathsf Z$ with a Hermitian matrix $\mathsf A$. We put $\mathsf f:=\frac12(\mathrm{Id}+\mathsf A)\mathsf Z$ and
$\mathsf g:=\frac12(\mathrm{Id}-\mathsf A)\mathsf Z$. Then
\begin{equation}\label{eq:decomposition}
 \mathsf P'=2\Re\mathsf h+\|\mathsf f\|^2-\|\mathsf g\|^2,
\end{equation}
where $\|\cdot\|$ is the Euclidean norm of vectors, and $\mathsf h$, $\mathsf f$ and $\mathsf g$ are holomorphic polynomials that vanish at
$0$ and whose coefficients depend continuously on $\mathsf P'$. The vectors $\mathsf f$ and $\mathsf g$ have the same number of components. For a unitary matrix $\mathsf U$ of this size let
$\mathcal I_{\mathsf U}(\mathsf P')$ be the ideal in $\mathcal O_0$ that is generated by $\mathsf h$ and the components of
$\mathsf f-\mathsf U\mathsf g$. We call $\mathsf h$ and these components the generators of $\mathcal I_{\mathsf U}(\mathsf P')$.

\begin{lemma}\label{lem:algebra}
Let $p\in\bdy X$ be a point of finite type, and let $\tau$, $\kappa$, $\mathcal V$ and $\mathsf P$ be as above. There is a closed ball
$\mathcal K_1$ in $\mathcal V$ with center $\mathsf P$ such that the following holds. If $\mathsf P'\in\mathcal K_1$ and if
$\gamma$ is a germ of a holomorphic map from $(\C,0)$ to $(\C^n,0)$ with $\gamma'(0)\ne0$, then the Taylor polynomial of degree $\kappa$ of
$\mathsf P'\circ\gamma$ at $0$ is not zero.
\end{lemma}

\begin{proof}
\emph{Step 1. The orders of the generators for $\mathsf P'=\mathsf P$.} Let $\gamma$ be a germ of a holomorphic curve at $0$ of order $d$, i.e.,
$|\gamma(\zeta)|$ is comparable to $|\zeta|^d$ near $0$. We claim that at least one of the generators of $\mathcal I_{\mathsf U}(\mathsf P)$ has
order at most $\tau d$ along $\gamma$. If this is not the case, then $\mathsf h\circ\gamma$ and $(\mathsf f-\mathsf U\mathsf g)\circ\gamma$ vanish to an
order larger than $\tau d$. Since
\[
 \|\mathsf f\|^2-\|\mathsf g\|^2=\|\mathsf f\|^2-\|\mathsf U\mathsf g\|^2=\Re\ip{\mathsf f-\mathsf U\mathsf g}{\mathsf f+\mathsf U\mathsf g},
\]
$\mathsf P\circ\gamma$ vanishes to an order larger than $\tau d$. The difference of $\rho(p+\cdot)$ and $\mathsf P$ is $O(|z|^{\kappa+1})$, and
$(\kappa+1)d>\tau d$ because $\kappa\ge\mathsf B\ge n\tau\ge\tau$. Hence $\rho(p+\gamma)$ vanishes to an order larger than $\tau d$. This contradicts the choice
of $\tau$.

\emph{Step 2. An inequality of \L ojasiewicz type.} We claim that for each $\mathsf U$ there is a constant $C_{\mathsf U}$ such that, near $0$,
\begin{equation}\label{eq:loj-ideal}
 |z|^\tau\le C_{\mathsf U}\big(|\mathsf h(z)|+\|\mathsf f(z)-\mathsf U\mathsf g(z)\|\big),
\end{equation}
where $\mathsf h$, $\mathsf f$ and $\mathsf g$ belong to $\mathsf P$. Suppose that this is false. Then the origin belongs to the closure of the
semialgebraic set of all $(z,\varepsilon)\in\C^n\times\R$ with $z\ne0$, $\varepsilon>0$ and
$|\mathsf h(z)|^2+\|\mathsf f(z)-\mathsf U\mathsf g(z)\|^2<\varepsilon^2|z|^{2\tau}$. By Result \ref{res:curve} there is a real-analytic curve
$s\mapsto(z(s),\varepsilon(s))$, $0\le s<1$, that starts at the origin and lies in this set for $s>0$. We write
$z(s)=\sum_{j\ge d}b_js^j$ with $b_d\ne0$ and $d\ge1$. The germ $\gamma(\zeta):=\sum_{j\ge d}b_j\zeta^j$ is holomorphic of order $d$, and
$\gamma(s)=z(s)$ for small $s\ge0$. By Step 1 there is a generator $\mathsf u$ whose order $e_1$ along $\gamma$ is at most $\tau d$. Hence
$|\mathsf u(z(s))|\ge cs^{e_1}\ge cs^{\tau d}\ge c'|z(s)|^\tau$ for small $s>0$. This contradicts $|\mathsf u(z(s))|\le\varepsilon(s)|z(s)|^\tau$,
because $\varepsilon(s)\to0$.

\emph{Step 3. The codimension of the ideals.} Let $\varphi\in\mathfrak m^{n\tau}$. By \eqref{eq:loj-ideal},
$|\varphi(z)|\le C|z|^{n\tau}\le C'(|\mathsf h(z)|+\|\mathsf f(z)-\mathsf U\mathsf g(z)\|)^n$ near $0$. The sum in the parentheses tends to $0$
at the origin, so that the exponent $n$ may be replaced by any smaller positive integer. By Result \ref{res:BS}, $\varphi$ belongs to
$\mathcal I_{\mathsf U}(\mathsf P)$. Hence $\mathfrak m^{n\tau}\subset\mathcal I_{\mathsf U}(\mathsf P)$, and
\begin{equation}\label{eq:codimension}
 \dim_\C\mathcal O_0/\big(\mathcal I_{\mathsf U}(\mathsf P')+\mathfrak m^{\mathsf B+1}\big)\le\mathsf B
\end{equation}
holds for $\mathsf P'=\mathsf P$ and each unitary matrix $\mathsf U$. We claim that there is a closed ball $\mathcal K_1$ with center $\mathsf P$ such that
\eqref{eq:codimension} holds for all $\mathsf P'\in\mathcal K_1$ and all $\mathsf U$. The image of $\mathcal I_{\mathsf U}(\mathsf P')$ in the
finite-dimensional space $\mathcal O_0/\mathfrak m^{\mathsf B+1}$ is spanned by the products of the generators with the monomials of degree at most
$\mathsf B$. So the left side of \eqref{eq:codimension} is $\dim_\C\mathcal O_0/\mathfrak m^{\mathsf B+1}$ minus the rank of a matrix that depends
continuously on $(\mathsf P',\mathsf U)$. A lower bound for the rank holds on an open set of pairs $(\mathsf P',\mathsf U)$. This open set contains
$\{\mathsf P\}\times\{\mathsf U:\mathsf U\text{ unitary}\}$, and the unitary group is compact. The claim follows.

\emph{Step 4. Conclusion.} Let $\mathsf P'\in\mathcal K_1$, let $\gamma$ be a germ with $\gamma(0)=0$ and $\gamma'(0)\ne0$, and suppose that all
coefficients of $\zeta^i\ol\zeta^j$, $i+j\le\kappa=2\mathsf B$, in the Taylor expansion of $\mathsf P'\circ\gamma$ are zero. We use
\eqref{eq:decomposition}. The coefficients with $j=0$ show that $\mathsf h\circ\gamma$ vanishes to order at least $2\mathsf B+1$. Let $\mathsf f_i$
and $\mathsf g_i$ be the coefficients of $\zeta^i$ in $\mathsf f\circ\gamma$ and $\mathsf g\circ\gamma$. The coefficients with
$1\le i,j\le\mathsf B$ show that
\[
 \ip{\mathsf f_i}{\mathsf f_j}=\ip{\mathsf g_i}{\mathsf g_j},\qquad1\le i,j\le\mathsf B .
\]
Since the Gram matrices of the two systems of vectors are equal, there is a unitary matrix $\mathsf U$ with $\mathsf f_i=\mathsf U\mathsf g_i$ for
$1\le i\le\mathsf B$. Hence all generators of $\mathcal I_{\mathsf U}(\mathsf P')$ vanish to order at least $\mathsf B+1$ along $\gamma$. The
homomorphism $\varphi\mapsto\varphi\circ\gamma$ from $\mathcal O_0$ to $\C\{\zeta\}/(\zeta^{\mathsf B+1})$ therefore vanishes on
$\mathcal I_{\mathsf U}(\mathsf P')+\mathfrak m^{\mathsf B+1}$. It is surjective because $\gamma'(0)\ne0$. So the dimension in
\eqref{eq:codimension} is at least $\mathsf B+1$, which is a contradiction.
\end{proof}

We combine this lemma with Result \ref{res:loj}. For $\mathsf a=(\mathsf a_1,\dots,\mathsf a_\kappa)\in(\C^n)^\kappa$ and
$\mathsf P'\in\mathcal V$ let $c_{ij}(\mathsf P',\mathsf a)$ be the coefficient of $\zeta^i\ol\zeta^j$ in the polynomial
$\mathsf P'\big(\sum_{l=1}^\kappa\mathsf a_l\zeta^l\big)$.

\begin{lemma}\label{lem:jets}
Let $\mathcal K_1$ be as in Lemma \ref{lem:algebra} and let $\mathcal K_2$ be a closed ball in $(\C^n)^\kappa$ with center $0$. There are constants
$C,\vartheta>0$ that depend on $\mathcal K_1$ and $\mathcal K_2$ such that
\begin{equation}\label{eq:jets}
 |\mathsf a_1|\le C\Big(\sum_{1\le i+j\le\kappa}|c_{ij}(\mathsf P',\mathsf a)|^2\Big)^\vartheta\qquad
 \text{for }\mathsf P'\in\mathcal K_1,\ \mathsf a\in\mathcal K_2 .
\end{equation}
\end{lemma}

\begin{proof}
The set $\mathcal K_1\times\mathcal K_2$ is compact and semialgebraic, and the real and imaginary parts of $c_{ij}(\mathsf P',\mathsf a)$ are real
polynomials in the real and imaginary parts of the coefficients of $\mathsf P'$ and of $\mathsf a$. If all $c_{ij}(\mathsf P',\mathsf a)$ with
$1\le i+j\le\kappa$ are zero, then $\mathsf a_1=0$ by Lemma \ref{lem:algebra}, applied to the germ $\gamma(\zeta)=\sum_l\mathsf a_l\zeta^l$. Now
\eqref{eq:jets} follows from Result \ref{res:loj}.
\end{proof}

We can now estimate discs whose entire image is close to the boundary. For domains with real-analytic boundary this estimate
is due to Edigarian \cite[Lemma~4.1]{Edi26b}. As in his proof, we apply \L ojasiewicz's inequality to the coefficients of discs of bounded degree. For smooth
boundaries of finite type we use Lemma \ref{lem:algebra} to obtain the inequality.

\begin{proposition}\label{prop:discs}
Let $p\in\bdy X$ be a point of finite type. There are constants $C,\vartheta,r_p>0$ that depend on $X$ and $p$ such that
\begin{equation}\label{eq:discs}
 |\gamma'(0)|\le C\Big(\sup_{\zeta\in\D}\delta_X(\gamma(\zeta))\Big)^\vartheta
\end{equation}
for each holomorphic map $\gamma:\D\to X$ with $|\gamma(0)-p|<r_p$.
\end{proposition}

\begin{proof}
Let $\mathcal K_1$ be as in Lemma \ref{lem:algebra} and let $\mathcal K_2$ be a closed ball in $(\C^n)^\kappa$ that contains all
$\mathsf a$ with $|\mathsf a_l|\le\operatorname{diam}(X)$ for $1\le l\le\kappa$. Let $\gamma:\D\to X$ be holomorphic with
$|\gamma(0)-p|<r_p$, and put $\mathsf e:=\sup_\D\delta_X\circ\gamma$. By the Schwarz lemma,
$|\gamma(\zeta)-\gamma(0)|\le\operatorname{diam}(X)|\zeta|$. If $r_p$ and $r_3\in(0,\frac12)$ are small, then $\gamma(\zeta)$ belongs for
$|\zeta|\le r_3$ to a compact neighborhood of $p$ on which $\rho=-\delta_X$ is smooth. There the derivatives of $\rho\circ\gamma$ of order at most
$2\kappa$ are bounded by a constant that does not depend on $\gamma$. Since $|\gamma'(0)|\le\operatorname{diam}(X)$, we may assume that
$\mathsf e\le r_3^{2\kappa}$.

Let $\gamma(\zeta)-\gamma(0)=\sum_{l\ge1}\mathsf a_l\zeta^l$ and $\mathsf a:=(\mathsf a_1,\dots,\mathsf a_\kappa)$. By Cauchy's estimates
$|\mathsf a_l|\le\operatorname{diam}(X)$, so that $\mathsf a\in\mathcal K_2$. Let $\mathsf P'\in\mathcal V$ be the Taylor polynomial of degree
$\kappa$ of $z\mapsto\rho(\gamma(0)+z)-\rho(\gamma(0))$ at $0$. If $r_p$ is small, then $\mathsf P'\in\mathcal K_1$. We have
\[
 \rho(\gamma(\zeta))-\rho(\gamma(0))=\mathsf P'\Big(\sum_{l=1}^\kappa\mathsf a_l\zeta^l\Big)+O(|\zeta|^{\kappa+1}),
\]
because the terms of $\gamma$ of order larger than $\kappa$ and the remainder of the Taylor expansion of $\rho$ contribute only to the terms of order larger than $\kappa$. Hence, for $1\le i+j\le\kappa$, the number $c_{ij}(\mathsf P',\mathsf a)$ is the coefficient of
$\zeta^i\ol\zeta^j$ in the Taylor expansion of $\rho\circ\gamma$ at $0$.

We estimate these coefficients. Put $r:=\mathsf e^{1/(2\kappa)}\le r_3$. The function $\zeta\mapsto\rho(\gamma(r\zeta))$ is bounded by
$\mathsf e$ on $\D$, because $|\rho|=\delta_X$ on $X$. Its Taylor polynomial of degree $2\kappa-1$ differs from it by at most
$Cr^{2\kappa}=C\mathsf e$ on $\D$. So this polynomial is bounded by $C\mathsf e$ on $\D$. Since all norms on a finite-dimensional space are
equivalent, its coefficients $c_{ij}(\mathsf P',\mathsf a)r^{i+j}$, $1\le i+j\le\kappa$, are also bounded by $C\mathsf e$. Hence
\[
 |c_{ij}(\mathsf P',\mathsf a)|\le C\mathsf e\,r^{-(i+j)}\le C\mathsf e\,r^{-\kappa}=C\mathsf e^{1/2},\qquad1\le i+j\le\kappa .
\]
Since $\gamma'(0)=\mathsf a_1$, \eqref{eq:discs} follows from \eqref{eq:jets}.
\end{proof}

The right side of \eqref{eq:discs} contains the depth of the whole disc and not only the depth of its center. This is needed on domains that
are not pseudoconvex. Near a point with a negative Levi eigenvalue, for instance, there are discs whose centers are arbitrarily close to
$\bdy X$ and whose derivatives at the center are bounded from below.

\subsection{Proof of Theorem \ref{thm:point}}\label{ssec:proof-point}

Let $p\in K_y$. If the Levi form of $\bdy X$ has a negative eigenvalue at $p$, then $K_y=\{p\}$ by Lemma \ref{lem:negative-levi}. Let $p$ be a
point of finite type and let $C$, $\vartheta$ and $r_p$ be as in Proposition \ref{prop:discs}. The following choice of discs and the integration of the
resulting bound are as in \cite[Section~4]{Edi26b}. Here we work near the single point $p$ of the cluster set. For $y'\in Y$ with $|G(y')-p|<r_p$ and a unit
vector $v\in\C^n$ we consider the disc
\[
 \gamma(\zeta):=G\big(y'+\tfrac12\delta_Y(y')\zeta v\big),\qquad\zeta\in\D .
\]
The points $y'+\frac12\delta_Y(y')\zeta v$ have depth at most $\frac32\delta_Y(y')$ in $Y$. By the first inequality in \eqref{eq:distance},
$\delta_X(\gamma(\zeta))\le C\delta_Y(y')^\alpha$ for $\zeta\in\D$. Since $\gamma'(0)=\frac12\delta_Y(y')G'(y')v$, Proposition \ref{prop:discs}
gives, for a fixed number $\sigma_0$ with $0<\sigma_0<\min\{1,\alpha\vartheta\}$,
\begin{equation}\label{eq:gradient-G}
 \|G'(y')\|\le C\,\delta_Y(y')^{-1+\sigma_0}\qquad\text{for all }y'\in Y\text{ with }|G(y')-p|<r_p .
\end{equation}

Let $y_j\in Y$ be points with $y_j\to y$ and $G(y_j)\to p$, and put $r_j:=2|y_j-y|$. Let $y''\in Y\cap B(y,r_j)$. By Lemma \ref{lem:paths}(1) with
$\Omega=Y$ and $\beta_0=1-\sigma_0$, for large $j$ there is a path $\Gamma$ in $Y$ from $y_j$ to $y''$ with
$\int_\Gamma\delta_Y^{-1+\sigma_0}|dz|\le Cr_j^{\sigma_0}$. By \eqref{eq:gradient-G}, each initial part of $\Gamma$ whose image under $G$ is contained in
$B(p,r_p)$ has an image of length at most $C'r_j^{\sigma_0}$. If $j$ is so large that $|G(y_j)-p|+C'r_j^{\sigma_0}<r_p$, then the image of
$\Gamma$ cannot leave $B(p,r_p)$. Indeed, at the first point outside this ball the distance from $p$ would be $r_p$, but it is at most
$|G(y_j)-p|+C'r_j^{\sigma_0}$. Consequently,
\[
 |G(y'')-p|\le|G(y_j)-p|+C'r_j^{\sigma_0}\qquad\text{for every }y''\in Y\cap B(y,r_j)
\]
and all large $j$. The right side tends to $0$ as $j\to\infty$. Hence $G(y'')\to p$ as $y''\to y$ in $Y$, and $K_y=\{p\}$. This completes the
proof of Theorem \ref{thm:point}.\qed

\medskip

By the definition of $E^+(X)$ we can state the theorem in the following form.

\begin{corollary}\label{cor:nonsingleton}
Let $y\in\bdy Y$. If $K_y$ contains more than one point, then $K_y\subset E^+(X)$.
\end{corollary}

\subsection{Proof of Corollary \ref{cor:E-plus}}\label{ssec:proof-E-plus}

By interchanging $F$ and $G$, if necessary, we may assume that each connected component of $E^+(X)$ has zero two-dimensional Hausdorff
measure. We show that $K_y$ admits almost normal holomorphic fields for each $y\in\bdy Y$. Then the corollary follows from Theorem
\ref{thm:fields}. If $K_y$ is a single point, we use a constant field as in the proof of Theorem \ref{thm:one-sided}. Suppose that $K_y$
contains more than one point. By Corollary \ref{cor:nonsingleton} and Lemma \ref{lem:cluster}(1), $K_y$ is a connected subset of $E^+(X)$. So it is
contained in a connected component of $E^+(X)$, and it has zero two-dimensional Hausdorff measure. The coordinate projections
$\pi_i(z)=z_i$ are $1$-Lipschitz. Therefore each compact set $\pi_i(K_y)\subset\C$ has zero area.

Let $\varepsilon'>0$ and let $\nu=(\nu_1,\dots,\nu_n)$ be the inward unit normal to $\bdy X$. By the Stone--Weierstrass theorem there are
polynomials $p_j$ in $(z,\ol z)$ with $|p_j-\nu_j|<\varepsilon'$ on $K_y$, $1\le j\le n$. By Result \ref{res:HR} the function $\ol{z_i}$ on
$\pi_i(K_y)$ is a uniform limit of rational functions of $z_i$ with poles off $\pi_i(K_y)$. If we replace each $\ol{z_i}$ in $p_j$ by such a rational function
$r_i(z_i)$ that is sufficiently close to it, we obtain a function $V_j$ that is holomorphic in a neighborhood of $K_y$ and satisfies
$|V_j-\nu_j|<2\varepsilon'$ on $K_y$. Thus, for each $\epsilon\in(0,\frac12]$, there is a holomorphic map $V=(V_1,\dots,V_n)$ from a neighborhood of
$K_y$ to $\C^n$ with $|V-\nu|\le\epsilon$ on $K_y$. On $K_y$ we have $|V|\le2$ and
\begin{equation}\label{eq:close-to-normal}
 \Re\ip V\nu=1+\Re\ip{V-\nu}\nu\ge\tfrac12,\qquad|\Im\ip V\nu|=|\Im\ip{V-\nu}\nu|\le\epsilon .
\end{equation}
Hence $K_y$ admits almost normal holomorphic fields with $c_*=\frac12$ and $C_*=2$. This proves Corollary \ref{cor:E-plus}.\qed

\medskip

The proof shows that the conclusion of Corollary \ref{cor:E-plus} holds if, for each $y\in\bdy Y$ and each $i$, the projection
$\pi_i(K_y)$ has zero area.

\begin{remark}\label{rem:separating}
The coordinate functions can be replaced by other functions. Suppose that, for each $y\in\bdy Y$ for which $K_y$ contains more than one point,
there are finitely many functions $\phi_1,\dots,\phi_N$ that are holomorphic in a neighborhood of $K_y$, that separate the points of $K_y$,
and for which every set $\phi_j(K_y)$ has zero area. Then $F$ and $G$ extend to mutually inverse $\smooth^\infty$ diffeomorphisms between
$\ol X$ and $\ol Y$.

Indeed, by the Stone--Weierstrass theorem the polynomials in $\phi_1,\dots,\phi_N$ and their complex conjugates are dense in the space of
continuous functions on $K_y$. By Result \ref{res:HR}, $\ol{\phi_j}$ is a uniform limit on $K_y$ of functions $r(\phi_j)$, where $r$ is a
rational function with poles off $\phi_j(K_y)$. These functions are holomorphic near $K_y$. So each component $\nu_j$ of the normal is a uniform
limit on $K_y$ of functions that are holomorphic near $K_y$, and we conclude as in \eqref{eq:close-to-normal}.
\end{remark}

\section{Examples and a question}\label{sec:examples}

In this section we give an example for Corollary \ref{cor:E-plus} and an example of a set that does not admit almost normal holomorphic
fields. We end with a question that our results leave open.

Both examples use the function
\[
 \Psi(s):=\int_0^se^{-1/u}\,du\quad(s>0),\qquad\Psi(s):=0\quad(s\le0).
\]
It is of class $\smooth^\infty$ on $\R$, all its derivatives vanish at $0$, and it is strictly increasing, strictly convex and unbounded on
$(0,\infty)$. Indeed, $\Psi'(s)=e^{-1/s}$ and $\Psi''(s)=s^{-2}e^{-1/s}$ for $s>0$.

In the first example the points of infinite type form a circle.

\begin{example}\label{ex:circle}
Let
\[
 \Omega_1:=\{(z,w)\in\C^2:|z|^2+\Psi(|w|^2)<1\}.
\]
This is a bounded domain, since $\Psi$ is unbounded and $\Omega_1$ is star-shaped with respect to the origin. The differential of
$\rho_1(z,w):=|z|^2+\Psi(|w|^2)-1$ vanishes only at $z=w=0$. Hence $\Omega_1$ has $\smooth^\infty$ boundary. The complex Hessian of $\rho_1$ is
the diagonal matrix with the entries $1$ and $\Psi'(|w|^2)+|w|^2\Psi''(|w|^2)$, which is positive definite if $w\ne0$. So the boundary points
with $w\ne0$ are strongly pseudoconvex, and they are of finite type. Let $|z_0|=1$. The function $\zeta\mapsto\rho_1(z_0,\zeta)=\Psi(|\zeta|^2)$
vanishes to infinite order at $0$, and the complex tangent space at $(z_0,0)$ is the $w$-axis, on which the Levi form is $\Psi'(0)=0$. Consequently,
\[
 E^+(\Omega_1)=\{(z,0):|z|=1\}.
\]
This circle is connected and has zero two-dimensional Hausdorff measure.

Let $\mathbb B_1$ be a closed ball contained in $\Omega_1$. The domain $\Omega_1\setminus\mathbb B_1$ has $\smooth^\infty$ boundary, and it is
not pseudoconvex. At the points of the sphere $\bdy\mathbb B_1$ the Levi form of its boundary is negative definite. Therefore
$E^+(\Omega_1\setminus\mathbb B_1)$ is the same circle. By Corollary \ref{cor:E-plus}, every biholomorphic map from $\Omega_1$ or from
$\Omega_1\setminus\mathbb B_1$ onto a bounded domain in $\C^2$ with $\smooth^\infty$ boundary extends to a $\smooth^\infty$ diffeomorphism of the
closures.
\end{example}

By Corollary \ref{cor:nonsingleton} and Lemma \ref{lem:cluster}(1), a cluster set $K_y$ with more than one point is a compact connected
subset of $E^+(X)$. The second example shows that such a subset of $E^+(X)$ need not admit almost normal holomorphic fields. The domain is
similar to the worm domains in \cite{DF77}, and the normal rotates along the subset.

\begin{example}\label{ex:worm}
For $w\in\C\setminus\{0\}$ we write $u:=\log|w|^2$. Put $\chi_0(u):=\Psi(|u|-2)$. This is a function of class $\smooth^\infty$ on $\R$ that is zero on
$[-2,2]$, strictly increasing in $|u|$ for $|u|\ge2$ and unbounded at both ends, and $\chi_0'(u)\ne0$ if $\chi_0(u)>0$. We consider
\[
 \Omega_2:=\{(z,w)\in\C^2:w\ne0,\ |z-e^{iu}|^2+\chi_0(u)<1\}.
\]
The projection of $\Omega_2$ to the $w$-plane is the annulus $\{\chi_0(u)<1\}$, and the fibers over its points are discs whose centers depend
continuously on $w$. Hence $\Omega_2$ is a bounded domain, and its closure does not meet $\{w=0\}$. Let
$\rho_2(z,w):=|z-e^{iu}|^2+\chi_0(u)-1$. If $\partial\rho_2/\partial z=0$ at a boundary point, then $z=e^{iu}$ and $\chi_0(u)=1$, and at such
a point $\partial\rho_2/\partial u=\chi_0'(u)\ne0$. So $\Omega_2$ has $\smooth^\infty$ boundary.

The compact connected set
\[
 K_0:=\{(0,w)\in\C^2:|\log|w|^2|\le\pi/2\}
\]
is contained in $\bdy\Omega_2$, because $|e^{iu}|=1$ and $\chi_0(u)=0$ for $|u|\le2$. It is contained in $E^+(\Omega_2)$. Indeed, near each point of
$K_0$ the complex curve $\{z=0\}$ is contained in $\bdy\Omega_2$. So this point is of infinite type, the tangent line of the curve is the complex
tangent space of $\bdy\Omega_2$, and the Levi form is zero on it.

At the points of $K_0$ we have $\partial\rho_2/\partial\ol z=-e^{iu}$ and
$\partial\rho_2/\partial u=-2\Re\big((z-e^{iu})\,\ol{ie^{iu}}\big)+\chi_0'(u)=0$ for $z=0$. Hence the inward unit normal to
$\bdy\Omega_2$ on $K_0$ is
\[
 \nu(0,w)=(e^{iu},0).
\]
Suppose that there are a number $c>0$ and a holomorphic map $V=(V_1,V_2)$ from a neighborhood of $K_0$ to $\C^2$ with $\Re\ip V\nu\ge c$ on
$K_0$. The function $w\mapsto V_1(0,w)$ is holomorphic near the annulus $\{|u|\le\pi/2\}$. Its mean value over the circle $|w|=e^{u/2}$ is the
constant term $b_0$ of its Laurent expansion, which does not depend on $u$. Since $\ip V\nu=e^{-iu}V_1(0,w)$, taking the mean value over
these circles gives
\[
 \Re(e^{-iu}b_0)\ge c\qquad\text{for }|u|\le\pi/2 .
\]
For $u=\pi/2$ and $u=-\pi/2$ the left sides are $\Re(-ib_0)$ and $\Re(ib_0)$, and their sum is zero. This is a contradiction. Hence there is not
even a holomorphic vector field near $K_0$ that is uniformly inward on $K_0$, and $K_0$ does not admit almost normal holomorphic fields.

We do not show that $K_0$ is a cluster set. In fact, we do not know any biholomorphic map $F$ from $\Omega_2$ onto a bounded domain $Y$ with
$\smooth^\infty$ boundary such that $K_0=K_y$ for some $y\in\bdy Y$. So this example is not a counterexample to the extension of
biholomorphic maps. It only shows that the hypothesis of Theorem \ref{thm:fields} does not follow from the fact
that $K_y$ is a compact connected subset of $E^+(X)$.
\end{example}

We close with a description of what remains open. Suppose that $F:X\to Y$ is a biholomorphic map between bounded domains in $\C^n$ with
$\smooth^\infty$ boundary such that $F$ and $G$ do not extend to $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$. By Theorem
\ref{thm:one-sided}, neither $F$ nor $G$ extends continuously to the closure of its domain. By Theorem \ref{thm:fields}, applied to $F$ and to
$G$, there is a point of $\bdy Y$ at which the cluster set of $G$ does not admit almost normal holomorphic fields, and there is a point of
$\bdy X$ at which the cluster set of $F$ does not admit such fields. Neither of these two sets is a single point. By Theorem
\ref{thm:point} they are contained in $E^+(X)$ and in $E^+(Y)$, respectively, and by the proof of Corollary \ref{cor:E-plus} both have positive two-dimensional
Hausdorff measure. Our arguments do not give a relation between the two sets, and they do not exclude that such sets exist. For
domains with piecewise smooth boundary the situation is different. Fridman \cite{Fri83} constructed biholomorphic domains with piecewise
smooth boundary such that, for every biholomorphic map $F$ between them, neither $F$ nor $F^{-1}$ extends continuously to the closure. This leads to the
following question.

\begin{question}\label{q:fields}
Let $F:X\to Y$ be a biholomorphic map between bounded domains in $\C^n$ with $\smooth^\infty$ boundary. Does the cluster set of $F^{-1}$ at each
point of $\bdy Y$ admit almost normal holomorphic fields?
\end{question}

By Theorem \ref{thm:fields} and Remark \ref{rem:fields}(1), the answer is affirmative for a given map $F$ if and only if $F$ and $F^{-1}$
extend to $\smooth^\infty$ diffeomorphisms between $\ol X$ and $\ol Y$.

\end{document}